\documentclass[11pt,a4paper]{article}
\ifdefined\pdfglyphtounicode
  \pdfglyphtounicode{mapsto}{007C}
  \pdfglyphtounicode{parenleftbig}{0028}
  \pdfglyphtounicode{parenrightbig}{0029}
  \pdfglyphtounicode{braceleftbig}{007B}
  \pdfglyphtounicode{bracerightbig}{007D}
  \pdfglyphtounicode{vextendsingle}{007C}
  \pdfglyphtounicode{vextenddouble}{2016}
  \pdfglyphtounicode{parenleftBig}{0028}
  \pdfglyphtounicode{parenrightBig}{0029}
  \pdfglyphtounicode{parenleftbigg}{0028}
  \pdfglyphtounicode{parenrightbigg}{0029}
  \pdfglyphtounicode{floorleftbigg}{230A}
  \pdfglyphtounicode{floorrightbigg}{230B}
  \pdfglyphtounicode{parenleftBigg}{0028}
  \pdfglyphtounicode{parenrightBigg}{0029}
  \pdfglyphtounicode{circleplusdisplay}{2A01}
  \pdfglyphtounicode{summationtext}{2211}
  \pdfglyphtounicode{integraltext}{222B}
  \pdfglyphtounicode{uniontext}{22C3}
  \pdfglyphtounicode{summationdisplay}{2211}
  \pdfglyphtounicode{productdisplay}{220F}
  \pdfglyphtounicode{integraldisplay}{222B}
  \pdfglyphtounicode{uniondisplay}{22C3}
  \pdfglyphtounicode{intersectiondisplay}{22C2}
  \pdfglyphtounicode{tildewide}{02DC}
  \pdfglyphtounicode{bracketleftBig}{005B}
  \pdfglyphtounicode{bracketrightBig}{005D}
  \pdfglyphtounicode{radicalBig}{221A}
\fi
\usepackage[a4paper,left=28mm,right=28mm,top=25mm,bottom=25mm]{geometry}
\usepackage[T1]{fontenc}
\usepackage{lmodern}
\usepackage{mathtools,amssymb,amsthm}
\usepackage{microtype}
\usepackage{xcolor,tikz}
\usepackage{enumitem}
\usepackage[unicode,bookmarksnumbered,hidelinks]{hyperref}
\usepackage{bookmark}
\ifdefined\pdfinfoomitdate\pdfinfoomitdate=1\fi
\ifdefined\pdftrailerid\pdftrailerid{}\fi
\ifdefined\pdfsuppressptexinfo\pdfsuppressptexinfo=-1\fi
\hypersetup{
 pdftitle={Finite inputs and sharp regularity thresholds for uniform ensemble controllability},
 pdfauthor={Haibo Lu},
 pdfsubject={Linear systems with a common control and polynomial approximation},
 pdfkeywords={ensemble controllability, spectral multiplicity, polynomial approximation, Jordan blocks}}
\newtheorem{mainthm}{Theorem}

\newtheorem{theorem}{Theorem}[section]
\newtheorem{proposition}[theorem]{Proposition}
\newtheorem{lemma}[theorem]{Lemma}
\newtheorem{corollary}[theorem]{Corollary}
\theoremstyle{definition}
\newtheorem{definition}[theorem]{Definition}
\newtheorem{example}[theorem]{Example}
\numberwithin{equation}{section}
\setlist[enumerate]{label=\textup{(\arabic*)},leftmargin=*}
\newcommand{\F}{\mathbb F}
\newcommand{\R}{\mathbb R}
\newcommand{\C}{\mathbb C}
\newcommand{\cP}{\mathcal P}
\newcommand{\cL}{\mathcal L}
\newcommand{\cM}{\mathcal M}
\newcommand{\cV}{\mathcal V}
\newcommand{\cJ}{\mathcal J}
\newcommand{\bpartial}{\overline{\partial}}
\newcommand{\eps}{\varepsilon}
\newcommand{\dd}{\,\mathrm d}
\newcommand{\trans}{\mathsf T}
\newcommand{\ran}{\operatorname{ran}}
\newcommand{\rank}{\operatorname{rank}}
\newcommand{\tr}{\operatorname{tr}}
\newcommand{\dist}{\operatorname{dist}}
\newcommand{\supp}{\operatorname{supp}}
\newcommand{\inter}{\operatorname{int}}
\newcommand{\Lip}{\operatorname{Lip}}
\newcommand{\essinf}{\operatorname*{ess\,inf}}
\newcommand{\ind}{\mathbf{1}}
\newcommand{\cl}[1]{\overline{#1}}
\newcommand{\norm}[1]{\lVert #1\rVert}
\newcommand{\pjet}{J_L}
\newcommand{\bR}{R_L}
\newcommand{\ii}{\mathrm i}
\newcommand{\Thm}[1]{Theorem~\ref{#1}}
\newcommand{\Lem}[1]{Lemma~\ref{#1}}
\newcommand{\Prop}[1]{Proposition~\ref{#1}}
\newcommand{\Sec}[1]{Section~\ref{#1}}
\newcommand{\Def}[1]{Definition~\ref{#1}}
\newcommand{\Case}[1]{\par\noindent\textbf{#1.}\enspace}
\definecolor{curveblue}{RGB}{0,95,161}
\definecolor{curveorange}{RGB}{184,71,10}
\title{Finite inputs and sharp regularity thresholds for uniform ensemble controllability}
\author{Haibo Lu\\\normalsize Shanghai Institute of Technology}
\date{}
\begin{document}
\maketitle
\begin{abstract}
We study uniform approximation of continuous terminal states by a
common control for a family of linear systems. We prove that a
continuous drift on a compact metric space admits finitely many
continuous input columns giving controllability precisely when
the number of parameter points sharing an eigenvalue is uniformly
bounded. With bounded spectral projections, the minimum in this case
is the largest sum of geometric multiplicities at a common eigenvalue
or one more. We distinguish these possibilities for semisimple
matrices and for a class with
variable Jordan structure. On compact subsets of \(\mathbb R^k\)
with interior, \(k\ge2\), we prove that a controllable \(C^s\) pair
exists exactly when \(k=2\) and there are at least \(s+2\) inputs,
with even state dimension required over the reals. The highest
derivatives can be Lipschitz. We also determine the minimum number of
columns for simultaneous polynomial approximation on a rectangle.
\end{abstract}

\section{Introduction}\label{sec:intro}

For a single finite-dimensional linear system, the least number of input
columns that can give controllability is the largest geometric multiplicity
of an eigenvalue. If several systems share the same control, one applies
this observation to their direct sum. For a continuum of systems the
finite sums still give necessary conditions, but polynomial approximation
on the spectrum also enters the problem
\cite{DirrSchoenlein,LiZhangTie,Chen}. We ask when finitely many columns
suffice and how the answer changes with the regularity of the coefficients.

Let \(X\) be a nonempty compact metric space and \(\F=\R\) or \(\C\).
For positive integers \(n,m\), consider
\begin{equation}\label{eq:system}
 \dot{\xi}(t,x)=A(x)\xi(t,x)+B(x)u(t),\qquad \xi(0,x)=0,\qquad x\in X,
\end{equation}
with \(A\in C(X,\F^{n\times n})\) and \(B\in C(X,\F^{n\times m})\).
We call the pair \emph{uniformly ensemble controllable} if for every
\(T>0\), \(f\in C(X,\F^n)\) and \(\eps>0\) there is a piecewise constant
\(u:[0,T]\to\F^m\) with
\(\sup_{x\in X}|\xi(T,x)-f(x)|<\eps\).
The control is common to all parameters. Its amplitude and number of
switches may depend on \(T,f,\eps\).

\subsection{How many columns does a fixed drift require?}

Write \(m_*(A)\) for the least number of continuous columns giving
uniform ensemble controllability, with value \(+\infty\) if there are none.
We compute spectra and multiplicities over \(\C\) in both cases. Put
\begin{equation}\label{eq:multiplicity}
 \begin{aligned}
 Y&=\bigcup_{x\in X}\sigma(A(x)), & X_z&=\{x:z\in\sigma(A(x))\},\\
 d(z)&=\sum_{x\in X_z}\dim_{\C}\ker(A(x)-zI), & D&=\sup_{z\in Y}d(z).
 \end{aligned}
\end{equation}
An infinite fibre \(X_z\) contributes \(+\infty\).
Let \(a_*\) be the largest algebraic multiplicity of one eigenvalue of
one matrix \(A(x)\). By a spectral projection we mean the projection
\(P_z(x)\) onto the entire generalized eigenspace at \(z\) along the other
generalized eigenspaces. We say the projections are bounded if
\(\sup_{x\in X,\ z\in\sigma(A(x))}\norm{P_z(x)}<\infty\).

For compact planar parameter sets, Dirr and Sch\"onlein
\cite[v2, Proposition~4(b), p.~17]{DirrSchoenlein} recall that uniform
ensemble reachability with \(m\) columns requires \(\#X_z\le m\)
for every \(z\). They cite Lemma~1 of Helmke and Sch\"onlein
(their reference~25). We prove a converse for arbitrary compact metric
\(X\) when both the number and the choice of continuous columns are free.

\begin{mainthm}\label{thm:finite}
For every continuous \(A\) as in \eqref{eq:system},
\[
 m_*(A)<\infty\quad\Longleftrightarrow\quad
 \sup_{z\in Y}\# X_z<\infty\quad\Longleftrightarrow\quad D<\infty.
\]
If \(D<\infty\), then
\begin{equation}\label{eq:inputbound}
 D\le m_*(A)\le (1+\lfloor\log_2 a_*\rfloor)(D+1).
\end{equation}
If also the spectral projections are bounded, then
\(m_*(A)\in\{D,D+1\}\).

For every \(m\ge m_*(A)\), the controllable choices of \(B\) form
a \(G_\delta\) in \(C(X,\F^{n\times m})\) with the uniform norm.
This set is dense if and only if \(\F=\C\) or
\(\{z\in Y\cap\R:d(z)=m\}\) contains no nondegenerate interval.
\end{mainthm}

The bound with \(D+1\) for bounded projections allows arbitrary changes
in Jordan type. The main approximation problem is to prescribe the
values and derivatives of the same polynomials at every spectral
value. We construct continuous real functions \(\phi\) on intervals
such that, along the graph \(x+\ii\phi(x)\), polynomial values and
any finite list of derivatives can approximate independent data.
By joining approximations on translates of one such graph, we show how
one additional column can serve all the Jordan chains. When projections
are unbounded we work on successive closed subsets of the graph
\(\{(x,z):x\in X_z\}\). A loss of local boundedness at the next stage
at least doubles the minimum algebraic multiplicity. This accounts for
the logarithm in \eqref{eq:inputbound}.

Once existence is known, complex density also follows from results
on multicyclic operators \cite[Theorems~4 and~10]{EMZ}, as explained
in the discussion of \Prop{prop:generic}. Our direct proof by
polynomial changes of columns treats both fields and identifies the
sign obstruction on a real interval.

For a prescribed \(m\), \Thm{thm:defect} characterizes density
without a projection bound. It tests multiplication by a separating
family of scalar functions using normalized residuals of polynomial
matrices evaluated at \(A\). This requires an infimum over all
polynomial degrees. With bounded projections we can often decide
existence from the geometry of compact spectral sets and, over
\(\R\), a rank condition.

To decide whether \(m=D\) suffices for semisimple matrices, one must
keep track of what happens when distinct parameter points approach one
another. Write \(E=C(X,\C^n)\). For each \(z\) with \(X_z\) finite,
let \(\cL_z\) be the space of functionals on \(E\) of the form
\begin{equation}\label{eq:rows}
 \ell(e)=\sum_{x\in X_z} b_x e(x),\qquad
 b_x\in\C^{1\times n},\qquad b_x A(x)=z b_x .
\end{equation}
For \(z\) with \(d(z)=m\) and for each \(\eta>0\), put
\begin{equation}\label{eq:BL}
 s_m(z)=\min_{\ell\in\cL_z,\ \norm{\ell}=1}
 \ \sup_{\norm{e}_\infty\le1,\ \Lip(e)\le1}|\ell(e)| ,
 \qquad K_\eta=\{z\in Y:d(z)=m,\ s_m(z)\ge\eta\}.
\end{equation}
Here \(\norm{\ell}\) is the dual norm for the uniform norm. If \(D\le m\),
then \(K_\eta\) is compact for each \(\eta>0\) by \Lem{lem:compacttests}.
These sets record uniform separation of left eigenfunctionals by a
bounded equicontinuous family of states.
When \(D\le m\), the \emph{real-spectrum rank condition} requires
one real continuous \(n\times m\) matrix \(B_{\R}\) for which
\[
  \ell\longmapsto(\ell((B_{\R})_j))_{j=1}^m
 \quad\text{is injective on }\cL_z\quad(z\in Y\cap\R).
\]
The subscript \(j\) denotes a column. This is a simultaneous rank condition,
with no polynomial approximation requirement.

\begin{mainthm}\label{thm:critical}
Suppose that \(A(x)\) is diagonalizable over \(\C\) for every \(x\)
and that the spectral projections are bounded. Then \(m_*(A)\le m\)
if and only if \(D\le m\), every \(K_\eta\), \(\eta>0\), has empty
interior and connected complement in \(\C\), and, over \(\R\), the
real-spectrum rank condition holds.
\end{mainthm}

With bounded projections, \Thm{thm:criticalplus} also treats Jordan
blocks. Write \(d_2(z)\) for the number of chains of length at least
two, summed over \(X_z\). That theorem assumes \(d_2(z)<m\) on \(Y\)
for complex systems and on \(Y\setminus\R\) for real systems.
Over \(\R\) the criterion then includes one further test on the
axis, excluding nondegenerate intervals on which \(d_2=m\).
For either field, even without a projection bound,
\Prop{prop:arc} rules out \(d_2=m\) throughout a nondegenerate
rectifiable arc. The distinction between the hypothesis and the
obstruction matters on arcs of infinite length (\Sec{sec:discussion}).

For the complex drift \(A(z)=zI_d\) on a closed disk of positive
radius, take \(m=d\). Constant states give \(s_d(z)=1\) everywhere,
so \(K_1\) is the full disk. Thus exactly \(d+1\) columns are needed.
On a real interval the same drift admits \(d\) constant columns.
Example~\ref{ex:circle} shows why testing the entire set \(\{d=m\}\)
in place of the positive levels in \Thm{thm:critical} can fail.

\subsection{Regularity on a parameter set with interior}

We now allow both coefficients to vary in a prescribed class.
On a compact subset of Euclidean space, \(C^{s,\alpha}\) means restriction
from a neighborhood, with integer \(s\ge0\) and \(0\le\alpha\le1\).
We use \(C^{s,0}=C^s\), and for \(\alpha>0\) we require locally
\(\alpha\)-H\"older derivatives of order \(s\). Thus \(C^{s,1}\) uses
locally Lipschitz derivatives.

For a parameter set with interior in dimension at least two,
Dirr and Sch\"onlein \cite[v2, Corollary~2]{DirrSchoenlein} state
the single-input obstruction. We give an independent proof in
\Sec{sub:branch}, since their argument through Theorem~3(d) uses
the rank assertion discussed in \Sec{sec:discussion}.
Chen \cite[Definition~1 and Theorems~1.1 and~1.2]{Chen} rules out
uniform controllability and \(L^p\) controllability for
\(2\le p<\infty\) if both coefficients are real analytic at a common
interior point.
For a planar domain, Danhane \cite[Theorems~5.2.1 and~5.2.5]{Danhane}
gives uniform obstructions for \(C^{2m-1}\) coefficients and, in the
continuous case, for a real eigenvalue at each parameter.
Danhane, Loh\'eac and Jungers \cite[abstract]{DLJ} study uniform
approximation of outputs \(C(x)\xi(T,x)\) from continuous initial
states. Identity output gives the full-state problem. For a given
initial profile, subtracting its free evolution at time \(T\) from
the target reduces the problem to \eqref{eq:system}.

\begin{mainthm}\label{thm:state}
Let \(X\subset\R^k\) be compact with nonempty interior, \(k\ge2\).
There exists a uniformly ensemble controllable pair in \(C^{s,\alpha}\)
with \(n\) states and \(m\) inputs if and only if
\begin{equation}\label{eq:threshold}
 k=2,\qquad m\ge s+2,\qquad n\text{ is even if }\F=\R .
\end{equation}
When both coefficients are free, the drift can be affine and normal
with simple spectrum in the open left half-plane, and \(B\) can
have rank one everywhere. For a prescribed constant \(B=B_0\),
existence of a \(C^{s,\alpha}\) drift is characterized by
\eqref{eq:threshold} with \(\rank B_0\) in place of \(m\).
\end{mainthm}

In the plane, subject to the parity condition, \(m\ge2\) inputs
allow \(C^{m-2,1}\) coefficients. Simultaneous \(C^{m-1}\)
regularity on any nonempty open subset of \(X^\circ\) is impossible.
The distinction already occurs for two inputs, between Lipschitz and
continuously differentiable coefficients.

Danhane \cite[p.~136, items~2--3 and (6.1)]{Danhane} asks whether
continuous systems with several inputs can be controllable on a set
with planar interior. Danhane, Loh\'eac and Jungers
\cite[HAL v2, pp.~2 and~13]{DLJ} also ask about continuous
coefficients in the absence of real eigenvalues. Danhane's related
question on a closed disk \(D_0\) concerns polynomial approximation.
Can finitely many continuous multiples of the disk algebra,
together with the algebra itself, span a dense subspace of \(C(D_0)\)?
The algebra consists of functions continuous on the disk and
holomorphic in its interior. Polynomials are uniformly dense in it
by Mergelyan's theorem. Replacing the algebra by polynomials in the
sum preserves its closure since all the multipliers are bounded.

One multiplier suffices by Yang \cite[Theorem~1.2]{YangModules}.
For compact \(K\subset\C\) and open \(U\subset K\), he obtains a
continuous \(\phi\) such that the closure of \(p+\phi q\) for
polynomials \(p,q\) consists of all continuous functions on \(K\)
holomorphic in \(U\). Take \(U=\varnothing\). For a disk in the open
upper half-plane, prescribe the conjugate data on the reflected disk.
Runge approximation on the two disks and averaging with the reflection
give real polynomial coefficients. Identifying \(\C\) with \(\R^2\)
yields continuous real two-state examples.

For the sharp count we consider a closed axis-parallel rectangle
\(Q\subset\C\) with interior. We minimize \(m\) over
\(F\in C^{s,\alpha}(Q,\C^{d\times m})\) for which \(FP\),
\(P\in\C[z]^m\), are dense in the chosen space of \(\C^d\)-valued
functions. Such rows arise from independent left eigenvectors with
a common spectral coordinate. With
\(t=\lfloor(s+\ind_{\{\alpha=1\}})/2\rfloor\), \Thm{thm:rows} gives
the minimum
\[
                       d(t+1)+s-t+1 .
\]
This holds both for uniform density and for each finite \(L^p\) norm,
\(1\le p<\infty\), with area measure. We derive the lower bound by
differentiating in \(\bar z\) and controlling holomorphic coefficients
on smaller disks. To attain it, we integrate a measurable cyclic weight
depending on one real coordinate and use disjoint sets of frequencies
to separate the rows.

For full-state approximation in finite \(L^p\) norms with Lebesgue
measure, \Thm{thm:lp} shows that \eqref{eq:threshold} persists for
Lipschitz or smoother classes. Below the Lipschitz endpoint a
single column suffices in every parameter dimension when the
coefficients can be chosen. This is possible because a continuous
real eigenvalue can be injective on a set of full measure even when
finite-to-one maps of the whole domain to the line are impossible.

Finally, for a prescribed pair, the full collection of finite rank
tests may miss an obstruction even on a real interval. In the
pointwise diagonalizable family of \Thm{thm:gaps}, let \(K\)
be the closed set of values where the two eigenvalues coincide.
For each open interval \(I\) meeting \(K\) in a nonempty set of
Lebesgue measure zero, consider the sum in \eqref{eq:gapseries}
over gaps of \(K\) whose closures lie in \(I\).
The pair is controllable exactly when every such sum diverges.
In the smooth examples of Corollary~\ref{cor:smooth}, \(K\) is null,
so every open interval meeting \(K\) is tested.
Divided differences at colliding eigenvalues account for the
obstruction. Deleting an upper triangular
coupling while retaining the same inputs can change the answer in
either direction. This contradicts the equivalence stated in the
preprint by Li, Zhang and Tie \cite[Theorem~4(i)--(ii)]{LiZhangTie}.

\paragraph{Organization.}
\Sec{sec:tests} gives the polynomial reduction, necessary spectral
tests and the density assertion of \Thm{thm:finite}.
\Sec{sec:quotients} constructs spectral quotients and proves
\Thm{thm:defect}. In Sections~\ref{sec:jets} and~\ref{sec:bounded}
we reduce the choice of columns for bounded projections to a closed
spectral set containing all values at which \(d=m\). \Sec{sec:collisions} completes
\Thm{thm:finite} on the graph of the spectrum.
Sections~\ref{sec:critical} and~\ref{sec:criticaljets} prove
\Thm{thm:critical} and its extension, \Thm{thm:criticalplus}.
The regularity proofs in Sections~\ref{sec:rows} and~\ref{sec:state}
use \Sec{sec:tests} and the contour formula \eqref{eq:riesz}
from \Sec{sec:quotients}.
\Sec{sec:interval} treats the fixed-input problem on an interval.
\Sec{sec:discussion} discusses the remaining restrictions.

\paragraph{Conventions and notation.}
We use \(\subset\) for inclusion allowing equality.
All norms on \(\F^n\) are Euclidean unless indicated. A row acts
complex linearly, \(^{\trans}\) denotes transpose and \(^{*}\) adjoint.
We use \(z=x+\ii y\) in the plane, with \(x\) also denoting a parameter
when the domain is \(X\). Polynomials in \(z\) use no \(\bar z\) terms.
For functions of \(z\) we write \(f^\#(z)=\overline{f(\bar z)}\), with
conjugation applied entrywise. A symmetric function satisfies \(f^\#=f\).
For a compact planar set \(K\), \(\cP(K)\) denotes the uniform closure
of \(\C[z]\) on \(K\). On compact spaces \(C(K)\) denotes complex-valued
continuous functions unless a different field is indicated.
\section{Finite samples and compact spectral tests}\label{sec:tests}

We first reduce control to simultaneous polynomial approximation.
Finite sampling will give the multiplicity bound. Uniform estimates on
the same finite systems yield a different obstruction on compact subsets
of the spectrum. Finally we use a polynomial change of columns to
prove the density assertion of \Thm{thm:finite}.

\subsection{Reachable profiles and left eigenvectors}

For columns \(B_1,\ldots,B_m\) put
\begin{equation}\label{eq:krylov}
 \cM(A,B)=\cl{\left\{\sum_{j=1}^m p_j(A)B_j:
                  p_1,\ldots,p_m\in\F[z]\right\}}
       \ \subset C(X,\F^n).
\end{equation}
The closure is in the uniform norm. We recall the polynomial reduction
used in ensemble control \cite{DirrSchoenlein,Chen}, including the
quantifier on time.

\begin{proposition}\label{prop:krylov}
At every prescribed \(T>0\), the closure of the profiles reachable in
\eqref{eq:system} is \(\cM(A,B)\). Piecewise constant, smooth compactly
supported, \(L^2\), and \(L^1\) controls have the same closure.
For real \(A,B\), uniform ensemble controllability is equivalent to
\(\cM(A,B)=E\) after complexification.
\end{proposition}

\begin{proof}
The endpoint is the integral of \(e^{(T-t)A}Bu(t)\) from \(0\) to \(T\).
The exponential series converges uniformly in \(x,t\), so truncation
gives one inclusion for all the control classes. Unit mass pulses in
the \(j\)-th coordinate supported in shrinking subintervals of \((0,T)\)
give \(e^{sA}B_j\) in the closure for every \(0\le s\le T\), including
the endpoints by one-sided limits. The pulses may be either step
functions or smooth. The \(r\)-th forward difference at \(s=0\), divided
by the step to power \(r\), converges uniformly to \(A^rB_j\).
All the closures are linear. For real data one can approximate the real
and imaginary parts separately, and conversely take real parts of
complex approximations to real targets.
\end{proof}

We use a rank test at one spectral value for several different parameter
points. If \(X_z\) is finite, \(\cL_z\) in \eqref{eq:rows} has dimension
\(d(z)\), and
\begin{equation}\label{eq:ellnorm}
 \norm{\ell}=\sum_{x\in X_z}|b_x|.
\end{equation}
Indeed, values of a continuous function on any finite set can be
prescribed independently, with no increase in the maximum norm, by
using disjointly supported scalar cutoffs.

\begin{definition}\label{def:rank}
The \emph{joint rank condition} at \(z\) requires \(X_z\) finite and
\[
 \cL_z\longrightarrow\C^{1\times m},\qquad
 \ell\longmapsto \ell B=(\ell(B_1),\ldots,\ell(B_m))
\]
injective. Equivalently, stacking the rows \(bB(x)\) obtained from a
basis of the left eigenspace at each \(x\in X_z\) gives a matrix of
rank \(d(z)\). The real-spectrum rank condition in \Thm{thm:critical}
asks for one real choice of columns satisfying this test at every real
\(z\).
\end{definition}

The relation with finite systems also explains the use of geometric
multiplicity in \eqref{eq:multiplicity}.

\begin{proposition}\label{prop:rank}
Uniform ensemble controllability implies the joint rank condition
at every \(z\), and hence \(D\le m\). The joint rank condition at every
\(z\) is equivalent to controllability of every finite sample with
the same inputs.
\end{proposition}

\begin{proof}
On any finite set the evaluations of \eqref{eq:krylov} span a closed
subspace. Uniform density implies that this subspace is the whole
direct sum. For a finite sample let \(T_0\) be the block diagonal
matrix of its drifts and \(B_0\) the vertically stacked input.
If the span of \(T_0^r B_0\), \(r\ge0\), is proper, its annihilator
is nonzero and invariant under right multiplication by \(T_0\).
Over \(\C\) it contains a left eigenvector. Conversely, a left
eigenvector annihilating \(B_0\) annihilates that span. This is the
finite-dimensional Hautus test. Applying it to all finite samples
first excludes \(m+1\) distinct points sharing \(z\), then gives
exactly \Def{def:rank}. Injectivity for the whole fibre also gives
injectivity on each subfamily. Real systems follow by complexification.
\end{proof}

\subsection{Separation at a saturated eigenvalue}

Write \(S=\{z\in Y:d(z)=m\}\). We call \(z\in S\) saturated.
In this subsection assume \(D\le m\).
For \(U\in C(X,\C^{n\times m})\) let
\begin{equation}\label{eq:delta}
 \delta_U(z)=\min_{|a|=1}
   \max_{\substack{x\in X_z,\ |b|=1\\ bA(x)=zb}}
                   |bU(x)a|,\qquad
 K(U,c)=\{z\in Y:\delta_U(z)\ge c\}\quad(c>0).
\end{equation}
The maximum for fixed \(a\) is upper semicontinuous by compactness of
the graph of the normalized eigenrows. The infimum over \(a\) is also
upper semicontinuous. Thus \(K(U,c)\) is compact. The maximum in
\eqref{eq:delta} equals the norm of the functional
\(\ell\mapsto\ell Ua\) on \(\cL_z\), by \eqref{eq:ellnorm}.
In particular \(\delta_U=0\) off \(S\), and on \(S\)
\begin{equation}\label{eq:mindual}
             \delta_U(z)=\min_{\ell\in\cL_z,\ \norm{\ell}=1}|\ell U|.
\end{equation}
For an invertible map between equal-dimensional normed spaces the
minimum expansion is the reciprocal norm of its inverse, the same for
the dual map. For a singular map both minima vanish.

Every positive level in \eqref{eq:delta} lies in some positive
level in \eqref{eq:BL}. For the reverse comparison we fix a tuple
satisfying the joint rank condition everywhere.

\begin{lemma}\label{lem:compacttests}
Suppose \(D\le m\). For every \(\eta>0\) the set \(K_\eta\) is
compact, and \(S=\bigcup_{j\ge1}K_{1/j}\).
For each \(U\in C(X,\C^{n\times m})\) and \(c>0\) there exists
\(\eta>0\) such that \(K(U,c)\subset K_\eta\).
If \(B\) satisfies the joint rank condition everywhere, then
for each \(\eta>0\) there exists \(c>0\) such that
\(K_\eta\subset K(B,c)\).
\end{lemma}

\begin{proof}
Write \(\norm{\ell}_{\rm BL}\) for the supremum over the bounded
Lipschitz class in \eqref{eq:BL}. This class is compact in \(E\)
by Arzel\`a--Ascoli. Its span is dense, since a continuous function
can be approximated by interpolation with Lipschitz partitions of
unity on finite covers by small balls. One can normalize finitely many functions
\(\max(0,r_i-\dist(x,x_i))\) whose positive sets cover \(X\). Hence
\(\norm{\cdot}_{\rm BL}\) is a norm which is continuous for weak-star
convergence on bounded sets. It has a positive minimum on the unit
sphere of each \(\cL_z\). This proves the assertion about the union.

If \(z_i\to z\) and \(\ell_i\in\cL_{z_i}\) converge weak-star with
bounded norms, the limit belongs to \(\cL_z\). In fact, the limit
annihilates \((A-zI)E\). Every function vanishing near \(X_z\) belongs
to this range by pointwise inversion off \(X_z\). Uniform limits give
all functions vanishing on \(X_z\), and the remaining evaluations
must have the form \eqref{eq:rows}. We use sequential weak-star
compactness of the dual unit ball, which follows from separability
of \(E\) by a diagonal argument.

Fix \(\eta>0\) and let \(z_i\in K_\eta\) tend to \(z\).
In the \(m\)-dimensional space
\(\cL_{z_i}\) choose unit vectors \(\ell_{i1},\ldots,\ell_{im}\)
such that
\[
 \Big\|\sum_j c_j\ell_{ij}\Big\|\ge\max_j |c_j|.
\]
To do this, maximize the absolute determinant in any fixed coordinates
over tuples in the unit ball. Replacing one vector by a linear
combination of norm at most one proves the inequality. Pass to
weak-star limits \(\ell_j\) along a common subsequence. For every
\(c\in\C^m\),
\[
 \Big\|\sum_j c_j\ell_j\Big\|_{\rm BL}
 \ \ge\ \eta\limsup_i\Big\|\sum_j c_j\ell_{ij}\Big\|
 \ \ge\ \eta\max_j|c_j|.
\]
The limits form a basis of \(\cL_z\) since \(d(z)\le m\). Weak-star
lower semicontinuity of the dual norm in the middle expression now
gives \(s_m(z)\ge\eta\).

For the first inclusion, approximate the columns of \(U\) by Lipschitz
columns \(V\) so closely that \(|\ell U-\ell V|<c/2\) on the dual
unit ball. Choose \(C_V>0\) with
\(|\ell V|\le C_V\norm{\ell}_{\rm BL}\).
Then \eqref{eq:mindual} gives \(K(U,c)\subset K_{c/(2C_V)}\).
If the reverse comparison failed for fixed \(\eta>0\), there would
be \(z_i\in K_\eta\) and unit \(\ell_i\in\cL_{z_i}\) with
\(\ell_i B\to0\). Taking subsequences gives a limit at some
\(z\in K_\eta\) of bounded Lipschitz norm at least \(\eta\)
annihilating all columns, contrary to the rank condition.
\end{proof}

The positivity of the levels is essential. On \(X=[-1,1]\) with
its usual metric take \(A(x)=x^2\) and \(m=2\). Then \(S=(0,1]\)
and \(s_2(z)=\sqrt z\) there. Indeed, half the difference of the
evaluations at \(\pm\sqrt z\) gives the upper bound. For any unit
combination of the two evaluations choose values of modulus
\(\sqrt z\) with phases cancelling those of its coefficients.
Linear interpolation between the points and constant continuation
give a test of Lipschitz constant at most one, attaining \(\sqrt z\).
Thus the zero level would be the noncompact set \(S\).
The tuple \(B=(1,x)\) generates by Weierstrass approximation, since
every polynomial in \(x\) has the form \(p(x^2)+xq(x^2)\).
Yet \(a=\mathbf e_2\) in \eqref{eq:delta} gives
\(\delta_B(z)\le\sqrt z\). No positive \(c\) works on all of \(S\).

The planar approximation facts used below are the following forms of
Runge's and Mergelyan's theorems
\cite[Theorems~2 and~3]{FFW}. On a compact planar set with connected
complement, every function holomorphic on a neighborhood can be
approximated uniformly by polynomials. The same holds for continuous
functions holomorphic on the interior. In particular, for any compact
\(K\subset\C\),
\begin{equation}\label{eq:lavrentiev}
 \cP(K)=C(K)\quad\Longleftrightarrow\quad
 \inter K=\varnothing\quad\text{and}\quad\C\setminus K
 \text{ is connected}.
\end{equation}
For necessity, \(\bar z\) cannot be approximated on a disk, by integration
around a circle. If \(a\) lies in a bounded complementary component,
approximation of \(1/(z-a)\) would give polynomials \(1-(z-a)p(z)\)
tending to zero on its boundary but equal to one at \(a\), contradicting
the maximum principle. The property on the left of
\eqref{eq:lavrentiev} passes to compact subsets by continuous extension.

We can now obtain the necessary part of \Thm{thm:critical} without
using any bound on projections.

\begin{proposition}\label{prop:necessary}
For any uniformly ensemble controllable pair, \(D\le m\) and
\(\cP(K_\eta)=C(K_\eta)\) for every \(\eta>0\).
Consequently \(S\) has empty interior.
\end{proposition}

\begin{proof}
By \Prop{prop:rank} and \Lem{lem:compacttests} it suffices to prove
polynomial density on \(K=K(B,c)\) for each \(c>0\). We work over
\(\C\), complexifying if necessary. Given \(g\in C(K)\) and a column
\(B_j\), we first find
\(e\in E\) such that
\begin{equation}\label{eq:approx-lift}
 |b(e(x)-g(z)B_j(x))|<\eps
 \quad (z\in K,\ x\in X_z,\ |b|=1,\ bA(x)=zb).
\end{equation}
At a fixed \(x_0\) interpolate \(g\) by a polynomial \(r\) at the
finitely many distinct roots in \(\sigma(A(x_0))\cap K\), using zero
if there are none. The function \(r(A)B_j\) satisfies
\eqref{eq:approx-lift} in a neighborhood of \(x_0\) by compactness of
the graph in that inequality. A partition of unity in \(x\) gives
\(e\). This construction needs no continuous choice of eigenspaces.

By controllability choose a polynomial column \(p\) with
\(\norm{\sum_i p_i(A)B_i-e}_\infty<\eps\).
For the \(j\)-th coordinate vector \(\mathbf e_j\),
\eqref{eq:delta} and \eqref{eq:approx-lift} give
\(c|p(z)-g(z)\mathbf e_j|\le 2\eps\) on \(K\).
Hence \(\cP(K)=C(K)\). The countable union in
\Lem{lem:compacttests} has empty interior by the Baire category theorem
and \eqref{eq:lavrentiev}.
\end{proof}

We will use a consequence of symmetry several times. For a compact
set \(K\subset\C\) invariant under conjugation and a compact real
interval \(I\),
\begin{equation}\label{eq:adjoin}
 \C\setminus K\ \text{connected}\quad\Longrightarrow\quad
 \C\setminus(K\cup I)\ \text{connected}.
\end{equation}
Indeed, a point of the open upper half-plane outside \(K\) has a
path avoiding \(K\) to the exterior of a large disk.
Fold the path into the closed upper
half-plane by replacing the imaginary part by its absolute value.
The compact path is still disjoint from \(K\). A small upward
translation and a short initial segment keep the path off the real
axis. Reflect for the lower half-plane, and move a real starting
point slightly off the axis first. If \(K\) had empty interior, the
enlarged set still does.

\subsection{An obstruction from the second layer of a Jordan chain}

At \(z\) let \(d_2(z)\) be the number of Jordan chains of length
at least two, summed over \(X_z\). Equivalently,
\[
 d_2(z)=\sum_{x\in X_z}\big(\dim\ker(A(x)-zI)^2
                                  -\dim\ker(A(x)-zI)\big).
\]
If \(d_2=m\) throughout an arc, controllability entails that on some
subarc a sequence of polynomials tends uniformly to zero while its
derivatives tend uniformly to one. Finite length precludes this.

\begin{proposition}\label{prop:arc}
If \((A,B)\) is uniformly ensemble controllable with \(m\) columns,
then \(\{z\in Y:d_2(z)=m\}\) contains no nondegenerate rectifiable arc.
Here an arc is the image of a continuous injection of a compact
interval, and rectifiability means finite length.
\end{proposition}

\begin{proof}
Suppose such an arc exists. Work over \(\C\) and use \(A\) also for
multiplication by \(A(x)\) on \(E\). Along the arc \(d=d_2=m\)
by \Prop{prop:rank}. The space of functionals annihilating
\((A-zI)^2 E\) consists of sums as in \eqref{eq:rows} with
\(b_x(A(x)-zI)^2=0\). This follows by the same inversion off
\(X_z\) as in \Lem{lem:compacttests}. It has dimension \(2m\).
On this space the map
\[
 T_z:\ell\longmapsto\big(\ell B,\ell((A-zI)B)\big)
\]
is an isomorphism onto \(\C^{1\times 2m}\). Indeed, for a polynomial
column \(p\) the value of \(\ell\) on the associated profile is
\begin{equation}\label{eq:twolayers}
             (\ell B)p(z)+\ell((A-zI)B)p'(z).
\end{equation}
The kernel therefore annihilates a dense space.

For the standard rows \(e_i\) of \(\C^{1\times 2m}\), consider
the points \(z\) of the arc satisfying
\[
           \max_{1\le i\le 2m}\norm{T_z^{-1}e_i}\le j .
\]
For each positive integer \(j\) this set is closed. Indeed, the
ball of radius \(j\) in \(E^*\) is weak-star compact, and the
equations \(\ell(A-zI)^2=0,\ T_z\ell=e_i\) pass to limits there
as \(z\) varies. These sets cover the arc. By Baire one of them
contains a nondegenerate compact subarc \(J\).

For each \(\eps>0\) we can find \(e\in E\) with
\[
 |\ell(e)-\ell((A-zI)B_1)|\le\eps\norm{\ell}
                  \quad(z\in J,\ \ell(A-zI)^2=0).
\]
At each \(x_0\) choose by Hermite interpolation a polynomial with
value zero and derivative one at every root of \(A(x_0)\) in \(J\).
Applied to \(B_1\), this gives the required identities on all the
corresponding rows at \(x_0\). As in \eqref{eq:approx-lift}, compactness
of the graph of unit rows satisfying the squared equation gives
the estimate nearby. Use a partition of unity and \eqref{eq:ellnorm},
which holds for these rows as well.

Approximate \(e\) by a polynomial profile with error less than
\(\eps\). Evaluating \eqref{eq:twolayers} at \(\ell=T_z^{-1}e_i\)
bounds the coordinate errors of \(p\) and \(p'-\mathbf e_1\) on
\(J\) by \(2j\eps\). If \(z_1,z_2\) are the distinct endpoints,
integration along this fixed arc gives
\[
 \big|p_1(z_2)-p_1(z_1)-(z_2-z_1)\big|
 \le \operatorname{length}(J)\,\sup_J |p_1'-1|.
\]
As \(\eps\to0\) the right side tends to zero and the left side to
\(|z_2-z_1|>0\).
\end{proof}

The length here bounds the integral of the error. The integral of
the constant \(1\) is the displacement \(z_2-z_1\). In
\Sec{sec:discussion} we use \Lem{lem:graph} to examine the
constant-input assertion of Dirr and Sch\"onlein
\cite[v2, Proposition~6]{DirrSchoenlein} on an arc of infinite length.

\subsection{When are controllable input matrices dense?}

A polynomial change of columns describes how the existence of a
single controllable input matrix affects nearby approximation problems.
In this subsection suppose \(B\) is controllable with \(A\).
For an \(m\times m\) polynomial matrix \(P\) over \(\F\) define
\begin{equation}\label{eq:colchange}
             C_i=\sum_{j=1}^m P_{ji}(A)B_j,\qquad 1\le i\le m .
\end{equation}

\begin{lemma}\label{lem:change}
If \(\det P\) is not the zero polynomial, \(C\) is controllable with
\(A\) if and only if it satisfies the joint rank condition at each
root of \(\det P\) in \(Y\).
\end{lemma}

\begin{proof}
Necessity follows from \Prop{prop:rank}. By the adjugate identity
and density for \(B\), the closed polynomial span of \(C\) contains
\((\det P)(A)E\), using complexification throughout.
If the span were proper, its nonzero annihilator would be invariant
under \(\ell\mapsto\ell A\) and annihilated by the polynomial
\(\det P\) in this action. The orbit of any nonzero member would
span a nonzero finite-dimensional invariant subspace, containing
an eigenfunctional at some root \(z\) of \(\det P\). As in
\Lem{lem:compacttests}, this functional belongs to \(\cL_z\),
so \(z\in Y\). Its vanishing on \(C\) contradicts the rank condition.
\end{proof}

The following result assumes existence at the given width and
allows unbounded projections. We first give a proof common to both
fields and then relate complex density to the general operator
theory.

\begin{proposition}\label{prop:generic}
Suppose some \(m\)-column matrix gives uniform ensemble
controllability for \(A\). The set of such matrices is a \(G_\delta\)
in \(C(X,\F^{n\times m})\). It is dense if and only if
\(\F=\C\) or \(S\cap\R\) contains no nondegenerate interval.
\end{proposition}

\begin{proof}
The \(G_\delta\) assertion follows from \eqref{eq:krylov} by asking
for approximation of a countable dense set of targets to within
every positive reciprocal integer. Each single request with strict
inequality is open.

\Case{Density}
Assume \(\F=\C\) or that \(S\cap\R\) contains no nondegenerate
interval. By controllability of \(B\) the matrices in \eqref{eq:colchange} can
approximate any given continuous column tuple. We perturb the coefficients of
\(P\) arbitrarily little to meet the condition of \Lem{lem:change}.

First fix a degree bound \(h\ge1\) at least as large as all the entry
degrees. We may arrange that the leading matrix is invertible and
\(\det P\) has \(mh\) simple roots. These are nonvanishing polynomial
conditions on the coefficients, realized by diagonal matrices
with all roots real and distinct. Locally number the roots. Each
one depends openly on the coefficients, with values in the plane
or, for a real root of a real matrix polynomial, the real line.
Indeed its differential under a matrix polynomial variation \(H\)
is
\[
        -\frac{\tr(\operatorname{adj}(P(z))H(z))}{(\det P)'(z)}.
\]
The adjugate is nonzero at a simple root. At a nonreal root
real variations of the form \(H_0+zH_1\) can realize every complex
matrix. In the other cases constant variations suffice. Thus the
differentials are surjective, which proves openness locally.

By \Prop{prop:necessary} and \Lem{lem:compacttests}, \(S\) is a
countable union of closed nowhere dense planar sets. In the real
case \(S\cap\R\) is also such a union on the line by hypothesis.
The preimages of these closed sets under the respective open root
maps are nowhere dense. Hence one can move all roots off \(S\)
simultaneously by Baire.

Finally replace \(P\) by \(VP\) with \(V\) a constant invertible
matrix close to the identity. At each of the finitely many roots
\(z\in Y\), let \(F_z\) be the \(d(z)\times m\) matrix of evaluations
of \(B\) in a basis of \(\cL_z\). We need \(F_zVP(z)\) of rank
\(d(z)\). Since \(F_z\) has full row rank and \(P(z)\) has rank
\(m-1\ge d(z)\), some \(d(z)\)-minor is a nonzero polynomial in
the entries of \(V\). It cannot vanish on a real open set either,
by the one-variable polynomial identity applied in each coordinate.
We can thus meet all these requirements over the given field.
\Lem{lem:change} proves density.

\Case{Failure of density on a real interval}
Let \(\F=\R\) and suppose \(S\cap\R\) contains a nondegenerate
interval. By joint rank and \eqref{eq:mindual},
\(\delta_B(z)>0\) for all \(z\in S\), so \(S=\bigcup_{j\ge1}K(B,1/j)\).
Applying Baire to a nondegenerate closed subinterval gives a
nondegenerate closed \(J\subset K(B,c)\cap\R\) for some \(c>0\).
For \(z\in J\) let \(\ell_i(z)\) be the unique element of
\(\cL_z\) taking \(B\) to the \(i\)-th coordinate row. These rows
of functionals are real on real states by uniqueness. Their norms
are at most \(1/c\) by \eqref{eq:mindual}, so they are weak-star
continuous by compactness and uniqueness of subsequential limits.
For any real input matrix \(U\) the matrix with rows \(\ell_i(z)U\)
is therefore continuous in \(z\). Its determinant for
\[
                  U=((A-aI)B_1,B_2,\ldots,B_m),
                      \qquad a\in J^\circ,
\]
is \(z-a\). The opposite endpoint signs persist for all columns
near \(U\), so every such tuple fails the rank condition somewhere
in \(J\).
\end{proof}

For comparison, suppose \(\F=\C\) and \(r=m_*(A)<\infty\).
If \(X\) is infinite, multiplication \(T\) by \(A\) on the separable
infinite-dimensional Banach space \(E\) is \(r\)-multicyclic.
This means that \(r\) is the least size of a tuple with dense
polynomial span, by \Prop{prop:krylov}. We have \(\sigma(T)=Y\)
by pointwise inversion off \(Y\) and the eigenfunctionals
\eqref{eq:rows} on \(Y\). For a generating \(r\)-tuple
\((v_1,\ldots,v_r)\), a bounded point evaluation at \(z\in Y\)
means that
\[
 \sum_{i=1}^r |p_i(z)|\le C_z
      \Big\|\sum_{i=1}^r p_i(T)v_i\Big\|
      \qquad(p_i\in\C[z])
\]
for some \(C_z<\infty\). By El Guendafi, Mbekhta and Zerouali
\cite[(10) and Theorem~4]{EMZ} these points are precisely those with
\(\dim\ker(T'-zI)=r\), where \(T'\) is the complex-linear Banach
transpose. The inversion and cutoff argument of
\Lem{lem:compacttests} identifies this kernel with \(\cL_z\)
(and with zero off \(Y\)). Thus the set is \(\{d=r\}\), which has
empty interior by \Prop{prop:necessary} at width \(r\).

For an \(r\)-multicyclic operator on a complex separable
infinite-dimensional Banach space, empty interior of the set of
bounded point evaluations suffices for density of the cyclic
\(r\)-tuples \cite[p.~206, after (12), and Theorem~10]{EMZ}.
This proves the complex density assertion at width \(r\).
El Guendafi, Mbekhta and Zerouali credit the density criterion to
Herrero and Rodman \cite{HR} in \cite[pp.~199 and~203]{EMZ}.
For finite \(X\), density follows directly from a nonvanishing
controllability minor. At any \(m>r\) it suffices to vary the first
\(r\) columns. This argument starts with finite \(m_*(A)\).
The existence bound \eqref{eq:inputbound} and the real interval
criterion require separate arguments.

\section{Restrictions to the graph of the spectrum}\label{sec:quotients}

To prove sufficiency we will need to retain an eigenvalue at some
parameter points while discarding it at others. This is possible by
taking quotients of the space of continuous states. We first describe
their norms, then show how bounded spectral projections permit continuous
coefficients in a polynomial approximation problem. We construct
columns satisfying all the joint rank tests and give a criterion
for a prescribed number of columns without a projection bound.

\subsection{The quotient norm and the individual fibres}

Let \(\Sigma=\{(x,z):z\in\sigma(A(x))\}\), a compact subset of
\(X\times\C\). A closed subset \(\Gamma\) of \(\Sigma\) determines the
sets \(\Gamma_x=\{z:(x,z)\in\Gamma\}\) and
\(Y_\Gamma=\bigcup_x\Gamma_x\). We use complex spaces throughout the
construction. For real systems the subsets \(\Gamma\) are invariant
under \((x,z)\mapsto(x,\bar z)\), and real classes are the fixed points
of conjugation. They always have real representatives by averaging.

\begin{definition}
For \(\Gamma\subset\Sigma\) closed put\label{def:quotients}
\[
 \begin{aligned}
 H_\Gamma(x)&=\bigcap_{z\in\Gamma_x}\ker P_z(x),
 &Q_\Gamma(x)&=\C^n/H_\Gamma(x),\\
 H_\Gamma&=\{e\in E:e(x)\in H_\Gamma(x)\text{ for all }x\},
 &E[\Gamma]&=E/H_\Gamma .
 \end{aligned}
\]
An empty intersection is \(\C^n\). Denote by \(A_\Gamma\) the operator
induced by \(A\), and by \(P_z^\Gamma(x)\) the projection induced by
\(P_z(x)\) on \(Q_\Gamma(x)\), for \(z\in\Gamma_x\).
Set \(M_\Gamma(x,z)=\norm{P_z^\Gamma(x)}\).
For \(\Lambda\subset\Gamma\) closed write \(e|_\Lambda\) for the image
of \(e\in E[\Gamma]\) in \(E[\Lambda]\).
\end{definition}

These are Banach space quotients, since the indicated kernels are
closed. At a single point of the graph, write
\(Q_z(x)=\C^n/\ker P_z(x)\) and let \(e_{x,z}\) be the corresponding
class of the value at \(x\). The quotient norms matter when angles
between eigenspaces tend to zero.

\begin{lemma}\label{lem:quotnorm}
For \(e\in E[\Gamma]\) write \(e(x)\) for its class in \(Q_\Gamma(x)\).
Then
\begin{equation}\label{eq:est-quot}
 \norm e=\sup_{x\in X}\norm{e(x)},\qquad
 \norm{P_z^\Gamma(x)e(x)}
       \le M_\Gamma(x,z)\norm{e_{x,z}} .
\end{equation}
Restrictions to smaller closed subsets are quotient maps, and the norms
of the retained projections cannot increase. If
\(\Gamma_j\downarrow\Lambda\) are closed subsets of \(\Sigma\), then
\begin{equation}\label{eq:decreasing}
 H_\Lambda=\cl{\bigcup_j H_{\Gamma_j}} .
\end{equation}
\end{lemma}

\begin{proof}
We give the local extension argument for the kernels. Fix \(x_0\).
Separate the distinct roots of \(A(x_0)\) by disjoint small closed
disks. On a neighborhood of \(x_0\) all roots stay in their interiors,
and the projection for a disk \(D_0\) is
\begin{equation}\label{eq:riesz}
 \frac{1}{2\pi\ii}\int_{\partial D_0}(\zeta I-A(x))^{-1}\dd\zeta .
\end{equation}
This follows by integrating the finite resolvent expansion on each
Jordan block. The projection is continuous there. A disk about a root
outside \(\Gamma_{x_0}\) may be chosen so that its product with a
closed neighborhood of \(x_0\) misses \(\Gamma\). Applying the sum of
these discarded cluster projections to any \(h\in H_\Gamma(x_0)\)
extends \(h\) to a local continuous section with values in
\(H_\Gamma(x)\).

Given a representative of \(e\), take a best approximation to its
value at \(x_0\) in \(H_\Gamma(x_0)\) and extend that approximation
locally. On a smaller neighborhood the error is at most
\(\sup_x\norm{e(x)}+\eps\). A finite partition of unity gives a global
element of \(H_\Gamma\) with this bound. The reverse norm inequality
is immediate. The projection \(P_z^\Gamma(x)\) factors through the
further quotient \(Q_z(x)\), with the same operator norm, giving the
second inequality in \eqref{eq:est-quot}. The assertions about
restriction follow from nested kernels and the quotient norm.

For \eqref{eq:decreasing}, apply the local extension construction to
\(e\in H_\Lambda\), using \(h=e(x_0)\). Each of the finitely many
closed products missing \(\Lambda\) also misses some \(\Gamma_j\) by
compactness. Taking a finite cover and a common sufficiently large
\(j\), the partition of unity now approximates \(e\) within \(\eps\)
by an element of \(H_{\Gamma_j}\). The opposite inclusion follows
from \(\Lambda\subset\Gamma_j\).
\end{proof}

In the graph constructions of Sections~\ref{sec:quotients}--\ref{sec:criticaljets}
we assume \(D<\infty\). A class \(e\in E[\Gamma]\) has two useful
evaluations. At fixed \(x\), the class \(e(x)\in Q_\Gamma(x)\)
retains all the selected roots of the single matrix \(A(x)\).
At fixed \(z\in Y_\Gamma\), we collect the single-root classes
\(e_{x,z}\) from every parameter with \((x,z)\in\Gamma\). Put
\begin{equation}\label{eq:fibres}
 E_\Gamma(z)=\bigoplus_{x:(x,z)\in\Gamma} Q_z(x),\qquad
 e_z=(e_{x,z})_{x:(x,z)\in\Gamma},
 \qquad \norm{e_z}=\max_{x:(x,z)\in\Gamma}\norm{e_{x,z}} .
\end{equation}
The map \(E[\Gamma]\to E_\Gamma(z)\), \(e\mapsto e_z\), is onto by
interpolation at finitely many points. For fixed \(e\), the function
\(z\mapsto\norm{e_z}\) is upper semicontinuous. Indeed, for any
representative \(e^0\),
\[
 \norm{e_{x,z}}=\max\{|b e^0(x)|:|b|=1,\ b(A(x)-zI)^n=0\}.
\]
These rows span the annihilator of \(\ker P_z(x)\), as is seen in
Jordan coordinates, and their graph over \(\Gamma\) is compact.
Thus the maximum in \eqref{eq:fibres} is upper semicontinuous.
Write \(M=\sup_\Gamma M_\Gamma\) for nonempty \(\Gamma\).
On the empty graph set \(M=1\) and \(\sup_z\norm{e_z}=0\).
If \(M<\infty\), then
\begin{equation}\label{eq:fibre-norm}
 \sup_z\norm{e_z}\le\norm e\le nM\sup_z\norm{e_z}.
\end{equation}
The second inequality follows by summing the retained projections in
\eqref{eq:est-quot} at each parameter point.

\subsection{Continuous coefficients for truncated Taylor polynomials}

Suppose now that \(M_\Gamma\) is bounded. Write \(Y'=Y_\Gamma\).
We first explain how a scalar continuous function \(f\) on \(Y'\)
acts on \(E[\Gamma]\). On pointwise quotients the formula is
\begin{equation}\label{eq:scalar-action}
      (\pi(f)e)(x)=\sum_{z\in\Gamma_x} f(z)P_z^\Gamma(x)e(x).
\end{equation}
In particular, \((\pi(f)e)_z=f(z)e_z\).
To see that \eqref{eq:scalar-action} defines a class, take the disks
at \(x_0\) used for \eqref{eq:riesz}. In each retained cluster replace
\(f(z)\) by its value at the center. Clusters discarded at \(x_0\)
have no retained roots nearby. The replacement is represented locally
by a continuous function, since the entire cluster projection induces
the sum of the retained projections on the quotient. The error is
bounded by \(nM\norm e\) times the largest oscillation of \(f\) in
these disks. With arbitrarily small disks, finite partitions of unity
give uniform approximations by classes. The image of the complete
space \(E[\Gamma]\) in the product with supremum norm is closed by
\eqref{eq:est-quot}. This proves the assertion. Formula
\eqref{eq:scalar-action} defines a bounded unital algebra homomorphism.

Write \(N=A_\Gamma-\pi(z)\), with \(z\) denoting the coordinate
function. Then \(N\) commutes with \(\pi(f)\) and \(N^n=0\). On
\(E_\Gamma(z)\) the induced operator \(N_z\) is the nilpotent part
at that eigenvalue. We use \(L=n\), or \(L=1\) when all retained
roots are semisimple. More generally any \(L\ge1\) with \(N^L=0\)
will do.

\begin{definition}\label{def:jet}
Let \(\bR=\C[u]/(u^L)\), with norm the sum of the absolute values
of the coefficients. Vectors of coefficients use the sum of their
Euclidean norms. The jet of a polynomial is
\[
       \pjet p(z)=p(z+u)=\sum_{r=0}^{L-1}\frac{p^{(r)}(z)}{r!}u^r .
\]
For \(G=\sum_{r<L}G_r u^r\in C(Y',\bR)\) and \(m\) state columns
\(B=(B_1,\ldots,B_m)\) in \(E[\Gamma]\), define
\begin{equation}\label{eq:action}
 \rho(G)=\sum_{r<L}\pi(G_r)N^r,\qquad
 B[V]=\sum_{j=1}^{m}\rho(V_j)B_j
       \quad\bigl(V\in C(Y',\bR^m)\bigr).
\end{equation}
The corresponding action at \(z\) is written \(B_z[v]\), with \(N_z\)
in place of \(N\) and \(v\in\bR^m\).
\end{definition}

By \eqref{eq:action}, \(\rho\) is a bounded homomorphism and
\(\rho(\pjet p)=p(A_\Gamma)\). Even when the projections are
unbounded, the closed polynomial span is defined by
\[
 \cM_\Gamma(B)=\cl{\left\{\sum_{j=1}^m p_j(A_\Gamma)B_j:
                         p\in\C[z]^m\right\}}\subset E[\Gamma].
\]
We say the columns \emph{generate} on \(\Gamma\) when this is all
of \(E[\Gamma]\). With bounded projections the sum equals
\(B[\pjet p]\). For real columns the fixed real part of the span
closure is the closure obtained with real polynomials, by averaging
with the conjugate. Generation is then equivalent to density in
the fixed real subspace with real polynomials. Conjugation on jets
reflects their coefficients by \(G\mapsto G^\#\) and fixes \(u\).

At a retained value write
\[
 d_\Gamma(z)=\sum_{x:(x,z)\in\Gamma}\dim_\C\ker(A(x)-zI),\qquad
 D_\Gamma=\sup_{z\in Y'}d_\Gamma(z).
\]
For the empty graph take \(D_\Gamma=0\).
We use \Def{def:rank} on \(\Gamma\) by taking just the rows belonging
to these points. The rows act on classes because they vanish on the
discarded subspaces.

\begin{lemma}\label{lem:module}
Suppose \(M_\Gamma\) is bounded. If \(B\) satisfies the joint rank
condition on \(\Gamma\), then
\(v\mapsto B_z[v]\) maps \(\bR^m\) onto \(E_\Gamma(z)\) for every
\(z\in Y'\). Moreover,
\(\{B[V]: V\in C(Y',\bR^m)\}\) is dense in \(E[\Gamma]\).
For real columns and real targets one can use symmetric \(V\).
\end{lemma}

\begin{proof}
The dual of \(E_\Gamma(z)/N_z E_\Gamma(z)\) consists of the retained
left eigenrows, so this quotient has dimension \(d_\Gamma(z)\). The
columns span it by the joint rank condition. Write a given vector as
a constant combination of the columns plus \(N_z e'\) and repeat for
\(e'\). Since \(N_z^L=0\), the resulting expression is \(B_z[v]\).

For a target \(e\), solve this equation for \(e_z\) at each point.
With \(v\) held constant, the fibre error is upper semicontinuous,
so it is small throughout a neighborhood. Combining finitely many
such constants with a partition of unity on \(Y'\) and using
\eqref{eq:fibre-norm} gives the claimed density. For a real target,
average \(V\) with \(V^\#\).
\end{proof}

\subsection{Simultaneous rank by small perturbations}

To apply \Lem{lem:module} we first arrange the joint ranks. The
following elementary selection argument allows the rank of the
constraint to vary. In the planar case the exceptional set may be dense.

\begin{lemma}\label{lem:avoidance}
Let \(Z\) be a compact subset of the plane, and let
\(\{(z,a):z\in Z,\ a\in T_z\}\subset Z\times\R^q\) be compact.
Suppose every nonempty \(T_z\) lies in an affine subspace of real
codimension at least two. Except on a set of empty planar interior,
suppose the codimension can be taken at least three. For each
\(\eps>0\) there is a continuous \(f:Z\to\R^q\) with
\(|f(z)|<\eps\) and \(f(z)\notin T_z\) everywhere.
\end{lemma}

\begin{proof}
Set \(T_z=\varnothing\) off \(Z\) in a large closed rectangle.
The allowed sets \(O_z=\{a:|a|<\eps\}\setminus T_z\) have open graph
relative to the rectangle. They are nonempty and path connected.
Indeed, a point on the containing affine subspace can first be
moved slightly off it while staying in \(O_z\). Two points off
the subspace can be joined by a broken line through a generic third
point in the ball. When the codimension is at least three, every
loop in \(O_z\) also bounds a disk there. Approximate the loop
by a polygon closely enough for the straight homotopy to avoid
\(T_z\). Perturb its vertices slightly and cone the polygon to an
additional point inside the ball. In normal coordinates to the affine
subspace, with origin on it, the three projected vertices of each
triangle can be chosen linearly independent. Thus the triangles
miss the subspace. If \(T_z\) is empty, convexity suffices.

Take a finite closed cover by sets \(C_i\) whose interiors cover the
rectangle, each with a constant \(a_i\) allowed on a neighborhood.
At a given point \(z\) choose paths in \(O_z\) joining each pair of
constants for which \(z\in C_i\cap C_j\). The paths are allowed
throughout some neighborhood \(U_z\), by compactness of their images.
Shrink \(U_z\) to miss every \(C_i\) not containing \(z\).

Triangulate the rectangle finely enough that the closed star of each
vertex lies in one \(C_i\), and the union of the triangles incident
to any edge lies in one \(U_z\). This is possible by Lebesgue numbers.
Use the corresponding constants at vertices. For each edge use the
path chosen at the center \(z\) of its \(U_z\). Both endpoint labels
occur at that center by construction. Thus each triangular boundary
loop is allowed throughout its closed triangle.

In the interior of each triangle take a point outside the exceptional
set. Fill the loop at this point. The filling remains allowed on a
small similar triangle about the point by openness and compactness.
On the intervening annulus use the boundary values, constant along
rays from that point. These extensions agree on common edges.
Restriction to \(Z\) proves the lemma.
\end{proof}

\paragraph{Interval variant of \Lem{lem:avoidance}.}
For compact \(Z\subset\R\) the same conclusion holds if the
codimensions are at least one everywhere and at least two outside
a set with empty interior in the line. Extend by empty forbidden sets to an
interval. As in \Lem{lem:avoidance}, choose constant values at the
vertices of a fine partition, allowed on both adjoining intervals.
In the interior of each small interval choose a point outside the
exceptional set and join its two prescribed values in \(O_z\).
By openness, this path is allowed on a short subinterval about
that point. On either side keep the corresponding endpoint value.

In the relative rank problem we prescribe columns over a closed set
of spectral values. For closed \(F\subset\C\) put
\[
 \Gamma(F)=\{(x,z)\in\Gamma:z\in F\},\qquad
 B|_{\Gamma(F)}\in E[\Gamma(F)]^m
            \quad\text{for } B\in E[\Gamma]^m .
\]
Thus a restriction to \(F\) prescribes quotient classes at the
retained occurrences of its values. For instance, prescribing the
restriction to \(Y'\cap\R\) at a matrix with both real and nonreal
roots leaves its nonreal generalized eigenspaces out of the quotient.
Every prescription has an extension by \Lem{lem:quotnorm}.

\begin{proposition}\label{prop:genericrank}
Suppose \(M_\Gamma\) is bounded and \(D_\Gamma\le m\).
For \(F\subset Y'\) closed, possibly empty, let \(B^0\in E[\Gamma(F)]^m\)
satisfy the joint rank condition on \(\Gamma(F)\). Assume
\(S_\Gamma\setminus F\) has empty planar interior, where
\(S_\Gamma=\{z\in Y':d_\Gamma(z)=m\}\). The columns satisfying the
joint rank condition on all of \(\Gamma\) form a dense \(G_\delta\)
in the closed affine space
\[
             \{B\in E[\Gamma]^m:B|_{\Gamma(F)}=B^0\}.
\]

For real columns, take symmetric \(F\) and real prescribed data.
Retain the hypothesis that \(S_\Gamma\setminus F\) has empty planar
interior. The same relative statement holds if, in addition,
\((S_\Gamma\cap\R)\setminus F\) contains no nondegenerate interval.
\end{proposition}

\begin{proof}
We identify the left eigenfunctionals of \(A_\Gamma\) at \(z\).
Pulled back to \(E\), they have the form \eqref{eq:rows}, by the
range argument in \Lem{lem:compacttests}. A missing root cannot
contribute a row, since the local kernel extensions in the proof of
\Lem{lem:quotnorm} allow arbitrary values in its generalized
eigenspace at that point and zero at the other points of \(X_z\).
Conversely the retained left rows all descend to the quotient.
Thus the eigenfunctional space has dimension \(d_\Gamma(z)\) and
every such functional satisfies
\(\ell\pi(f)=f(z)\ell\).

\Case{Complex columns}
Exhaust \(Y'\setminus F\) by a countable family of compact sets
\(Z\). Fix one \(Z\), one \(g\) from a countable dense subset of
\(E[\Gamma]\), and an integer \(j\ge1\). Consider
\[
 \mathcal D=\{(z,\ell):z\in Z,\ \norm{\ell}\le j,\
           \ell(g)=1,\ \ell A_\Gamma=z\ell\}.
\]
It is compact for the weak-star topology in the second variable.
The condition \(\ell B\ne0\) throughout \(\mathcal D\) is open
in \(B\). The intersection of these conditions over all \(Z,g,j\)
is exactly the desired condition off \(F\), since a nonzero
functional can be normalized at some \(g\).

Given initial columns \(U\), perturb them by
\(U_i\mapsto U_i+\pi(f_i)g\). The forbidden values of
\(f=(f_1,\ldots,f_m)\) at \(z\) are
\[
            T_z=\{-\ell U:(z,\ell)\in\mathcal D\}.
\]
Their graph is compact. When nonempty, \(T_z\) is contained in
a complex affine subspace of dimension at most \(d_\Gamma(z)-1\),
since \(\ell(g)=1\). Its real codimension is at least two everywhere
and at least four off \(S_\Gamma\). By \Lem{lem:avoidance} there
is an arbitrarily small continuous choice avoiding \(T_z\) on \(Z\).
Extend it continuously to \(Y'\), zero on \(F\), with arbitrarily
small norm by coordinatewise extension. By boundedness of \(\pi\)
the columns have changed arbitrarily little. Each open condition
is dense, so the Baire category theorem gives the assertion.

\Case{Real columns}
For nonreal \(z\) use compact sets \(Z\) in the open upper half-plane
off \(F\). Extend \(f\) with support in that half-plane disjoint
from \(F\), and add
\(\pi(f_i)g+\overline{\pi(f_i)g}\) to each real column. Here the
bar denotes conjugation on state classes. The reflected summand
vanishes on \(Z\), and the lower half-plane follows by reflection.
For the remaining real values use real eigenfunctionals and real
\(g\) in the same argument. The real dimension of the space of
functionals is \(d_\Gamma(z)\), since it complexifies to the full
space at a real eigenvalue. The forbidden sets have real codimension
at least one, and at least two off \(S_\Gamma\). We use the
interval variant immediately after the proof of \Lem{lem:avoidance}.
We then extend the real perturbation functions symmetrically and
apply Baire in the real affine space.
\end{proof}

\subsection{A test for a prescribed number of columns without a projection bound}

For the full graph \(\Sigma\) we can obtain the simultaneous ranks
without a uniform projection bound. The key is that every finite
fibre can be included in a single compact subset where the projections
are bounded.

\begin{corollary}\label{cor:rankfree}
Suppose \(D\le m\), \(S\) has empty planar interior and, over \(\R\),
\(S\cap\R\) contains no nondegenerate interval. Then the continuous
\(m\)-column matrices satisfying the joint rank condition everywhere
are a dense \(G_\delta\).
\end{corollary}

\begin{proof}
For every positive integer \(j\) put
\[
 \Gamma_j=\{(x,z)\in\Sigma:
       |\lambda-z|\ge1/j\ \text{for all }\lambda\in\sigma(A(x))
                                            \setminus\{z\}\}.
\]
These graphs are closed by continuity of the multiset of roots.
The projection norms on \(\Gamma_j\) are uniformly bounded for
each fixed \(j\). In \eqref{eq:riesz} take radius \(1/(2j)\) about
\(z\), so the determinant of \(\zeta I-A(x)\) has modulus at
least \((2j)^{-n}\) on the circle. The adjugates are uniformly
bounded there. By \Lem{lem:quotnorm} the bound passes to the
retained projections. Since \(S_{\Gamma_j}\subset S\), apply
\Prop{prop:genericrank} on each \(\Gamma_j\) with no prescription.
The restriction of arbitrary columns is an open surjection, also
on the real forms by averaging representatives. Pull back the
countably many dense open conditions. For any \(z\) the whole
fibre lies in some \(\Gamma_j\), since \(X_z\) is finite.
This proves the assertion.
\end{proof}

The rank conditions give generation if the closed polynomial span
is invariant under multiplication by scalar continuous functions.
A related approach for a specified real system in block diagonal form
is due to Miao, Cheng and Li \cite[Theorem~3.8]{MiaoChengLi}. Their
finite-system criterion assumes invariance of the algebraic span of
the polynomial profiles under multiplication by the matrix \(A^*\)
in their equation~(3.2). Here we vary the columns and test invariance
of the closed span on a fixed countable list of real continuous
functions \(\varphi_i\) separating the points of \(X\). One can
take distances to a countable dense set, or the coordinate functions
for a compact subset of Euclidean space.

\begin{definition}\label{def:defect}
For \(p\in\F[z]^m\) and a test matrix \(U\in C(X,\F^{n\times m})\),
stack the columns of \(U\) vertically into \(\mathbf u\), and put
\begin{align}
 W_i(p)&=\big(p_1(A)-\varphi_i I_n,\ p_2(A),\ldots,p_m(A)\big),
                   \label{eq:Wi}\\
 \omega_i(U)&=\inf_{p\in\F[z]^m}
   \ \sup_{x\in X}
 \left|\left[\big(I_n+W_i(p)W_i(p)^*\big)^{-1/2}
                    W_i(p)\mathbf u\right](x)\right| .\label{eq:defect}
\end{align}
All matrix operations inside the supremum are pointwise.
\end{definition}

Only the first block of \eqref{eq:Wi} involves the test function.
Permuting the columns of \(U\) will test the other blocks. The
normalization permits approximation after arbitrarily small changes
of the columns even when the polynomial matrices are large.

\begin{theorem}\label{thm:defect}
Let \(A\) be any continuous drift and fix \(m\ge1\).
Controllable \(m\)-column matrices are dense if and only if
\[
 \begin{gathered}
 D\le m,\qquad \inter S=\varnothing,\qquad
 \text{over }\R,\ S\cap\R\text{ contains no nondegenerate interval},\\
 \omega_i(U)=0\quad\text{for all } i\text{ and every } U
                \text{ in a fixed countable dense set of test matrices}.
 \end{gathered}
\]
Over \(\C\), or over \(\R\) if \(S\cap\R\) contains no nondegenerate
interval, this is also a criterion for \(m_*(A)\le m\).
\end{theorem}

\begin{proof}
If \(D=\infty\), both density and the first condition fail by
\Prop{prop:rank}. Assume \(D<\infty\).
For any \(n\times nm\) matrix \(W\) and vector \(u\),
\begin{equation}\label{eq:minimum}
 |(I+WW^*)^{-1/2}Wu|^2
     =\min_v \big(|v-u|^2+|Wv|^2\big),
 \qquad v_{\min}=(I+W^*W)^{-1}u.
\end{equation}
Completing the square gives the identity, using
\(I-(I+W^*W)^{-1}=W^*(I+WW^*)^{-1}W\).
The minimizing vector depends continuously on \(W,u\). Also
\(\norm{(I+WW^*)^{-1/2}W}\le1\), so \(\omega_i\) is
\(1\)-Lipschitz in the uniform norm of the stacked columns.
Thus testing a dense set tests all \(U\).

\Case{Necessity}
The spectral conditions follow from Propositions~\ref{prop:rank},
\ref{prop:necessary} and~\ref{prop:generic}. Approximate any \(U\)
by a controllable \(V\), and approximate \(\varphi_i V_1\) by a
polynomial combination of the columns of \(V\). In \eqref{eq:minimum}
take \(W=W_i(p)\) and \(v\) the stacked columns of \(V\). This gives
\(\omega_i(U)=0\).

\Case{Sufficiency}
For each \(i\) and each \(\eps>0\), the condition that
\(\varphi_i V_1\) be approximable within strict error \(\eps\) by
a polynomial combination of \(V\) is open in \(V\). It is dense by
\eqref{eq:minimum} since the pointwise minimizers form a continuous
tuple arbitrarily close to \(U\) when the expression in
\eqref{eq:defect} is small. Permute the columns and take the Baire
intersection over all \(i\), columns and reciprocal integer errors,
together with the dense \(G_\delta\) of Corollary~\ref{cor:rankfree}.

For each tuple \(B\) in the intersection,
\(\varphi_i B_j\in\cM(A,B)\) for every \(i,j\). Multiplication by
\(\varphi_i\) commutes with \(A\), so \(\cM(A,B)\) is invariant
under it. By Stone--Weierstrass, the unital algebra generated by
these real functions is uniformly dense in the real continuous
functions. Thus the span closure is a \(C(X,\F)\)-module. By
\Prop{prop:rank} on the single sample \(\{x\}\) and Cayley--Hamilton,
\[
              T_x=(B(x),A(x)B(x),\ldots,A(x)^{n-1}B(x))
\]
has full row rank. The right inverse \(T_x^*(T_xT_x^*)^{-1}\) is
continuous in \(x\), so every continuous state belongs to this module.
This proves density, and the assertion on existence follows from
\Prop{prop:generic}.
\end{proof}

The test \eqref{eq:defect} uses only \(A\) and prescribed data.
A strictly positive infimum rules out all controllable tuples
in a neighborhood of \(U\) by \eqref{eq:minimum}. The degrees
are unrestricted, so the criterion gives no finite degree bound.

\section{Polynomial jets with one additional direction}\label{sec:jets}

The continuous coefficients in \Lem{lem:module} vary freely over the
spectrum. For a common control they must be replaced by jets of
polynomials. We prove an approximation result that allows one error
direction \(v(z)\). In \Sec{sec:bounded} the columns will be chosen
to annihilate this direction wherever the error can be nonzero.

For a compact \(Y'\subset\C\) and a compact \(K\subset\C\) put
\[
 I_K=\{c\in C(Y',\bR):c|_{Y'\cap K}=0\}.
\]
Here \(K\) need not lie in \(Y'\) and may be empty. We write
\(I_K^m\) for the Cartesian product of \(m\) copies of this ideal.
All closures in this section use the coefficient norm of \Def{def:jet} uniformly on
the indicated set.

\begin{theorem}\label{thm:relativejets}
Let \(m,L\ge1\). There is a dense \(G_\delta\) subset of
\(C(Y',\bR^m)\) each of whose members \(v\) satisfies
\begin{equation}\label{eq:relativejets}
 I_K^m\ \subset\
 \cl{\big\{\pjet p+v c:p\in\C[z]^m,\ c\in I_K\big\}}
\end{equation}
for every compact \(K\) with connected complement. If \(Y'\) is
symmetric, the same assertion holds in the space of symmetric \(v\)
for all symmetric such \(K\). In the latter assertion
\eqref{eq:relativejets} still holds for complex targets. For symmetric
targets \(p\) can have real coefficients and \(c\) can be symmetric.
\end{theorem}

The proof has three ingredients. On a suitable graph a polynomial
can approximate arbitrary jets. Across adjacent translates we use
two transitions to approximate a target up to a multiple of \(v\).
Finally, inversion at points outside the support of a measure
localizes this construction to the complement of \(K\).

\subsection{Independent derivatives on a graph}

On a line segment the integral of the first derivative determines
the change of the value. On a Jordan arc, independence of the value
and first derivative occurs in an example of Bishop \cite{Bishop},
as described in \cite[Example~6.2]{DalesFeinstein}. Armeniakos,
Kotsovolis and Nestoridis \cite[Definitions~2.2 and~2.3, Remark~2.4]{AKN}
consider completion in the topology of uniform convergence of
each derivative. We need a graph on which all finite orders can
be prescribed independently, and will use it together with all
its translates.

\begin{lemma}\label{lem:graph}
For any nondegenerate compact interval \(I\subset\R\) there are
continuous real functions \(\phi\) of arbitrarily small uniform norm
such that for every \(L\ge1\) and every \(t\in\R\),
\[
 \{\pjet p(x+\ii\phi(x)+\ii t):p\in\C[z]\}
       \quad\text{is dense in } C(I,\bR).
\]
\end{lemma}

\begin{proof}
It suffices to work with \(t=0\), by translating the polynomial.
For \(g\in C(I,\C)\) and \(\eps>0\), ask for a polynomial \(p\)
such that, uniformly for \(z=x+\ii\phi(x)\), \(x\in I\),
\[
 |p(z)-g(x)|<\eps,\qquad |p^{(j)}(z)|<\eps\quad(1\le j<L).
\]
This is open in \(\phi\). We prove by induction
on \(L\) that in every open ball in \(C(I,\R)\) a piecewise linear
\(\phi\) meets the requirement. When \(L=1\), a polygonal graph has
empty interior and connected complement, so \eqref{eq:lavrentiev}
applies.

For \(L\ge2\) put \(l=L-2\). Choose a piecewise linear \(\phi_0\)
in the ball and a polynomial \(P\) attaining errors less than
\(\eps/2\) through order \(l\). Set
\[
 z_0(x)=x+\ii\phi_0(x),\qquad V(x)=P^{(l)}(z_0(x)).
\]
On a uniform mesh of size \(h\) add alternating values
\(\sqrt h,-\sqrt h\) to \(\phi_0\) at the nodes and interpolate
linearly, obtaining \(\phi_h\). Then \(z_h=x+\ii\phi_h\) tends
uniformly to \(z_0\), and each of its mesh segments has length at
least \(\sqrt h\) for small \(h\), since \(\phi_0\) is Lipschitz.

On each mesh interval interpolate the endpoint values of \(V\) using
the transition \(3s^2-2s^3\) in the relative coordinate \(0\le s\le1\).
The resulting \(V_h\) tends uniformly to \(V\) and has a Lipschitz
bound independent of \(h\). Its derivative along the polygon,
\(W_h=\dd V_h/\dd z_h\), extends by zero at all nodes and satisfies
\(\norm{W_h}_\infty=O(\sqrt h)\). Indeed, the change of \(V\) between
nodes is \(O(h)\), while the denominator in the relative coordinate
has modulus at least \(\sqrt h\).

Use \(V_h\) as the derivative of order \(l\) and integrate successively
along \(z_h\), prescribing the old values \(P^{(j)}(z_0(a))\),
\(j<l\), at \(a=\min I\). The resulting functions converge uniformly
to \(P^{(j)}(z_0(x))\). To check this despite the lengths of the
polygons, the only terms besides the initial Taylor polynomials are
\begin{equation}\label{eq:stieltjes}
 \int_a^x\frac{(z_h(x)-z_h(t))^{l-j-1}}{(l-j-1)!}
                           V_h(t)\dd z_h(t),\qquad j<l .
\end{equation}
Integration by parts, using the kernel of power \(l-j\), gives an
endpoint term and an integral against \(\dd V_h\). The variation
of \(V_h\) is uniformly bounded, so replacing \(z_h\) in this new
kernel by \(z_0\) costs \(o(1)\) uniformly. With \(z_0\) fixed,
integrate by parts again and use \(V_h\to V\) and the finite length
of \(z_0\). The limit is \eqref{eq:stieltjes} with \(z_0,V\), as
claimed. When \(l=0\) no integration is needed here.

Fix a sufficiently small \(h\). Approximate \(W_h\) by a polynomial
on this polygon using \eqref{eq:lavrentiev}. Take polynomial
primitives with the initial values just prescribed and \(V_h(a)\)
at order \(l\). As the polygon now has fixed finite length,
successive integrations have arbitrarily small errors. This proves
the induction.

Take a Baire intersection for a countable dense family of \(g\),
all positive reciprocal integer errors and all \(L\). For each
\(\phi\) in the intersection the closed algebra of jets contains
all continuous scalar functions in degree zero. It contains
\(z+u\), hence also \(u\) by subtraction of the degree-zero
function \(z\) on the graph. Multiplying by powers of \(u\) gives
the full assertion.
\end{proof}

\subsection{Joining approximations on adjacent graphs}

To localize \eqref{eq:relativejets}, we allow a small change of the
prescribed column \(V_*\) and control the scalar polynomial
multiplying its replacement. In this subsection \(a<b\) are real
and \(y=\Im z\).

\begin{lemma}\label{lem:half}
Let \(Z\subset\C\) be compact and \(V_*,H_*\in C(Z,\bR^m)\), with
\(H_*=0\) on \(Z\cap\{y\le b\}\). For every \(\eps>0\) there
are \(V\in C(Z,\bR^m)\), \(p\in\C[z]^m\), \(q\in\C[z]\) such that
\[
 \norm{V-V_*}_Z<\eps,\qquad
 \norm{\pjet p+V\pjet q-H_*}_Z<\eps,\qquad
 \norm{\pjet q}_{Z\cap\{y\le a\}}<\eps .
\]
One can require \(V=V_*\) on \(Z\cap\{y\le a\}\).
\end{lemma}

\begin{proof}
Extend the data to a closed rectangle \(Q\) containing \(Z\) in its
interior and crossing both lines \(y=a,b\), and then to a larger
rectangle, prescribing \(H_*=0\) throughout \(y\le b\). This is possible by extending from the union
of \(Z\) and the closed lower part. Take \(\phi\) as in
\Lem{lem:graph} on the larger horizontal interval, with
\(\norm\phi_\infty<(b-a)/10\). Use the transverse coordinate
\(\tau=y-\phi(x)\) and put \(\tau_0=(a+b)/2\).
We first construct continuous jet models \(V,H\) for \(V_*,H_*\)
on bands of \(\tau\). We then choose a polynomial column \(p\)
and a scalar polynomial \(q\) so that the single residual
\(\pjet p+V\pjet q-H\) is uniformly small.

\Case{Step 1. Polynomial models and transitions}
For each level of \(\tau\), \Lem{lem:graph} gives polynomial columns
whose jets approximate \(V_*,H_*\) on that level in the larger
rectangle. For a partial graph, first extend the data along the graph.
Strict error bounds persist on an open interval of levels by compactness.
At \(\tau_0\) take the target polynomial to be zero. Subdivide the
compact range above \(\tau_0\) so that each closed subinterval and a
neighborhood of it use a single pair \(V_i,H_i\) of polynomial
columns, starting with the pair at \(\tau_0\). This is possible by a
Lebesgue number and a short initial interval. Denote the resulting
jet models by \(V,H\). For the moment, extend the initial models
below \(\tau_0\), where \(H=0\).

At each common endpoint take a small interval where both pairs
approximate the data. Inside it place two disjoint closed transition
bands, leaving open intervals between and on both sides. With
\(\Delta H=H_{i+1}-H_i\) and a small \(\eta>0\) let
\(\widetilde V=V_i+\eta\Delta H\).
In the first band linearly interpolate the jets of the pair
\((V_i,H_i)\) to those of \((\widetilde V,H_{i+1})\) in the coordinate
\(\tau\). In the second band interpolate to
\((V_{i+1},H_{i+1})\), keeping the target fixed. Between bands use
the indicated constant choice of polynomial pair. The construction
is shown in Figure~\ref{fig:transitions}. On each band there is an identity
\begin{equation}\label{eq:band}
                   H=\pjet D+\lambda V
\end{equation}
with \(D\) a polynomial column and \(\lambda\) constant. In the first
band \(D=H_i-\eta^{-1}V_i,\ \lambda=\eta^{-1}\). In the second
\(D=H_{i+1},\ \lambda=0\). On the adjacent intervals
\eqref{eq:band} holds as an identity of the corresponding polynomial
models. By first choosing small approximation errors and then small
\(\eta\), we obtain \(\norm{H-H_*}<\eps/3\) and
\(\norm{V-V_*}<\eps\) for \(\tau\ge\tau_0\), and also just below
\(\tau_0\). The target estimate holds on the entire rectangle.

\begin{figure}[tbp]
 \centering
\begin{tikzpicture}[x=1cm,y=1cm,font=\small]
  \fill[curveblue!11] (3.0,0) rectangle (5.6,2.15);
  \fill[curveorange!12] (7.25,0) rectangle (9.85,2.15);
  \draw[black!60] (0.45,0) rectangle (12.45,2.15);
  \foreach \x in {3.0,5.6,7.25,9.85} {
    \draw[black!60,densely dashed] (\x,0) -- (\x,2.15);
  }
  \node[anchor=east] at (0.36,1.58) {\(H\)};
  \node[anchor=east] at (0.36,0.58) {\(V\)};
  \node at (1.7,1.58) {\(H_i\)};
  \node at (1.7,0.58) {\(V_i\)};
  \node at (6.43,1.58) {\(H_{i+1}\)};
  \node at (6.43,0.58) {\(\widetilde V\)};
  \node at (11.17,1.58) {\(H_{i+1}\)};
  \node at (11.17,0.58) {\(V_{i+1}\)};
  \draw[->,line width=0.85pt,curveblue] (3.22,1.58) -- (5.38,1.58)
    node[midway,above] {\(\Delta H\)};
  \draw[->,line width=0.85pt,curveblue] (3.22,0.58) -- (5.38,0.58)
    node[midway,above] {\(\eta\Delta H\)};
  \draw[densely dotted,line width=0.85pt] (7.47,1.58) -- (9.63,1.58)
    node[midway,above] {fixed};
  \draw[->,line width=0.85pt,curveorange] (7.47,0.58) -- (9.63,0.58);
  \node at (4.30,-0.31) {\(q\simeq 1/\eta\)};
  \node at (8.55,-0.31) {\(q\simeq 0\)};
  \draw[->] (0.45,-0.67) -- (12.71,-0.67) node[right] {\(\tau\)};
\end{tikzpicture}
 \caption{Polynomial models for \(H,V\) before taking jets, with the
 two values to be approximated by \(q\).}\label{fig:transitions}
\end{figure}

\Case{Step 2. One scalar multiplier}
On slightly enlarged transition bands approximate each \(\lambda\)
by the same polynomial \(q\), also approximating zero on the closed
lower region \(\tau\le\tau_0\) with a small extra margin. Choose the
enlargements disjoint. Their union in the larger rectangle has
connected complement. From any point of the rectangle outside the
union one can follow the graph of constant \(\tau\) until leaving
the rectangle. Runge approximation applies to the prescribed
constants. Using slightly narrower margins, still positive, and
restricting to a fixed neighborhood of \(Q\) inside the larger
rectangle, Cauchy's inequalities give arbitrarily small errors
also for any fixed number of derivatives.

\Case{Step 3. One polynomial column}
On a region with fixed polynomial pair \(V_i,H_i\) use the holomorphic
column \(H_i-V_i q\), and on each transition band use \(D\).
Extend the regions a little so that their overlaps lie where
\eqref{eq:band} holds for the fixed pair and the estimates of Step~2
apply. The difference on the overlap is \(V_i(\lambda-q)\),
also for the intermediate model \(\widetilde V\) with its own target.
Use a fixed smooth partition to join the columns to a smooth \(p_*\)
on a neighborhood of \(Q\). The cutoffs vary only in the overlaps.
They exist by the positive margins between the closed bands and
the edges of the enlarged bands. No derivative of \(\tau\) is needed.

Write \(\partial_z=(\partial_x-\ii\partial_y)/2\) and
\(\bpartial=(\partial_x+\ii\partial_y)/2\).
The overlap differences tend to zero through order \(L\) as
the error of Step~2 tends to zero. Hence
\begin{equation}\label{eq:smoothjet}
 \norm{\bpartial p_*}_{C^{L-1}}\longrightarrow0,\qquad
 \sum_{r<L}\frac{\partial_z^r p_*}{r!}u^r
                 +V\pjet q-H\longrightarrow0
\end{equation}
uniformly on a fixed neighborhood of \(Q\). For the second limit,
the error on each band is \(V(\pjet q-\lambda)\), and on each
unchanged region it is zero. In an overlap all extra terms contain
a derivative of a cutoff times a small difference of models.

Let \(\chi\) be a smooth cutoff supported in this neighborhood
and equal to one near \(Q\). The kernel \(E_1(z)=1/(\pi z)\) satisfies
\(\bpartial E_1=\delta_0\) in distributions, by integration by parts
off a disk about zero and taking the circular mean on its shrinking
boundary. Thus \(p_*-E_1*(\chi\bpartial p_*)\) is holomorphic near \(Q\).
Transferring the derivatives to \(\chi\bpartial p_*\) and using
local integrability of \(E_1\) shows that the correction tends to
zero through order \(L-1\) on \(Q\). Approximate the holomorphic column on a slightly larger
rectangle by a polynomial \(p\). Cauchy's inequalities and
\eqref{eq:smoothjet} give arbitrarily small error for
\(\pjet p+V\pjet q-H\) on \(Q\).

Finally, below \(\tau_0\) interpolate \(V\) back to \(V_*\) within the
short region where the initial model approximates it, and use \(V_*\)
everywhere lower down. This interpolation is completed above \(y=a\).
The change is bounded independently of \(q\) and multiplied by
\(\pjet q\), which was made arbitrarily small on the whole lower
region. Taking the errors small enough and restricting to \(Z\)
proves the lemma.
\end{proof}

\subsection{Localizing a measure by inversion}

We show how a countable family of applications of \Lem{lem:half}
can treat every compact set \(K\) in \Thm{thm:relativejets}.
The assertion for empty \(Y'\) is immediate. For nonempty \(Y'\) take
\begin{equation}\label{eq:inversion}
 w(z)=\frac{\gamma}{z-z_0},\qquad
 \gamma\ne0,\quad \gamma,z_0\in\mathbb Q+\ii\mathbb Q,\qquad
 Z=Y'\cap\{|z-z_0|\ge\delta\},
\end{equation}
where \(\delta>0\) is rational. The change from jets in the \(w\)
coordinate to jets in the \(z\) coordinate substitutes
\(w(z+u)-w(z)\) for the formal variable. Its linear coefficient
\(w'(z)\ne0\) gives an invertible triangular change in \(\bR\), with
continuous bounded inverse on \(Z\). It respects products and takes
\(\pjet p(w)\) to \(\pjet(p\circ w)(z)\), where jets of rational
functions are defined by the same truncated Taylor formula.

For positive \(c\) define the cap in the original \(z\)-plane by
\(U_c=\{z\ne z_0:\Im w(z)>c\}\). Choose rational \(0<a<b\).
In the symmetric case use only choices for which \(\cl{U_a}\)
lies entirely in one open half-plane bounded by the real axis.
Write \(\widetilde v\) for the restriction of \(v\) to \(Z\)
expressed in the \(w\) coordinate. For every
\(H\in C(w(Z),\bR^m)\) vanishing on \(\{\Im w\le b\}\)
and every \(\eps>0\), require some polynomial column \(p\)
and scalar polynomial \(q\) in \(w\) to satisfy
\[
 \norm{\pjet p+\widetilde v\pjet q-H}_{w(Z)}<\eps,\qquad
 \norm{\pjet q}_{w(Z)\cap\{\Im w\le a\}}<\eps.
\]
It suffices to use a countable dense family of targets and positive
reciprocal integer errors. Each condition is open in \(v\), since
the estimates are strict for fixed \(p,q\). It is dense by
\Lem{lem:half}, since an arbitrarily small change on \(Z\) extends
continuously to \(Y'\) with arbitrarily small norm. In the symmetric
case the change supplied by the lemma vanishes where \(\Im w\le a\). Extend
it within the chosen half-plane, away from the axis, and add its
reflection. On \(Z\) the reflection can change the approximation
only where \(\Im w\le a\), and there its product with \(\pjet q\)
is arbitrarily small. All bounds for this argument may depend on
the fixed coordinate change. Thus these conditions also give a dense
\(G_\delta\) in the symmetric space, for arbitrary complex targets.

Fix \(v\) in this intersection and let \(\mu\) be a continuous
complex-linear functional annihilating the right side of
\eqref{eq:relativejets}. By the Riesz representation theorem it is a
finite tuple of measures on \(Y'\), paired with the coefficients of the
jets. Let \(T\) be the union of their supports, and write \(K^+=K\)
in the complex case. In the symmetric case put \(K^+=K\cup[-R,R]\),
where \(R>\sup_{Y'}|z|\). By \eqref{eq:adjoin}, \(K^+\) has
connected complement.

We claim that \(T\subset K^+\). Otherwise take a path in
\(\C\setminus K^+\) from outside a large disk to a point of
\(T\setminus K^+\), and stop at its first contact \(z_*\) with \(T\).
Choose a rational-coordinate pole \(z_0\) in the unbounded component
of \(\C\setminus T\) arbitrarily close to \(z_*\), and a rational
\(0<\delta<\dist(z_0,T)\). For \(a=1,b=2\) we can arrange
\begin{equation}\label{eq:cap}
                 z_*\in U_b,\qquad \cl{U_a}\cap K^+=\varnothing .
\end{equation}
Indeed, choose the size and phase of \(\gamma\) so that
\[
 2|z_*-z_0|<|\gamma|<\dist(z_0,K^+),\qquad
                \Im\frac{\gamma}{z_*-z_0}>2 ,
\]
taking distance to the empty set as infinite. Then
\(\cl{U_a}\subset\{|z-z_0|\le|\gamma|\}\). In the symmetric case
\(z_*\notin\R\), so we may also require \(|\gamma|<|\Im z_0|\).
The strict inequalities permit rational real and imaginary parts.

We use the following approximation fact for any compact
\(F\subset\C\). If the only possible finite pole of a rational
function \(R_0\) lies in the unbounded component of
\(\C\setminus F\), then
\begin{equation}\label{eq:rationaljets}
 \pjet R_0|_F\in
 \cl{\{\pjet p|_F:p\in\C[z]\}}\quad\text{in }C(F,\bR).
\end{equation}
For a pole, choose a path from it to infinity in \(\C\setminus F\).
A small closed distance neighborhood of \(F\) misses this path.
After filling its bounded complementary components it still misses
the pole. Runge approximation on the filled neighborhood and
Cauchy's inequalities on \(F\) give \eqref{eq:rationaljets}.
In particular \(\mu\) annihilates rational jets with pole only at
\(z_0\), by taking \(F=T\).

Now let a continuous vector of jet coefficients on \(Y'\) be supported
in the smaller cap \(U_b\). The approximation property on
\(Z\) gives, on \(T\subset Z\), approximations by
\[
       \pjet(p\circ w)+ v\pjet(q\circ w)
\]
with the entire scalar jet \(\pjet(q\circ w)\) uniformly small
where \(\Im w\le a\). On \(T\), multiply this jet by a continuous
cutoff equal to one on \(\cl{U_a}\cap T\) and zero on \(K\cap T\).
The change is arbitrarily small, and the result extends to \(Y'\)
as a member of \(I_K\).
Both terms now pair to zero with \(\mu\), so \(\mu\) vanishes
in the smaller cap, contradicting \eqref{eq:cap}. This proves the
claim.

In the complex case \(\mu\) is therefore supported on \(K\), so it
annihilates \(I_K^m\). By Hahn--Banach this proves
\eqref{eq:relativejets}. In the symmetric case it remains to remove
possible support on \(\R\setminus K\).

\subsection{The real axis in the symmetric case}

Only degree zero of \(v\) enters the remaining obstruction. Write
\(v=\sum_{j<L}v_j u^j\). We impose a further countable collection
of open dense conditions on the real restriction of \(v_0\).

\begin{lemma}\label{lem:bvavoid}
For a dense \(G_\delta\) of symmetric \(v\), on no nondegenerate
real interval \(J\subset Y'\) can a complex row \(b\) of bounded
variation with \(\essinf_J |b|>0\) satisfy \(b v_0=0\) almost
everywhere.
\end{lemma}

\begin{proof}
It suffices to treat compact intervals with rational endpoints and
rows with \(1\le |b|\le M_0\) almost everywhere and total variation
at most \(M_0\), where \(M_0\) runs through the positive integers.
For each such interval and bound we produce an open dense set of
columns excluding these rows.

In any given neighborhood choose \(m\) linearly independent real
vectors \(w_1,\ldots,w_m\) close to the value of \(v_0\) at an
interior point of the interval. There is \(\kappa>0\) such that
\(\max_i |b w_i|\ge\kappa |b|\) for all complex rows \(b\).
On a small subinterval prescribe \(v_0\) to take the values
\(w_1,\ldots,w_m\) in order, repeating this list \(N_0\) times.
Use linear transitions and return to the old end values. The
modification can be arbitrarily small and extends symmetrically
to \(Y'\). In an open neighborhood of the modified function, each
list has successive disjoint subintervals on which the values differ
from \(w_i\) by less than \(\kappa/(2M_0)\).

If the asserted relation holds, pick a Lebesgue point of \(b\) in
each of these subintervals with the required relation and row bounds. Within one list,
write \(b_i\) for these values. Then \(|b_i w_i|<\kappa/2\).
Since \(\max_i |b_1 w_i|\ge\kappa\), the variation on this list is
at least \(\kappa/(2\max_i |w_i|)\). Choosing \(N_0\) sufficiently
large contradicts the variation bound. The union of the open
neighborhoods so obtained is dense. Taking the countable
intersection proves the lemma.
\end{proof}

We finish the argument by extracting a row of bounded variation from
any remaining support.

\begin{proof}[Completion of the proof of \Thm{thm:relativejets}]
Take \(v\) also satisfying \Lem{lem:bvavoid}. Write \(\mu_j\) for
the row measure paired with degree \(j\). For \(\zeta\notin K^+\)
the pole \(\zeta\) lies in the unbounded component of
\(\C\setminus T\). Applying \eqref{eq:rationaljets} on \(T\) to
\(1/(\zeta-z)\) yields
\begin{equation}\label{eq:cauchyjet}
           \sum_{j<L}\int\frac{\dd\mu_j(z)}{(\zeta-z)^{j+1}}=0 .
\end{equation}
On every open interval with closure in \(\R\setminus K\) it follows
in distributions that
\begin{equation}\label{eq:real-distribution}
               \sum_{j<L}\frac{(-1)^j}{j!}
                          \frac{\dd^j}{\dd t^j}\mu_j=0 ,
\end{equation}
where the measures are restricted to the real line. Indeed, subtract
\eqref{eq:cauchyjet} at \(\zeta=t-\ii\eps\) from the same identity
at \(\zeta=t+\ii\eps\). Away from the interval the contributions cancel
in the limit on every compact subinterval. Locally the support lies
on the line. The difference for \(j=0\) is \(-2\pi\ii\) times the
Poisson kernel \(\eps/(\pi(t^2+\eps^2))\) convolved with the
measure. For the other terms take \(j\) derivatives and multiply
by \((-1)^j/j!\). The Poisson kernels have mass one and concentrate
at zero, giving \eqref{eq:real-distribution}.

If some measure were nonzero on such an interval, take the largest
index \(j\) with this property. Then \(j\ge1\). Taking \(j-1\)
primitives in \eqref{eq:real-distribution} shows that the distributional
derivative of \(\mu_j\) is locally a finite measure. The other terms
are measures or iterated primitives of measures, up to polynomials.
Subtracting the cumulative function of this derivative leaves a
distribution with derivative zero. Thus \(\mu_j=b(t)\dd t\) with
\(b\) locally of bounded variation. On a smaller interval \(|b|\) is
bounded away from zero almost everywhere, since a nonzero bounded
variation density has a continuity point with nonzero value. This
interval lies in \(Y'\) by closedness. Testing \(\mu\) against \(vc\)
with \(c\) a scalar cutoff times \(u^j\), supported near that interval
away from \(K\), gives \(b v_0=0\) almost everywhere there. This
contradicts \Lem{lem:bvavoid}.

Hence \(T\subset K\) also for symmetric \(v\). Hahn--Banach proves
\eqref{eq:relativejets}, and for a symmetric target averaging the
approximants with their reflections preserves \(v\) and gives real
polynomials and symmetric coefficients.
\end{proof}
\section{Choosing columns with bounded spectral projections}\label{sec:bounded}

Assume that \(\Gamma\subset\Sigma\) is closed, \(D_\Gamma\le m\)
and \(M_\Gamma\) is bounded. Write \(Y'=Y_\Gamma\), and use the
action \eqref{eq:action}. Our aim is to perturb the columns so
that the error \(vc\) in \eqref{eq:relativejets} contributes zero
to the state. We first do this on a compact set of spectral values.
Allowing a variable bound on the perturbation will be useful at the
critical number of inputs.

\subsection{Relations among the columns at a spectral value}

For \(z\in Y'\) set
\begin{equation}\label{eq:second}
 d_{\Gamma,2}(z)=\dim\big(N_z E_\Gamma(z)/N_z^2 E_\Gamma(z)\big).
\end{equation}
This counts the retained Jordan chains of length at least two,
including all parameter points over \(z\). Write \(q_z\) for the map
from \(E_\Gamma(z)\) onto \(E_\Gamma(z)/N_z E_\Gamma(z)\).
For \(B\in E[\Gamma]^m\), \(B_z a\) denotes the linear action
on constant vectors \(a\in\C^m\), with values in \(E_\Gamma(z)\).
We reserve \(B_z[v]\) for the action on jets in \Def{def:jet},
and use the same convention for perturbations of \(B\).
Define \(\delta_B\) on \(Y'\) by \eqref{eq:delta} with the retained
rows. Then
\begin{equation}\label{eq:qmin}
 \delta_B(z)=\min_{|a|=1}\norm{q_z B_z a}.
\end{equation}
For each retained \((x,z)\), the \(x\)-summand of
\(E_\Gamma(z)/N_z E_\Gamma(z)\) is isometric to
\(\C^n/(A(x)-zI)\C^n\), since
\(\ker P_z(x)\subset (A(x)-zI)\C^n\).
Its norm is the maximum over unit left eigenrows. The direct sum
uses the maximum norm.

A vector \(v=\sum_{j<L}v_j u^j\in\bR^m\) with \(v_0\ne0\) has a
left inverse, since a scalar jet is a unit precisely when its
constant term is nonzero. We use the space
\[
  \cV=\{v\in\bR^m:v_0\ne0\}/\bR^\times,\qquad
                v\sim v c\quad(c\in\bR^\times).
\]
The charts divide all entries by an invertible component. The
condition \(B_z[v]=0\) depends only on the class \([v]\), as
multiplication by \(c\) acts invertibly through \(u\mapsto N_z\).
Each class has a leading line \(\C v_0\). For a unit vector \(a\)
on this line there is a unique representative with \(a^*v=1\)
in \(\bR\), obtained by
dividing by \(a^*v\). Its constant term is \(a\).
Scale the higher coefficients of this normalized representative
to zero. Changing \(a\) by a phase multiplies the whole
representative by that phase, so this defines a deformation
retraction of \(\cV\) onto \(\mathbb{CP}^{m-1}\). In particular it is
path connected and simply connected. For the latter fact one can
lift a loop of lines to unit vectors, closing the lift by adjusting
its phase, and fill it on the unit sphere when \(m\ge2\). For \(m=1\)
the space is a point. Real classes have real representatives and
the corresponding real space is path connected.

Fix a positive continuous function \(t\ge1\) on a compact
\(Z\subset Y'\). For \(\rho_0>0\) let
\begin{equation}\label{eq:choices}
 \mathcal W_{\rho_0}(z)=
 \big\{[v]\in\cV:\ \exists D_0:\C^m\to E_\Gamma(z),\
       t(z)\norm{D_0}<\rho_0,\quad (B_z+D_0)[v]=0\big\}.
\end{equation}
In \eqref{eq:choices}, \(D_0\) is linear and its columns act on jets using \(N_z\),
just as those of \(B_z\) do. We need paths and fillings in these
sets, including when an equation can be solved only with very large
higher coefficients of \(v\).

\begin{lemma}\label{lem:paths}
Suppose \(B\) satisfies the joint rank condition on \(\Gamma\).
The sets \(\mathcal W_{\rho_0}\) have open graph relative to \(Z\).
At a point \(z\) with \(d_\Gamma(z)<m\), each is nonempty, path
connected and simply connected. At a real such point with real
data, the choices with real \(v,D_0\) are nonempty and path connected.

At a point with \(d_\Gamma(z)=m\) and \(d_{\Gamma,2}(z)<m\), if
\(2t(z)\delta_B(z)<\rho_0\), the set \(\mathcal W_{\rho_0}(z)\)
is nonempty and any two of its points can be joined in
\(\mathcal W_{5\rho_0}(z)\).
\end{lemma}

\begin{proof}
For openness lift a feasible \(D_0\) to columns \(D\in E[\Gamma]^m\).
In a chart choose representatives \(v\) and left inverses \(b\)
continuously, with \(bv=1\). For a fixed nearby class the columns
\begin{equation}\label{eq:repair}
              D_j-\rho(b_j)(B+D)[v]
\end{equation}
restore the exact relation at every point, with the chart entries
viewed as constant jets. At the original class and point \(z\)
we have \((B_z+D_0)[v]=0\). Thus the subtracted term
\(\rho(b_j)(B+D)[v]\) vanishes on that fibre, and the resulting
columns there are exactly \(D_0\). Upper semicontinuity of fibre norms and
continuity in the chart keep the strict bound locally. For operator
norms one uses compactness of the ordinary unit sphere of \(\C^m\).
The same formula works for continuous families in a chart. At a
fixed point the feasible corrections are convex for a given class.
Consequently along a path or loop of feasible classes we can choose
corrections continuously by local choices and a partition of unity.

We detail the finite-dimensional perturbations used below.
For a complex \(p\times q\) matrix with \(p\le q\) the stratum of
rank \(r<p\) has real codimension \(2(p-r)(q-r)\). In a chart
with an invertible \(r\)-minor this follows by expressing the
opposite block by the other three blocks. For real matrices the
codimension is \((p-r)(q-r)\). On a point, path, circle or disk
of real dimension strictly below these codimensions a continuous
matrix can be perturbed arbitrarily little to full row rank.
Indeed, first approximate by a piecewise smooth map. The constant
shifts for which it meets a rank stratum lie in countably many
images of smooth maps of dimension smaller than the matrix space,
and hence have measure zero. If full rank already holds on a
closed part, choose a small neighborhood where it persists, and
cut off the perturbation there, keeping the closed part fixed.
Whenever the matrix entries are obtained by a continuous family
of surjective linear maps of free columns, the perturbations lift
by continuous right inverses, for instance \(T^*(TT^*)^{-1}\)
in Euclidean coordinates. No uniform bound over different \(z\)
is used.

For the rest of the proof fix \(z\) and abbreviate \(N_z,E_\Gamma(z)\)
by \(N_0,E_0\). Let \(C=B_z+D_0\). We identify a list of ordinary
columns in \(E_0\) with the \(\bR\)-linear map from \(\bR^m\)
specified by their images of the standard basis, where \(u\) acts
on \(E_0\) by \(N_0\). Thus a change of basis in \(\bR^m\) and
its inverse act continuously on lists of ordinary columns.
If \(q_z C\) has full row rank,
then \(C\) generates \(E_0\) over \(\bR\) by the iteration in
\Lem{lem:module}. More generally, if the map
\begin{equation}\label{eq:secondmap}
 \C^m\longrightarrow N_0 E_0/N_0^2 E_0,\qquad
     a\longmapsto N_0 C a\bmod N_0^2 E_0
\end{equation}
has full row rank, the same iteration on \(N_0 E_0\) shows that
\(b\mapsto N_0 C[b]\) maps \(\bR^m\) onto \(N_0 E_0\).
In either case a unit \(a\in\ker q_z C\) lifts to a
relation \(v=a+u b\) by solving
\begin{equation}\label{eq:higher}
                        N_0 C[b]=-C a .
\end{equation}

\Case{Case 1. \(d_\Gamma(z)<m\)}
With \(D_0=0\) there is a unit kernel vector, hence a relation by
\eqref{eq:higher}. For path connectedness start with two given
classes, and for simple connectedness with a loop. Choose corrections
on this boundary as above. Keeping the classes fixed, we can make
\(q_z C\) surjective on the boundary by an arbitrarily small
perturbation. To see the available freedom, complete the given \(v\)
to a basis over \(\bR\) by adjoining an ordinary orthonormal basis
of the orthogonal complement of its leading line. This is an
invertible matrix over \(\bR\) because its constant term is
invertible. In this basis the first column of the map is zero and
the other \(m-1\ge d_\Gamma(z)\) columns are free. After perturbing
them, transform back. Along a complex loop continuous unit
representatives and orthonormal frames exist by successive orthogonal
projection on short intervals, correcting the end frames by a path
in the unitary group. Thus the boundary perturbation is permitted
by the codimension calculation. In the real case the boundary consists
only of two points.

Extend the corrections to the interval or disk in their open norm ball
by convexity, then perturb in the interior relative to the boundary.
All \(m\) columns are now free, so full rank of \(q_z C\) is possible
on the whole interval or disk, including over \(\R\) for the interval.
Its kernel admits a continuous frame there. For example, project an
initial frame along a straight contraction in uniformly small steps
and orthonormalize after each step. In this frame the boundary lines
extend, by path connectedness of real or complex projective space in
the interval case, and simple connectedness of complex projective
space in the disk case. Lift the extended lines to continuous unit
vectors \(a\) by the same projection construction. Normalize the
prescribed boundary representatives using \(a^*v=1\). Extend their
higher coefficients arbitrarily and correct the residual in
\eqref{eq:higher} by a continuous right inverse. The residual is zero
on the boundary. This gives the required paths and fillings.

\Case{Case 2. \(d_\Gamma(z)=m\) and \(d_{\Gamma,2}(z)<m\)}
Take a minimizing unit vector \(a\) in \eqref{eq:qmin}. Lift
\(-q_z B_z a\) to \(e\in E_0\) with
\(\norm e\le 2\delta_B(z)\) and use \(D_0=e a^*\).
Then \(q_z C a=0\). Complete \(a\) to an orthonormal basis of
\(\C^m\). Keeping \(Ca\) fixed, we can perturb \(C\) arbitrarily
little on \(a^\perp\) to make \eqref{eq:secondmap} surjective.
Indeed \(N_0:E_0\to N_0 E_0/N_0^2 E_0\) is onto after composition
with the quotient map, and \(m-1\ge d_{\Gamma,2}(z)\).
The strict inequality \(2t(z)\delta_B(z)<\rho_0\) leaves room for
this perturbation. Now \eqref{eq:higher} gives nonemptiness.

Given two feasible classes, first use the basis change of Case~1 at
each endpoint, this time arranging surjectivity of
\eqref{eq:secondmap} while retaining the prescribed relation.
Let their corrections be \(D_1,D_2\) and their leading unit vectors
\(a_1,a_2\), phased so that \(\Re(a_1^*a_2)\ge0\).
For \(0\le s\le1\) put
\[
 a_s'=(1-s)a_1+s a_2,\qquad
 D_s'=\big((1-s)D_1a_1+sD_2a_2\big)\frac{(a_s')^*}{|a_s'|^2}.
\]
Then \(|a_s'|\ge1/\sqrt2\), \(q_z(B_z+D_s')a_s'=0\), and
\(t(z)\norm{D_s'}<2\rho_0\). Join the end corrections back to
\(D_1,D_2\) by segments with the corresponding \(a_i\) fixed.
Along the resulting path perturb only on the orthogonal complement
of the leading vector, keeping both endpoints fixed. The complex
codimension calculation on a path gives full row rank in
\eqref{eq:secondmap} throughout, within \(5\rho_0\) after weighting.
Normalize the leading vectors and extend the higher coefficients
by \eqref{eq:higher} as in Case~1. This joins the given classes.
\end{proof}

\subsection{A perturbation on a compact spectral set}

We combine the paths and fillings at individual spectral values
to choose a continuous direction to which \Thm{thm:relativejets}
applies. The weight \(t\) controls the allowable change of columns.

\begin{proposition}\label{prop:perturb}
Suppose \(B\) satisfies the joint rank condition on \(\Gamma\).
Given a compact \(Z\subset Y'\), a continuous \(t:Z\to[1,\infty)\)
and \(\zeta>0\), suppose \(Z\cap S_\Gamma\) has empty planar interior and
\begin{equation}\label{eq:perturb-assume}
 d_{\Gamma,2}(z)<m,\qquad
         12t(z)\delta_B(z)<\zeta\qquad(z\in Z).
\end{equation}
For real data suppose also that \(Z,t\) are symmetric and
\(d_\Gamma(z)<m\) on \(Z\cap\R\).
For every continuous \(0\le\chi\le1\) supported in \(Z\), symmetric
in the real case, there are columns \(\Delta\in E[\Gamma]^m\) and
a \(v\) satisfying \Thm{thm:relativejets} such that
\begin{equation}\label{eq:perturb}
 \begin{aligned}
 \Delta_z&=0 &&(\chi(z)=0),\\
 t(z)\norm{\Delta_z}&<\zeta &&(z\in Z),\\
 (B+\Delta)_z[v(z)]&=0 &&(\chi(z)=1).
 \end{aligned}
\end{equation}
For real data we can take real \(\Delta\) and symmetric \(v\).
\end{proposition}

\begin{proof}
Put \(\rho_0=\zeta/6\). By \eqref{eq:perturb-assume},
\(2t\delta_B<\rho_0\) on \(Z\). Outside \(Z\), in a large rectangle
containing \(Y'\), set both \(\mathcal W_{\rho_0}\) and
\(\mathcal W_{5\rho_0}\) equal to \(\cV\).
The graphs remain open. We adapt the triangulation in
\Lem{lem:avoidance} using the local conclusions of \Lem{lem:paths}.
Choose constants in \(\mathcal W_{\rho_0}\) on a closed cover and
join every incident pair by a path in \(\mathcal W_{5\rho_0}\)
on a smaller neighborhood. As before, choose
a sufficiently fine triangulation so that each boundary loop is
allowed on its entire triangle. At an interior point outside
\(Z\cap S_\Gamma\), the larger choice set is simply connected.
A filling there extends to a small similar triangle by openness, and
the radial extension of the boundary values completes the selection.

In the real case triangulate the upper half of a symmetric rectangle,
with the real axis a union of edges. Take real constants at real
centers and use the strict rank inequality there to join incident
pairs by real paths. Choose all cover sets and neighborhoods with
nonreal centers disjoint from the real axis. Thus the vertex values and edge paths on the real axis are real.
Reflection completes the construction.
The continuous field of leading lines on the rectangle has a continuous
unit representative, by successive orthogonal projection along a
contraction to a point. In the symmetric case contract to a real point
and start with a real vector. Normalization by \(a^*v=1\) now lifts the
classes to actual continuous vectors.

Restrict to \(Y'\) and perturb this vector slightly to a \(v\) as in
\Thm{thm:relativejets}. On \(Z\) its constant term stays nonzero and
its class stays in \(\mathcal W_{\zeta}\), by compactness and the open
graph. To realize the corrections, lift at each center a feasible
matrix of fibre columns to \(E[\Gamma]^m\). Use \eqref{eq:repair}
with \(v\) varying continuously and with a continuous left inverse,
for instance \(v_0^*/(v_0^*v)\) where \(v_0\ne0\).
On a neighborhood in \(Z\) the equation holds and the weighted
norm is strictly less than \(\zeta\). Extend the scalar jet
coefficients from smaller closed neighborhoods to \(Y'\) and use a
finite partition of unity on \(Z\), with the weights extended to \(Y'\).
The equations are linear in the corrections for fixed \(v\) and
the norm constraints are convex. In the real case average with
the conjugate construction. Finally multiply by \(\pi(\chi)\).
This proves \eqref{eq:perturb}.
\end{proof}

\subsection{Extension from the saturated spectrum}

Suppose columns have already been prescribed over a compact set
\(K\) containing every saturated value. If their classes generate
on \(\Gamma(K)\), we can first approximate a target there and then
perturb only outside \(K\). The restriction in \(E[\Gamma(K)]^m\)
stays fixed throughout.

\begin{theorem}\label{thm:extension}
Let \(D_\Gamma\le m\) and \(M_\Gamma\) be bounded. Let \(K\subset\C\)
be compact with connected complement and \(S_\Gamma\subset K\).
In the real case take \(K\) symmetric. A generating \(m\)-tuple
exists on \(\Gamma\) if and only if one exists on \(\Gamma(K)\).
For each \(B^0\) generating on \(\Gamma(K)\), the generating
extensions form a dense \(G_\delta\) in
\(\{B\in E[\Gamma]^m:B|_{\Gamma(K)}=B^0\}\), with both the
prescription and the extensions taken over the given field.
\end{theorem}

\begin{proof}
Restriction commutes with the polynomial action, proving necessity.
For sufficiency fix \(B^0\) and a nonempty relatively open subset
of its extensions. Every retained left eigenfunctional at
\(z\in Y'\cap K\) vanishes on the discarded subspaces and so
descends to \(E[\Gamma(K)]\). As in the proof of \Prop{prop:rank},
if it annihilates \(B^0\), it annihilates the dense polynomial
span and is zero.
Thus every extension meets the joint rank condition over \(K\).
Since \(d_\Gamma<m\) outside \(F=Y'\cap K\),
\Prop{prop:genericrank} gives an extension \(B\) in the chosen open
subset with joint rank everywhere.

Given a target \(e\) and a desired error, choose \(p_0\) so that
\(e-B[\pjet p_0]\) is small on \(\Gamma(K)\). In particular
the fibre errors are small on \(Y'\cap K\), hence also throughout
a neighborhood of \(K\) in the plane intersected with \(Y'\).
Choose compact neighborhoods
\begin{equation}\label{eq:fullneighborhoods}
           K\subset\inter N_1\subset N_1\subset\inter N_2
\end{equation}
in this neighborhood, both with connected complement. We can fill
the bounded components of the complements of successively small
closed distance neighborhoods of \(K\). These filled neighborhoods
decrease to \(K\), since any point outside \(K\) has a path to
infinity at positive distance from \(K\). For empty \(K\) take
\(N_1=N_2=\varnothing,\ p_0=0\). All choices respect reflection
for real data and targets.

By \Lem{lem:module} we can choose \(G\in I_{N_2}^m\) such that
\(B[\pjet p_0+G]\) approximates \(e\) to less than half the desired
error. Indeed, approximate the residual first with unrestricted
coefficients, then multiply those coefficients by a scalar cutoff
which vanishes on \(N_2\) and is one outside the neighborhood of
small residual. The error is controlled by \eqref{eq:fibre-norm},
taking the initial errors sufficiently small.

Apply \Prop{prop:perturb} to \(Z=Y'\setminus\inter N_1\) with
\(t=1\) and \(\chi\) supported in \(Z\), equal to one off
\(\inter N_2\). On \(Z\) we have \(d_\Gamma<m\), hence
\(\delta_B=0\). The budget \(\zeta\) can be arbitrarily small. Set \(B'=B+\Delta\).
The restriction has been preserved and \(\norm{\Delta_j}\le nM\zeta\)
by \eqref{eq:fibre-norm}. Since \(p_0,G\) were fixed first,
\(B'[\pjet p_0+G]\) remains within the desired error and \(B'\)
stays in the prescribed open subset. By \eqref{eq:perturb},
\(B'[vc]=0\) for \(c\in I_{N_2}\). Applying
\eqref{eq:relativejets} to \(G\) gives
\[
                    B'[\pjet p_0+G]\in\cM_\Gamma(B').
\]
The extension \(B'\) may depend on the target and tolerance. For
each such request the existence of a polynomial approximation with
strictly smaller error is open in the columns. We have proved density
of this open condition in the affine space. Intersecting for a
countable dense family of targets and reciprocal integer errors
gives a dense \(G_\delta\) of tuples, each generating for all targets.
For real data one takes real targets and polynomials in this argument,
then complexifies.
\end{proof}

In particular one may take for \(K\) the closure of the saturated
set with its bounded complementary components filled in. If \(m>D_\Gamma\)
one may take \(K=\varnothing\). This proves the bounded-projection
part of \Thm{thm:finite} for \(\Gamma=\Sigma\), since \(E[\Sigma]=E\)
and \Prop{prop:krylov} identifies the closed polynomial span with
the reachable closure.
\section{Eigenvalue collisions without a projection bound}\label{sec:collisions}

When spectral projections are unbounded, the coefficient action in
\eqref{eq:scalar-action} may fail to preserve continuous states.
We use \Thm{thm:extension} on compact parts of the graph where
projections are bounded and multiply the resulting columns by a
single continuous weight. The rate at which this weight tends to zero
will depend on a countable list of polynomial approximations.

\subsection{Generation of the kernel of a restriction}

For a nonempty relatively open \(U\subset\Gamma\) put
\[
  \Lambda=\Gamma\setminus U,\qquad
  I=\ker\big(E[\Gamma]\longrightarrow E[\Lambda]\big),\qquad
  D_U=\sup_{z\in Y_\Gamma}\ \sum_{x:(x,z)\in U}
                         \dim_\C\ker(A(x)-zI_n).
\]
For real systems take all sets symmetric. Weights depending on
\((x,z)\) enter the construction of the input columns. The polynomial
coefficients used subsequently still depend only on \(z\).

\begin{lemma}\label{lem:weight}
If \(M_\Gamma\) is bounded on every compact subset of \(U\), then
there exist \(D_U+1\) columns in \(I\) with closed polynomial
span \(I\). For a real system these columns can be chosen real.
\end{lemma}

\begin{proof}
We first construct the admissible multipliers. For \(h\in C(\Gamma)\)
compactly supported in \(U\), set
\begin{equation}\label{eq:graphweight}
        (L_h e)(x)=\sum_{z\in\Gamma_x}h(x,z)P_z^\Gamma(x)e(x).
\end{equation}
The formula in \eqref{eq:graphweight} takes values in \(Q_\Gamma(x)\).
It defines a class in \(E[\Gamma]\) by the cluster argument for
\eqref{eq:scalar-action}. At a retained center in \(U\), the
projections are locally bounded and \(h\) has arbitrarily small
oscillation in small product neighborhoods. At a center outside \(U\)
the weights vanish nearby. Since each summand commutes with
the induced matrix, \(L_h A_\Gamma=A_\Gamma L_h\).
By \eqref{eq:est-quot},
\begin{equation}\label{eq:weightedbound}
 \norm{L_h e}\le n\sup_{(x,z)\in U}
               |h(x,z)|M_\Gamma(x,z)\norm{e_{x,z}}.
\end{equation}
The definition and estimate extend to continuous \(h\) vanishing on
\(\Lambda\) such that for each \(\eps>0\) some compact \(K\subset U\)
satisfies \(|h|M_\Gamma<\eps\) on \(U\setminus K\).
Multiply \(h\) by cutoffs compactly supported in \(U\)
and equal to one on these compact sets. By \eqref{eq:weightedbound}
the corresponding operators converge in norm, and on every single
graph point the limit acts as multiplication by \(h(x,z)\).

Exhaust \(U\) by increasing compact sets \(C_j\) with interiors
relative to \(\Gamma\) covering \(U\). They can be taken symmetric
in the real case. If \(\Lambda=\varnothing\) take \(C_j=\Gamma\).
Let \(m=D_U+1\). The projections on \(E[C_j]\) are bounded for
each \(j\) by \Lem{lem:quotnorm}, and \(D_{C_j}<m\). By
\Thm{thm:extension} with empty prescribed set, generating \(m\)-tuples
are a dense \(G_\delta\) in each quotient. The restrictions from
\(E[\Gamma]^m\) are continuous open surjections, also on the real
forms by averaging lifts. Pulling back these dense open conditions
and using Baire, choose a single tuple \(V\) generating on every
\(C_j\).

For complex systems let \((e_j)\) list a countable dense subset
of \(I\), each member repeated infinitely often. For real systems
choose \(V\) real and use such a list in the fixed real subspace
\(I_{\R}=\{e\in I:\bar e=e\}\).
Choose \(p^{[j]}\in\F[z]^m\) so that
\[
     r_j=\sum_i p^{[j]}_i(A_\Gamma)V_i-e_j,\qquad
                  \norm{r_j|_{C_j}}<2^{-j}.
\]
The full norm of \(r_j\) can be large. After choosing these
polynomials, take a continuous \(0\le h\le1\), positive on \(U\)
and zero on \(\Lambda\), satisfying
\begin{equation}\label{eq:weighttail}
 hM_\Gamma\le 1\quad\text{on }U,\qquad
 hM_\Gamma\le\frac{2^{-j}}{1+\norm{r_j}}
                  \quad\text{on }U\setminus C_j\quad(j\ge1).
\end{equation}
To construct it use a locally finite partition of unity on \(U\)
subordinate to relatively compact open sets with closures in
interiors of some \(C_j\). On each such set \(M_\Gamma\) is bounded
and only finitely many of the second bounds can apply. Take a
sufficiently small positive constant there and combine by the
partition. Since \(M_\Gamma\ge1\), the extension by zero is continuous
at \(\Lambda\). Reflection averaging is possible in the real case.

Put \(B_i=L_h V_i\). The columns lie in \(I\), and
\begin{equation}\label{eq:weightedr}
 \Big\|\sum_i p^{[j]}_i(A_\Gamma)B_i-L_h e_j\Big\|
                 =\norm{L_h r_j}\le n\,2^{-j}.
\end{equation}
Indeed, on \(C_j\) each class \((r_j)_{x,z}\) has norm less than
\(2^{-j}\) by \eqref{eq:est-quot} applied to the restriction. On
\(U\setminus C_j\) we use \(\norm{(r_j)_{x,z}}\le\norm{r_j}\)
and the second bound in \eqref{eq:weighttail}. This proves
\eqref{eq:weightedr} by \eqref{eq:weightedbound}. Since each
target recurs infinitely often, the closed complex polynomial span
contains \(L_h I\). In the real case we first obtain \(L_h I_\R\)
with real polynomials and then use \(I=I_\R+\ii I_\R\).

It remains to show \(\cl{L_h I}=I\). Take a decreasing sequence of
closed neighborhoods of \(\Lambda\) in \(\Gamma\) with intersection
\(\Lambda\). By \eqref{eq:decreasing}, classes vanishing on one
such neighborhood are dense in \(I\). Given such a class \(e\),
choose a cutoff \(\chi\) compactly supported in \(U\) and equal to
one off that neighborhood's interior. Then \(L_{\chi/h} e\in I\)
and \(L_h L_{\chi/h} e=e\) by evaluation at each graph point. If
\(\Lambda=\varnothing\) we use \(\chi=1\). This proves the density
without requiring uniformly bounded operators for cutoffs approaching
one on \(U\).
\end{proof}

\subsection{How many restrictions are needed?}

For a closed graph \(\Gamma\) we retain precisely the closed set
\begin{equation}\label{eq:badgraph}
 \Delta(\Gamma)=\{\xi\in\Gamma: M_\Gamma\text{ is unbounded on
 every relative neighborhood of }\xi\}.
\end{equation}
The use of the projections of the current quotient is essential. A
large norm there requires another \emph{retained} eigenvalue of the
same matrix nearby.

\begin{lemma}\label{lem:double}
If each \((x,z)\in\Gamma\) has algebraic multiplicity at least \(a\)
as a root of the characteristic polynomial of \(A(x)\), then each
point of \(\Delta(\Gamma)\) has algebraic multiplicity at least \(2a\).
\end{lemma}

\begin{proof}
Let \((x_j,z_j)\to(x,z)\) in \(\Gamma\), with
\(M_\Gamma(x_j,z_j)\to\infty\). The distance from \(z_j\) to the
other retained roots of \(A(x_j)\) must tend to zero, counting
distance to the empty set as infinite. Otherwise a subsequence
admits circles about \(z_j\) of one fixed positive radius \(r\)
with all other retained roots at distance at least \(2r\) from
\(z_j\). On \(Q_\Gamma(x_j)\) the induced matrices have dimension
at most \(n\) and norm at most \(\norm A_\infty\). On each circle
the absolute determinant of the resolvent denominator is at least
\(r^{\dim Q_\Gamma(x_j)}\), and the adjugate is uniformly bounded
in orthonormal coordinates. Formula \eqref{eq:riesz} would give a
uniform projection bound. Thus a second retained root at the same
\(x_j\) also tends to \(z\). A fixed disk isolating \(z\) at \(x\)
has locally constant total multiplicity by the rank of
\eqref{eq:riesz}. For large \(j\) it contains both roots, proving
the estimate. Every point in \eqref{eq:badgraph} admits such a
sequence.
\end{proof}

Combining the two lemmas proves the finite-input criterion and gives
a more precise bound than \eqref{eq:inputbound}.

\begin{proof}[Proof of \Thm{thm:finite}]
Necessity and the lower bound follow from \Prop{prop:rank}. Since
\(\#X_z\le d(z)\le n\#X_z\), the two finiteness conditions agree.
Suppose \(D<\infty\), and set
\[
       \Gamma_0=\Sigma,\qquad
       \Gamma_{i+1}=\Delta(\Gamma_i),\qquad
       U_i=\Gamma_i\setminus\Gamma_{i+1}.
\]
By \Lem{lem:double} each retained root in \(\Gamma_i\) has algebraic
multiplicity at least \(2^i\). Thus the number of nonempty graphs
is at most \(1+\lfloor\log_2 a_*\rfloor\).
Let \(\Gamma_N\) be the first empty graph. For \(0\le i<N\) write
\[
  q_i:E[\Gamma_i]\longrightarrow E[\Gamma_{i+1}]
\]
for the restriction. On compact subsets of \(U_i\), \(M_{\Gamma_i}\)
is bounded by a finite cover. By \Lem{lem:weight} we can therefore
generate \(\ker q_i\) with \(D_{U_i}+1\) columns for each nonempty
\(U_i\). Lift these columns to \(E\), taking real lifts for
real systems by averaging, and collect all the lifts in a tuple \(B\).

For \(0\le i\le N\) let
\[
 \cM_i=\cM_{\Gamma_i}(B|_{\Gamma_i})\subset E[\Gamma_i]
\]
be the closed complex polynomial span of the restricted columns
under \(A_{\Gamma_i}\). For \(i<N\) it contains \(\ker q_i\) by
construction. Hence \(q_i^{-1}(q_i(\cM_i))=\cM_i\), so \(q_i(\cM_i)\)
is closed by the quotient property in \Lem{lem:quotnorm}. Since
\(q_i A_{\Gamma_i}=A_{\Gamma_{i+1}}q_i\), the image of the polynomial
span before closure is exactly the polynomial span at stage \(i+1\).
Since \(q_i\) is continuous and \(q_i(\cM_i)\) is closed, we obtain
\(q_i(\cM_i)=\cM_{i+1}\).

Starting with \(\cM_N=E[\varnothing]=0\), we obtain
\(\cM_i=q_i^{-1}(\cM_{i+1})=E[\Gamma_i]\) by descending induction.
Thus \(B\) generates on \(\Sigma\), also over the reals by averaging
the approximants for real targets. Consequently
\[
          m_*(A)\le \sum_{i:U_i\ne\varnothing}(D_{U_i}+1)
                 \le (1+\lfloor\log_2 a_*\rfloor)(D+1).
\]
The bounded-projection statement follows from
\Thm{thm:extension} as explained in \Sec{sec:bounded}. For each
\(m\ge m_*(A)\) we can append zero columns to an optimal tuple
and apply \Prop{prop:generic}.
\end{proof}
\section{The critical number of columns}\label{sec:critical}

Throughout this section and \Sec{sec:criticaljets} we use the full
graph \(\Gamma=\Sigma\) and assume bounded spectral projections
and \(D\le m\). Write \(E_z=E_\Sigma(z)\). By \eqref{eq:second},
\(d_2=d_{\Sigma,2}\).
At \(m=D\), \Thm{thm:extension} reduces generation to the restriction
over a compact set \(K\supset S\) with connected complement, symmetric
for real systems. The saturated set \(S\) itself need not be compact.
We work instead with the positive levels in \eqref{eq:BL}, starting
with semisimple matrices to see where higher derivatives will require
additional estimates.

\subsection{The semisimple case}

Suppose that all the matrices are diagonalizable over \(\C\), that
\(\cP(K_\eta)=C(K_\eta)\) for every \(\eta>0\), and that the
real-spectrum rank condition holds when working over \(\R\).
Over \(\C\) we work in the full space of columns. Over \(\R\)
fix the restriction of a matrix \(B_\R\) realizing the rank condition
to \(\Sigma(Y\cap\R)\), and work in the affine space of all real
extensions. By \Lem{lem:module} with \(L=1\) and polynomial density
on \(Y\cap\R\), this restriction generates there.

\begin{proof}[Proof of \Thm{thm:critical}]
Necessity follows from Propositions~\ref{prop:rank} and
\ref{prop:necessary}. For sufficiency, each \(K_{1/j}\) is compact
with empty interior by \Lem{lem:compacttests} and
\eqref{eq:lavrentiev}. Thus \(S=\bigcup_j K_{1/j}\) has empty
interior by Baire. In any nonempty open subset of the indicated
space of columns take \(B\) satisfying the joint rank condition by
\Prop{prop:genericrank}. For a fixed target \(e\) take a continuous
column \(G\) on \(Y\) with \(B[G]\) as close to \(e\) as desired,
by \Lem{lem:module}. Here \(L=1\) and \(\pjet p=p\).

For small \(\eps>0\), let \(K=K(B,\eps)\) from \eqref{eq:delta},
adjoining in the real case a closed real interval containing
\(Y\cap\R\). By \Lem{lem:compacttests}, \(K(B,\eps)\) lies in
some \(K_\eta\) with \(\eta>0\) and inherits polynomial density.
For real data \(K(B,\eps)\) is symmetric, so \eqref{eq:adjoin}
and \eqref{eq:lavrentiev} give \(\cP(K)=C(K)\) also after adjunction.
Extend \(G\) continuously off \(Y\). Approximate \(G\) on \(K\)
by a polynomial column \(p_0\) with error less than \(\eps\).
All choices can be made symmetric for real data. Choose \(N_1,N_2\)
as in \eqref{eq:fullneighborhoods}, so close to \(K\) that
\(|p_0-G|<2\eps\) in a neighborhood of \(N_2\).
By interpolation with a cutoff there, take \(H\) equal to \(p_0\)
on \(N_2\cap Y\) with \(\norm{H-G}_Y\le2\eps\).
For empty \(K\) use \(p_0=0,\ H=G\) and empty neighborhoods.

On \(Z=Y\setminus\inter N_1\), \(\delta_B<\eps\) and \(d_2=0\).
Use \Prop{prop:perturb} with \(t=1,\ \zeta=13\eps\) and a cutoff
equal to one off \(\inter N_2\), supported in \(Z\).
The new columns \(B'=B+\Delta\) preserve the prescribed restriction.
As in \Thm{thm:extension}, \eqref{eq:relativejets} applied to
\(H-p_0\) gives \(B'[H]\in\cM_\Sigma(B')\). By
\eqref{eq:fibre-norm} and \eqref{eq:action},
\[
   \norm{B'[H]-B[G]}\le C\eps(1+\norm G_Y),\qquad
                    \max_j\norm{\Delta_j}\le 13nM\eps ,
\]
where \(C\) may depend on \(B,A,m\), all fixed before \(\eps\).
For sufficiently small \(\eps\) this yields the required approximation
in the given open subset. The Baire argument of \Thm{thm:extension}
finishes the proof.
\end{proof}

Two examples explain why both the compact sets and the field occur
in the criterion.

\begin{example}\label{ex:circle}
Take a complex scalar drift on the disjoint union of two circles
mapping identically to the unit circle. Here \(d=2\). Take \(U\)
equal to \((1,0)\) on the first copy and \((0,1)\) on the second.
Then \(\delta_U(z)=\min_{|a|=1}\max(|a_1|,|a_2|)=1/\sqrt{2}\).
Thus \(K(U,1/\sqrt{2})\) is the circle, so \(m=2\) fails by
\Lem{lem:compacttests} and \Prop{prop:necessary}. Now identify the two points over \(1\) and
add one isolated point mapping to \(1\). Still \(d=2\) everywhere.
As \(z\to1,\ z\ne1\), the normalized difference of the two evaluations
has bounded Lipschitz norm tending to zero, by the distance between
the two points in the new compact metric space. For each \(\eta>0\),
\(K_\eta\) omits a punctured arc about \(1\) and has connected
complement. Two columns now suffice. The two drifts have the same
saturated set.
\end{example}

\begin{example}\label{ex:realrank}
On \([0,1]^2\), with coordinates \((x,y)\), let \(R(\theta)\)
be the real orthogonal rotation in coordinates one and three of
\(\R^4\), fixing the others. Let
\(J(z)=\left(\begin{smallmatrix}\Re z&-\Im z\\\Im z&\Re z\end{smallmatrix}\right)\)
represent complex multiplication. Put \(A(0,0)=0\) and elsewhere
\[
 A=R(\theta)\operatorname{diag}\big(J(x+\ii y),J(2x+\ii y)\big)R(\theta)^\trans,
 \qquad \theta=(\log\sqrt{x^2+y^2})^2 .
\]
This is a continuous normal field. At nonreal values \(d\le2\),
and \(d\le4\) everywhere with equality at zero and for small positive
real values. For \(m=4\), \(K_\eta\subset\R\) for every \(\eta>0\).
Thus \(\cP(K_\eta)=C(K_\eta)\), so complex columns attain \(m=4\)
by \Thm{thm:critical}.

For a real four-column matrix \(B\) satisfying the joint rank
condition, \(B(0,0)\) must be invertible. At a small real value
\(t>0\) take the left rows of the first block at \((t,0)\)
and those of the second block at \((t/2,0)\) in that order.
They are the corresponding rows of the two transposed rotations.
The determinant after applying these rows to \(B\) is
\[
 \det B(0,0)\cos\!\big((\log t)^2-(\log(t/2))^2\big)+o(1).
\]
Indeed one can replace both \(B\)'s by \(B(0,0)\) with error
\(o(1)\), and the two unrotated rows are fixed. The cosine takes
both signs with absolute value one arbitrarily near zero. The
continuous determinant must vanish, so \(m_*(A)=5\) over \(\R\)
by \Thm{thm:finite}.
\end{example}

\subsection{An extension to nonsemisimple eigenvalues}

At a saturated \(z\) with \(d_2(z)<m\), joint rank permits a jet
\(v\) with nonzero constant term and \(N_z B_z[v]=0\), as we will
see in \eqref{eq:secondrelation}. Then \(B_z[u^j v]=0\) for every
\(j\ge1\). We use these relations for chains of arbitrary length
without assuming a continuous Jordan basis.

\begin{theorem}\label{thm:criticalplus}
Suppose the projections of \(A\) are bounded and \(D\le m\).
Over \(\C\) assume \(d_2(z)<m\) for all \(z\in Y\). Over \(\R\)
assume \(d_2(z)<m\) for all \(z\in Y\setminus\R\).
Then \(m_*(A)\le m\) if and only if
\[
             \cP(K_\eta)=C(K_\eta)\qquad\text{for every }\eta>0
\]
and, when \(\F=\R\), the following two conditions also hold.
\begin{enumerate}
 \item The real-spectrum rank condition holds.
 \item \(\{t\in Y\cap\R:d_2(t)=m\}\) contains no nondegenerate
 interval.
\end{enumerate}
For \(\F=\C\), if \(\cP(K_\eta)=C(K_\eta)\) for every \(\eta>0\),
the generating tuples form a dense \(G_\delta\) in
\(C(X,\C^{n\times m})\).

For \(\F=\R\), assume \(\cP(K_\eta)=C(K_\eta)\) for every
\(\eta>0\) and conditions \textup{(1)} and \textup{(2)}.
For every real \(B^0\) generating on \(\Sigma(Y\cap\R)\), the
generating extensions of \(B^0\) form a dense \(G_\delta\) in
\[
 \{B\in C(X,\R^{n\times m}):B|_{\Sigma(Y\cap\R)}=B^0\}.
\]
\end{theorem}

The nonreal levels matter even with a generating real restriction.
Let \(X\) be the disjoint union of an isolated point \(x_0\) and a
closed disk \(Q\) of positive radius in the open upper half-plane.
Take \(n=2,\ m=1\) over \(\R\), with \(A(x_0)=\operatorname{diag}(-1,-2)\)
and \(A(z)=J(z)\) on \(Q\) as in Example~\ref{ex:realrank}.
The projections are orthogonal, \(D=1\) and \(d_2=0\). The column
\((1,1)^\trans\) at \(x_0\) generates on the real spectrum by
interpolation at \(-1,-2\). For \(z\in Q\), each unit
\(\ell\in\cL_z\) is a single evaluation by a unit row, so a
constant complex state of norm one gives \(|\ell(e)|=1\).
Hence \(Q\subset K_1\), and \Prop{prop:necessary} excludes every
generating extension.

For the proof of \Thm{thm:criticalplus} we first establish a
compactness fact used on both real and complex spectra. Put
\(s(z)=\delta_B(z)\) and \(r(z)=\# X_z\). The fact applies on
any compact \(Z\subset Y\) where the joint rank condition holds
for \(B\). In particular we can take \(Z=Y\cap\R\) with \(B\)
specified only on that restriction. All the rows involved then
act on classes in \(E[\Sigma(Z)]\).

\begin{lemma}\label{lem:strata}
Suppose \(B\) satisfies the joint rank condition on a compact
\(Z\subset Y\). On every \(Z\cap\{s\ge c\}\), \(c>0\), the
function \(r\) is lower semicontinuous. Where \(r\) is fixed
in this set, the points of \(X_z\) can be numbered continuously
locally and \(s\) is relatively continuous. The set \(S\cap Z\)
has a countable cover by compact sets with continuous numbering
of the points
\(x_i(z)\) on which all the ranks of
\((A(x_i(z))-zI)^j,\ 1\le j\le n\), are constant.
\end{lemma}

\begin{proof}
Choose a continuous lift of \(B\) if necessary. Take a convergent
sequence in \(Z\cap\{s\ge c\}\) and at each term take
orthonormal bases of the left eigenspaces, separately at each
parameter point. Pass to a subsequence on which the number of
groups and their sizes are fixed and the \(m\) rows and associated
points all converge. Write \(F_i(z)\) for the orthonormal rows
at the \(i\)-th point applied to \(B\) there. By \eqref{eq:delta},
\[
       s(z)=\min_{|a|=1}\max_i |F_i(z)a|.
\]
Thus the matrix obtained by stacking the \(F_i\) has least
singular value at least \(c\), since its output norm dominates
the maximum of the group norms.
Hence the limiting rows at any one limit point are independent.
They exhaust all the left eigenspaces of the limiting fibre by
\(D\le m\). Thus every point of that fibre occurs in the limit,
and the number of points can only decrease. If \(r\) is unchanged
no groups have merged, so the limiting bases are orthonormal in
each group. Uniform convergence of the group norms on the unit
sphere then gives convergence of their minimized maximum, \(s\).
Separating the limit points by small disjoint neighborhoods gives
the asserted local numbering by the same subsequence argument.

Now \(S\cap Z=\bigcup_{j\ge1}(Z\cap\{s\ge 1/j\})\). In each such
compact set
the level sets of \(r\) are relatively locally closed. Number the
points on a countable cover by relatively open subsets of those
levels. On each, the finitely many rank level conditions are
again locally closed, by the minor test. Such pieces in a compact
metric space are countable unions of compact sets. This proves the
claim.
\end{proof}

On each compact piece of \Lem{lem:strata}, the spaces \(E_z\) and
the matrices \(N_z\) have local continuous coordinates. Indeed,
\(Q_z(x_i)\) is the quotient by \(\ran(A(x_i)-zI)^n\).
A constant rank matrix has locally continuous frames for its image
and its kernel, by an invertible minor. Orthogonal complements give
coordinates on quotients. The same applies to all images \(N_z^j E_z\).
In particular, on any real open interval in \(S\cap Z\), there is a
smaller interval with these properties, by the Baire category theorem.

On pieces where \(d_2<m\), after further localization there is
a continuous \(v(z)\in\bR^m\) with
\begin{equation}\label{eq:secondrelation}
                 |v_0(z)|=1,\qquad N_z B_z[v(z)]=0 .
\end{equation}
Indeed, \(a\mapsto N_z B_z a\bmod N_z^2 E_z\) is surjective by
\Lem{lem:module}. Choose a continuous unit vector \(a\) in its
kernel locally. Solve
\(N_z^2 B_z[b]=-N_z B_z a\) by a continuous right inverse on
\(N_z^2 E_z\) and set \(v=a+u b\). The rank assumptions ensure
all these choices are continuous on the chosen piece. At real
values with real data the choices can be made real.

\subsection{Generation on the real spectrum}

We prove the precise real condition needed to prescribe a restriction
in \Thm{thm:criticalplus}. Let \(Y_0=Y\cap\R\) and work on
\(E[\Sigma(Y_0)]\), with real columns. We use the same notation
\(B_z,N_z\) for the retained fibres. The result on this restriction
requires only bounded projections and \(D\le m\), with no
polynomial approximation hypothesis on the \(K_\eta\).

\begin{proposition}\label{prop:realaxis}
There exist \(m\) generating real columns on the real spectrum
if and only if conditions \textup{(1)} and \textup{(2)} of
\Thm{thm:criticalplus} hold. When they hold, generating columns are
dense among columns satisfying the joint rank condition there.
\end{proposition}

\begin{proof}
The empty real spectrum is immediate. We prove necessity on
the quotient and then establish sufficiency in three steps.

\Case{Necessity}
Condition (1) follows from the joint rank condition and lifting
the restriction. Condition (2) follows by the proof of
\Prop{prop:arc} on this quotient. For every \(z\in Y_0\) the
functionals annihilating \((A-zI)^2E\) vanish on
\(H_{\Sigma(Y_0)}\), since their rows vanish on the other generalized
eigenspaces. They therefore test approximations in the quotient
with the same norms.

\Case{Sufficiency}
Let \(\mathcal B\) be the nonempty space of real
column tuples satisfying the joint ranks on \(Y_0\). It is a
\(G_\delta\) in a Banach space by the open conditions in the proof
of \Prop{prop:genericrank}, hence a Baire space. We find dense open
subsets of \(\mathcal B\) that exclude every possible annihilator.

\Case{Step 1. A bounded variation row}
If \(B\in\mathcal B\) fails to generate, let \(\ell\ne0\) be a real
continuous functional annihilating its polynomial span.
The functional
\[
                       \mu(H)=\ell(B[H])
\]
on continuous real jets is nonzero by \Lem{lem:module}. Write
\(\mu_j\) for its row measure in degree \(j\).
Since \(\mu(\pjet p)=0\), the identity
\eqref{eq:real-distribution} holds on the entire real line.
Indeed, polynomials approximate any smooth test on an interval
containing \(Y_0\) through order \(L-1\) by approximating the last
derivative and integrating. Thus the highest nonzero index \(j\)
is positive and \(\mu_j=b(t)\dd t\) locally with \(b\) of bounded
variation, by the primitive argument following
\eqref{eq:real-distribution}. On a nondegenerate closed interval
\(J\subset Y_0\) with rational endpoints, after scaling \(\ell\)
and taking an integer \(M_0\ge1\) we have
\begin{equation}\label{eq:bvbad}
 \norm\ell\le M_0,\qquad 1\le |b|\le M_0\ \text{a.e. on }J,
                 \qquad \operatorname{Var}_J b\le M_0 .
\end{equation}
It suffices for each \(j,J,M_0\) to find a dense open subset of
\(\mathcal B\) excluding these conditions for such \(\ell,\mu\)
with \(\mu_k=0\) for \(k>j\).

\Case{Step 2. Local tests with small state norm}
Fix \(B\in\mathcal B\) and its prescribed neighborhood.
We use continuous changes of columns \(B[R]\) for invertible
matrices \(R\) over \(C(Y_0,\bR)\) with real coefficients, acting
as in \eqref{eq:action} on each column of \(R\).
These preserve the joint ranks because the degree-zero matrices
are invertible. We will produce a nearby \(B'\) with small
\(B'[u^j v]\) on short intervals, for directions \(v\) whose
leading vectors rule out \eqref{eq:bvbad}.

Fix \(0<\tau<1/2\) to bound the change of the leading vectors.
Given any \(m\) real unit vectors \(a_i\), we can choose real unit
vectors \(c_i\) with \(|c_i-a_i|<\tau\) and
\begin{equation}\label{eq:uniform-frame}
                    \max_i|b c_i|\ge\kappa |b|
               \quad\text{for all rows }b ,
\end{equation}
where \(\kappa>0\) depends only on \(m,\tau\). Perturb to an independent
tuple and then use compactness of the set of initial tuples to take
a uniform lower bound. Put \(T_i=I_m+(a_i-c_i)c_i^\trans\).
Then \(T_i c_i=a_i\), and \(T_i\) can be interpolated to the identity
through invertible matrices by a scalar cutoff. By the bounded action
\eqref{eq:action}, right multiplication by a field of such matrices
costs \(O(\tau)\) on a fixed bounded neighborhood of \(B\).
Choose \(\tau\) so this uses less than half the available perturbation.

If \(S\) contains an open subinterval of \(J^\circ\), use
\Lem{lem:strata} to obtain a smaller open interval \(J'\) with
continuous coordinates and constant ranks. Since \(d_2\) is then
constant, condition (2) gives \(d_2<m\) there. After shrinking
\(J'\) we have a continuous real solution of \eqref{eq:secondrelation}.
Otherwise set \(J'=J^\circ\), where points with \(d<m\) are dense.

In \(J'\) choose \(N_0>4M_0/\kappa\) disjoint open subintervals,
each containing a group of \(m\) disjoint smaller intervals.
In each group choose a center \(z_i\) and a jet function \(v_i\)
on the \(i\)-th small interval. Denote its leading unit vector at
the center by \(a_i\).

On a saturated interval \(J'\subset S\) use the solution of
\eqref{eq:secondrelation} there and leave \(B\) unchanged at this
stage. When \(J'\setminus S\) is dense, choose \(z_i\notin S\)
and take \(v_i\) constant with \(B_{z_i}[v_i]=0\), as allowed by
\eqref{eq:higher} with no correction. Dividing by
\(a_i^\trans v_i\), normalize \(a_i^\trans v_i=1\) in the ring.
In this latter construction change \(B\) near each \(z_i\) by the
jet matrix
\[
            I_m-(1-\epsilon)\chi_i v_i a_i^\trans ,
                        \qquad 0<\epsilon<1 ,
\]
where \(0\le\chi_i\le1\) equals one on a neighborhood of the center.
This is invertible since \(v_i a_i^\trans\) is idempotent.
The supports can be taken so small that the changes of the actual
columns stay within half the perturbation budget, uniformly in
\(\epsilon\), by upper semicontinuity of \(\norm{B_z[v_i]}\)
and \eqref{eq:fibre-norm}. On the smaller neighborhood the new
column map takes \(v_i\) to \(\epsilon B_z[v_i]\).

Use \eqref{eq:uniform-frame} for each group and apply the ordinary
matrices \(T_i\) on still smaller intervals, interpolating to
identity away from them. Denote the resulting columns by \(B'\)
and set \(w_i=T_i^{-1}v_i\) locally. On a sufficiently small
interval the leading term \((w_i)_0\) differs from \(c_i\) by
less than \(\kappa/(8M_0)\). Choose a nonnegative continuous test
\(f_i\) supported inside that interval with integral one. For
each \(i\) we can achieve
\begin{equation}\label{eq:tinytest}
                     \norm{B'[u^j f_i w_i]}<\kappa/(8M_0).
\end{equation}
The product is extended by zero. On a saturated interval its
image is zero by \eqref{eq:secondrelation}, since \(j\ge1\).
For centers outside \(S\) the image is
\(\epsilon B[u^j f_i v_i]\), so choose \(\epsilon\) after all
these finitely many tests have been fixed.
The strict bounds persist in a relative neighborhood of \(B'\)
in \(\mathcal B\).

\Case{Step 3. Exclusion of the row}
If any columns in that neighborhood admit a functional from
Step~1, apply it to the fixed tests of \eqref{eq:tinytest}.
Only degree \(j\) contributes. Thus for every group and every
member of it,
\[
       \left|\int f_i b(w_i)_0\dd t\right|<\kappa/8,\qquad
       \left|\int f_i b c_i\dd t\right|<\kappa/4 .
\]
In at least one group the variation of \(b\) on the entire group
interval is less than \(\kappa/4\), by the choice of \(N_0\).
There take a Lebesgue point with row \(b_*\) of norm at least one.
By \eqref{eq:uniform-frame} some \(i\) has
\(|b_* c_i|\ge\kappa\), so
\(\left|\int f_i b c_i\dd t\right|\ge3\kappa/4\), a contradiction.
The union of the neighborhoods thus obtained is open dense for
each \(j,J,M_0\). The Baire intersection proves the proposition.
\end{proof}
\section{Higher derivatives at saturated eigenvalues}\label{sec:criticaljets}

We prove \Thm{thm:criticalplus}. A polynomial chosen to approximate
the degree-zero coefficient on \(K(B,\eps)\) may have large derivatives
even very close to this set. We approximate the state where
\(\delta_B\) stays positive. To control nearby points we also
approximate every jet coefficient on selected subsets of rectangle
sides. After proving a local approximation result, we enlarge the
compact set finitely many times, in order of the number of parameter
points in a fibre.

\subsection{A local test on a set of polynomial approximation}

Let \(K\subset\C\) be compact with \(\cP(K)=C(K)\), and let
\(\mu\) be a vector of measures on \(K\), viewed as a functional on
\(C(K,\bR^m)\). For \(v\in C(K,\bR^m)\) write
\((v\cdot\mu)(c)=\mu(vc)\). We will localize as in
\Sec{sec:jets} under the weaker assumption that only the
positive-degree measures of \(v\cdot\mu\) vanish locally.

\begin{lemma}\label{lem:localjet}
There is a dense \(G_\delta\) of \(v\in C(K,\bR^m)\) with the
following property simultaneously for every continuous linear
functional \(\mu\) on \(C(K,\bR^m)\) and every open \(O\subset\C\).
If
\[
 \mu(\pjet p)=0\quad(p\in\C[z]^m),\qquad
 \mu(vu c)=0\quad(c\in C(K,\bR),\ \supp c\subset O),
\]
then \(\mu|_O=0\).
\end{lemma}

\begin{proof}
We first show that a compactly supported distribution \(S_0\) on
\(K\) annihilating holomorphic polynomials and locally a measure
in an open set \(U\) must vanish in \(U\). Put
\(T=E_1*S_0\), with \(E_1=1/(\pi z)\).
Its expansion at infinity vanishes by the moments, so
\(\supp T\subset K\) by holomorphicity off \(K\) and connectedness
of the complement. The expansion is valid for distributions by
convergence through any fixed finite order on a neighborhood of
the support. In \(U\), \(T\) is locally integrable, since locally
it is the sum of the convolution of a measure with \(E_1\) and a
holomorphic function. For \(\chi\in C^\infty_c(U)\) the distribution
\[
                \bpartial(\chi T)=\chi S_0+(\bpartial\chi)T
\]
is a measure supported on \(K\) and annihilates all holomorphic
polynomials. Hence it is zero by \(\cP(K)=C(K)\). Convolution
with \(E_1\) gives \(\chi T=0\), so \(S_0|_U=0\).

Consequently, where \(v=\pjet V_0\) locally for a polynomial
column \(V_0\), the hypotheses of the lemma imply \(v\cdot\mu=0\)
locally in \(O\), including degree zero. Indeed apply the preceding
argument to
\[
 f\longmapsto
     \mu\left((\pjet V_0)\sum_{j<L}\frac{\partial_z^j f}{j!}u^j\right).
\]
This distribution annihilates polynomials by multiplicativity
of jets. On the specified open part it reduces to a measure on
values, since the positive degrees vanish.

We strengthen \Lem{lem:half} as follows. Given \(\xi>0\), in
addition to its approximation requirements we can obtain the
following decomposition of the \emph{whole} testing compact \(Z\).
Use the coordinates \(y,\tau,\tau_0\) from that proof.
\begin{itemize}
\item On \(Z\cap\{\tau\le\tau_0\}\) we have \(\norm{\pjet q}<\xi\).
This closed part includes \(Z\cap\{y\le a\}\) and the strip
where \(V\) returns to \(V_*\).
\item Finitely many disjoint closed transition bands in
\(Z\cap\{\tau>\tau_0\}\) satisfy \(|q|<\xi\). They lie in
\(y>a\) since \(\norm\phi_\infty<(b-a)/10\).
\item On the remaining relatively open part, also in \(y>a\),
\(V\) agrees locally with a polynomial jet.
\end{itemize}
The level \(\tau=\tau_0\) belongs to the low part and both edges
of every band belong to that band. These assignments allow measures
to charge the interfaces.

To see this, keep \(\eta,\Delta H\) from Step~1 of
\Lem{lem:half}. Choose \(M_1\) so large that
\(1/(M_1\eta)<\xi/3\). In each overlap perform \(M_1\) pairs of
transitions as in Figure~\ref{fig:transitions}. In each pair move
\(V_i\) to \(V_i+\eta\Delta H\) while increasing the target by
\(\Delta H/M_1\), then return to \(V_i\) with the target fixed.
Finally move to \(V_{i+1}\) with target \(H_{i+1}\).
The multipliers in \eqref{eq:band} are \(1/(M_1\eta)\) on the
outward transitions and zero on the others. The target models stay
between the original two and the change in the column is as small
as before. All bands can be placed strictly above \(\tau_0\), with
positive margins between them. With this finite family fixed,
Steps~2 and~3 of \Lem{lem:half} give the stated bounds, including
the jet estimate up to \(\tau_0\).

To obtain the generic assertion, use the rational coordinates
\eqref{eq:inversion} with \(z_0\notin K\), on all of \(K\).
The compact set \(w(K)\) again has empty interior and connected
complement, since inversion is a homeomorphism of the sphere
and deleting a point from an open connected planar region does
not disconnect it. Pulling \(w\)-jets back to \(K\) by the
substitution following \eqref{eq:inversion} preserves products
and the positive-degree ideal. Composing a functional with this
pullback gives a functional on \(w(K)\). If the original one
annihilates polynomial jets, so does the transformed one by
\eqref{eq:rationaljets} on \(K\) with pole \(z_0\).

In these coordinates set \(Z=w(K)\), \(y=\Im w\) and take positive
rationals \(a<b\). Fix \(H\in C(Z,\bR^m)\) supported in \(\{y>b\}\).
For \(\eps>0\) require \(|\mu(H)|<\eps\) for every functional
\(\mu\) of norm at most one satisfying the two annihilations of
\Lem{lem:localjet} with \(O=\{y>a\}\).
Here \(v,\mu\) are expressed in the new coordinate. This condition
is open in \(v\) by weak-star compactness. The annihilations
persist under joint uniform convergence of \(v\) and weak-star
convergence of bounded functionals.

For density apply the strengthened construction to \(H\) and
the given column, with approximation errors below \(\xi\).
Call the perturbed column \(v\). On the open polynomial pieces
\(v\cdot\mu\) vanishes in every degree by the distribution argument.
On the closed bands the positive degrees vanish since \(y>a\),
and the remaining measure tests only \(q\). On the low part the
entire jet is small. Each coefficient measure of \(v\cdot\mu\)
has variation at most \(\norm v_\infty\), by testing one coefficient
at a time. Hence
\[
 |\mu(H)|\le \norm{H-\pjet p-v\pjet q}_Z
                  +|(v\cdot\mu)(\pjet q)|
           \le \xi+L\norm v_\infty\,\xi .
\]
We may take \(\xi\) arbitrarily small with \(\norm v_\infty\)
bounded. The estimate is uniform over the specified unit ball.

Use a countable dense family of targets in each indicated subspace
and tolerances tending to zero, for all the rational choices. Every
point \(z_*\in K\cap O\) lies in a cap \(U_2\) with
\(\cl{U_1}\subset O\) in the original plane. Indeed, since \(K\)
has empty interior, we can choose a rational-coordinate pole
\(z_0\notin K\) so close to \(z_*\) that some
\(\gamma\in\mathbb Q+\ii\mathbb Q\) satisfies
\[
 2|z_*-z_0|<|\gamma|<\dist(z_0,\C\setminus O),\qquad
               \Im\frac{\gamma}{z_*-z_0}>2 .
\]
These strict inequalities give the two inclusions as in
\eqref{eq:cap}. For any functional in the lemma we can rescale
its transform into the unit ball. The countable conditions then
exclude support anywhere in \(K\cap O\).
\end{proof}

\subsection{Keeping specified jets while approximating the state}

Return to \(A\) with bounded projections and fix columns \(B\)
satisfying the joint rank condition everywhere. For a jet matrix
\(R\in C(Y,\mathrm{GL}_m(\bR))\), the columns \(C=B[R]\) satisfy
\(C[H]=B[RH]\). For a compact \(K\subset Y\) let
\(E|_K=E[\Sigma(K)]\). The norm of the restriction of any class
is bounded below by \(\sup_{z\in K}\norm{e_z}\) and above by \(nM\)
times this supremum by \eqref{eq:fibre-norm} and
\Lem{lem:quotnorm}. Thus \(C[H]|_K\) for \(H\) defined only on
\(K\) is well defined by arbitrary continuous extension.

\begin{lemma}\label{lem:stableapprox}
Let \(P_0\subset K\subset Y\) be compact,
\(\cP(K)=C(K)\), and suppose
\[
             d(z)=m,\qquad d_2(z)<m
                            \qquad(z\in K\setminus P_0).
\]
Let \(H\in C(K,\bR^m)\) have restriction to \(P_0\) uniformly
approximable by polynomial jets. Take invertible jet matrices
\(R\in C(Y,\mathrm{GL}_m(\bR))\) equal to the identity on \(P_0\)
and write \(C=B[R]\). For a dense \(G_\delta\) of such \(R\),
simultaneously for all such targets \(H\), each \(\eps>0\) admits a
polynomial column \(p\) with
\begin{equation}\label{eq:stableapprox}
  \norm{C[\pjet p-H]|_K}<\eps,\qquad
                       \norm{\pjet p-H}_{P_0}<\eps .
\end{equation}
In particular \(R\) may be arbitrarily close to the identity.
In the real case assume \(K,P_0\) symmetric and \(K\cap\R\subset P_0\).
The same conclusion holds in the space of symmetric \(R\) equal
to the identity on \(P_0\cup(Y\cap\R)\). For symmetric targets
one may then take \(p\) with real coefficients.
\end{lemma}

\begin{proof}
Cover \(K\setminus P_0\) by countably many compact pieces \(Z\)
supporting a continuous solution \(v\) of
\eqref{eq:secondrelation}. This is possible by \Lem{lem:strata}
and the argument for \eqref{eq:secondrelation}, using a compact
exhaustion off \(P_0\) and shrinking the pieces. In the real case
take pieces on one side of the real axis at a time.

Fix such a piece, set \(w=R^{-1}v\) there, and let \(O\) range over
a countable base of open sets with closures disjoint from \(P_0\).
For measures on \(K\) we impose the implication
\begin{equation}\label{eq:supportcondition}
 \left.
 \begin{aligned}
 \mu(\pjet p)&=0 &&(p\in\C[z]^m),\\
 O\cap\supp\mu&\subset Z,\\
 \mu(wu c)&=0 &&(c\in C(K,\bR),\ \supp c\subset O)
 \end{aligned}
 \right\}
 \quad\Longrightarrow\quad \mu|_O=0 .
\end{equation}
For the tests in \eqref{eq:supportcondition} extend \(w\) continuously
to \(K\). The support condition ensures that only its values on
\(Z\) matter. Use a countable dense family of \(H\in C(K,\bR^m)\)
supported in \(O\). For each such \(H\) and each positive rational
\(\eps\), require
\[
 |\mu(H)|<\eps \qquad
 \bigl(\norm\mu\le1,\ \mu\text{ satisfying the hypotheses of }
 \eqref{eq:supportcondition}\bigr).
\]
The intersection of these conditions is exactly
\eqref{eq:supportcondition}.
For a convergent sequence of \(R\)'s the \(w\)'s converge on \(Z\).
One can extend them to \(K\) with uniform convergence by extending
their differences from the limit. Weak-star limits of the bounded
functionals preserve the annihilations and the support condition,
the latter by testing in \(O\setminus Z\). Weak-star compactness
therefore gives openness of each condition.

For density, extend \(w\) to \(K\) and perturb this extension slightly
to \(\widetilde w\) given by \Lem{lem:localjet}. On \(Z\) it still
has a continuous left inverse \(b\), bounded for sufficiently small
perturbations, since its constant term stays bounded away from zero.
Modify \(R\) on \(Z\) to
\[
                        R+(v-R\widetilde w)b .
\]
The new inverse sends \(v\) to \(\widetilde w\). This is an arbitrarily
small change, which extends to \(Y\) preserving the identity on
\(P_0\) and invertibility. In the real case prescribe the reflected
change on the disjoint reflected piece, and extend symmetrically
with zero change on the real axis. The extension used to apply
\Lem{lem:localjet} need not itself be symmetric. Only its values
on \(Z\) are used in \eqref{eq:supportcondition}. Thus the
implication holds for this modified matrix on the chosen piece.
Invertibility is open in the closed affine space with the specified
restrictions, also for symmetric matrices. Baire therefore gives all
the implications for a dense \(G_\delta\) of admissible matrices.

Fix such an \(R\) and suppose \((\ell,\nu)\) annihilates
\((C[\pjet p]|_K,\pjet p|_{P_0})\) for every complex polynomial
column. Define
\[
                 \mu(H)=\ell(C[H]|_K)+\nu(H|_{P_0}).
\]
If \(T=\supp\mu\) is not contained in \(P_0\), the locally compact
space \(T\setminus P_0\) is covered by the countably many compact
pieces intersected with \(T\). Baire gives a nonempty relatively
open part in one piece. Choose a base set \(O\) with
\(\varnothing\ne T\cap O\subset Z\) and \(\cl O\cap P_0=\varnothing\).
On \(Z\), \(C_z[u w]=N_z B_z[v]=0\). Hence for every \(c\)
supported in \(O\) the state \(C[wu c]\) vanishes on all fibres
over \(T\). To check \(\mu(wu c)=0\), multiply the argument by
cutoffs equal to one on \(T\) and supported on shrinking neighborhoods
of \(T\). This leaves the measure pairing unchanged. The \(\nu\)
term is zero and the first term tends to zero by upper semicontinuity
of the fibre norms and \eqref{eq:fibre-norm}. This contradicts
\eqref{eq:supportcondition}.

Thus \(\mu\) is supported on \(P_0\) and annihilates polynomial jets.
It annihilates every \(H\) as in the lemma. Hahn--Banach in the
product space \(E|_K\times C(P_0,\bR^m)\) gives
\eqref{eq:stableapprox}. In the symmetric case average the polynomial
column with its reflection for symmetric targets.
\end{proof}

\subsection{Controlling the cost of a change of columns}

Assume the hypotheses of \Thm{thm:criticalplus}, including
\(\cP(K_\eta)=C(K_\eta)\) for every \(\eta>0\) and, over \(\R\),
conditions (1) and (2). Write \(F_0=\varnothing\) over \(\C\)
and \(F_0=Y\cap\R\) over \(\R\). Let \(B\) satisfy the joint
rank condition, with a generating restriction to \(\Sigma(F_0)\).
Through all changes of columns we keep
\(s(z)=\delta_B(z)\) for this original \(B\) and \(r(z)=\# X_z\).
For every \(c>0\) we have
\begin{equation}\label{eq:uniontest}
               \cP(F_0\cup\{s\ge c\})=C(F_0\cup\{s\ge c\}).
\end{equation}
Indeed, \(\{s\ge c\}=K(B,c)\) lies in some \(K_\eta\) with
\(\eta>0\) by \Lem{lem:compacttests}. It inherits polynomial density
from \(K_\eta\) by continuous extension. For real data this set is
symmetric. By \eqref{eq:adjoin} and \eqref{eq:lavrentiev} we can
adjoin a compact real interval containing \(F_0\) while preserving
polynomial density, then restrict to the union in \eqref{eq:uniontest}.

\begin{lemma}\label{lem:cost}
Let \(G\in C(Y,\bR^m)\) and \(\eps,\delta>0\). In any neighborhood
of the identity in \(C(Y,\mathrm{GL}_m(\bR))\) one can find \(R\)
with \(R|_{F_0}=I_m\), together with a compact set \(K\) satisfying
\(F_0\subset K\subset Y\) and \(\cP(K)=C(K)\).
There are then a polynomial column \(p\) and a continuous
\(0\le\theta\le1\) on \(Y\), equal to one near \(K\), with the
following bounds for \(C=B[R]\) and \(h=\theta(\pjet p-G)\).
\begin{equation}\label{eq:cost}
 \sup_{z\in Y}\norm{C_z[h(z)]}<\eps,\qquad
           s(z)(1+\norm{h(z)})<\delta\quad(z\in Y\setminus K).
\end{equation}
In the real case we assume \(G\) symmetric and take symmetric
choices, with real polynomials.
\end{lemma}

\begin{proof}
Choose \(0<\delta_0<\cdots<\delta_m<\delta\).
We construct \(F_j,p_j,\theta_j,h_j\) for \(0\le j\le m\), with
\(h_j=\theta_j(\pjet p_j-G)\) and \(\theta_j=1\) near \(F_j\),
updating \(C\) by successive arbitrarily small invertible changes
of columns that preserve the restriction to \(F_0\).
The compact sets are increasing, \(F_j\setminus F_0\) lies in
some \(\{s\ge c_j\}\), \(c_j>0\), and we require
\begin{equation}\label{eq:inductive}
 s(z)(1+\norm{h_j(z)})<\delta_j
       \quad (z\in S\setminus F_j,\ r(z)\le j).
\end{equation}
We keep \(\sup_z\norm{C_z[h_j(z)]}<(j+1)\eps/(m+2)\).

Start with \(C=B\). By generation on \(F_0\), choose \(p_0\)
so the fibre errors \(B_z[\pjet p_0-G]\) on \(F_0\) have norm
strictly below \(\eps/(m+2)\). Upper semicontinuity permits a
cutoff \(\theta_0\) equal to one near \(F_0\) and supported where
the same strict bound holds. For empty \(F_0\) take \(p_0=\theta_0=0\).
There are no points to check in \eqref{eq:inductive} for \(j=0\).

Fix \(1\le j\le m\), put \(K_*=F_{j-1}\), \(w=1+\norm{h_{j-1}}\)
pointwise, and choose \(\delta_{j-1}<a<b<\delta_j\).
We describe the enlargement, the approximation on it, and the
estimate just outside it.

\Case{Step 1. The enlarged set and its selected side intersections}
For \(c=a,b\) define
\[
         L_c=\{z\in S:r(z)\le j,\ s(z)w(z)\ge c\}.
\]
These sets are compact by upper semicontinuity of \(s\) and
\Lem{lem:strata} on \(\{s\ge c/\norm w_\infty\}\).
On \(L_a\setminus K_*\) one has \(r=j\) by
\eqref{eq:inductive} for \(j-1\), hence \(s\) is continuous there.
Cover \(L_b\setminus K_*\) by the interiors of closed axis-parallel
rectangles \(D_i\) disjoint from \(K_*\), locally finite off \(K_*\),
with \(sw>a\) on \(D_i\cap L_a\). Such rectangles exist by relative
continuity. For local finiteness one may cover successive compact
bands of distances between \(2^{-l-1}\) and \(2^{-l}\) from \(K_*\)
by finitely many rectangles of diameter less than \(2^{-l-2}\),
using also a finite cover farther away. If \(K_*=\varnothing\)
only a finite cover is needed.

We may choose every side line to meet \(L_a\) in a compact set
containing no interval. For example, for each nondegenerate interval
with rational endpoints the set of abscissas whose vertical section
contains that interval is closed and has empty interior, since
\(L_a\) has empty interior by \eqref{eq:uniontest}. The countably
many such sets leave a dense set of allowable lines by Baire.
Use the same argument horizontally. In the real case take the
rectangles in reflected pairs, since the new part misses \(F_0\).

Put
\begin{equation}\label{eq:edge}
 F_j=K_*\cup\Big(L_a\cap\bigcup_i D_i\Big),\qquad
 P_0=K_*\cup\Big(L_a\cap\bigcup_i\partial D_i\Big).
\end{equation}
Both sets are compact by local finiteness off \(K_*\), and
\(L_b\subset F_j\). On \(F_j\setminus K_*\) we have
\(s\ge a/\norm w_\infty\). Taking the minimum with the previous
positive bound on \(K_*\setminus F_0\) gives \(c_j>0\) with
\(F_j\subset F_0\cup\{s\ge c_j\}\). Thus \(\cP(F_j)=C(F_j)\)
by \eqref{eq:uniontest} and restriction. Every point in
\(P_0\setminus K_*\) has arbitrarily small neighborhoods relatively
open and closed in \(P_0\), missing \(K_*\). Indeed, locally there are finitely many
side lines. To cut out a small box, its two vertical boundaries
can avoid the finitely many vertical lines and the nowhere dense
compact sets of abscissas on the horizontal lines. Choose horizontal
boundaries in the same way.

Figure~\ref{fig:levels} shows the distinction in \eqref{eq:edge}.
The higher level \(L_b\) determines what must be covered.
The lower level \(L_a\) determines which points to retain inside
the rectangles and on their sides. Crosses and squares together
mark \(P_0\) in the schematic.

\begin{figure}[tbp]
 \centering
\begin{tikzpicture}[x=1cm,y=1cm,font=\small,
    old/.style={black,line width=0.9pt},
    lower/.style={draw=curveblue,fill=white,line width=0.85pt},
    higher/.style={fill=curveorange},
    side/.style={fill=black}]
  \draw[black!65,line width=0.75pt] (1.65,0.18) rectangle (5.6,3.10);
  \node[anchor=north west] at (1.74,3.07) {\(D_k\)};
  \foreach \x/\y in {0.30/1.65,0.76/1.39,1.15/1.77,0.84/0.86,9.15/2.98} {
    \draw[old] (\x,\y) ++(-2.7pt,-2.7pt) -- ++(5.4pt,5.4pt);
    \draw[old] (\x,\y) ++(-2.7pt,2.7pt) -- ++(5.4pt,-5.4pt);
  }
  \node at (0.72,2.26) {\(K_*\)};
  \foreach \x/\y in {1.08/0.40,2.18/1.15,2.53/2.01,3.62/0.52,3.88/2.22,
      4.72/1.14,5.18/2.48,6.06/1.61,6.36/1.61,6.83/1.61,7.48/1.61,
      8.29/1.61,7.28/0.56,9.15/2.45} {
    \draw[lower] (\x,\y) circle[radius=2.25pt];
  }
  \foreach \x/\y in {2.96/1.38,3.25/2.42,3.88/1.65,4.51/2.09,9.15/1.92} {
    \path[higher] (\x,\y) ++(0,3.85pt) -- ++(3.7pt,-6.4pt)
       -- ++(-7.4pt,0) -- cycle;
  }
  \foreach \x/\y in {1.65/2.15,2.97/3.10,4.34/0.18,5.60/1.61,5.60/2.63,9.15/1.39} {
    \path[side] (\x,\y) ++(-2.7pt,-2.7pt) rectangle ++(5.4pt,5.4pt);
  }
  \draw[densely dashed,black!85,line width=0.65pt] (5.29,1.29) rectangle (5.90,1.93);
  \node at (5.08,1.61) {\(z\)};
  \draw[->,line width=0.8pt] (8.34,2.04) -- (6.11,2.04)
     node[midway,above] {\(z_i\to z\)};
  \node[anchor=west] at (9.42,2.98) {old set \(K_*\)};
  \node[anchor=west] at (9.42,2.45) {\(L_a\setminus L_b\)};
  \node[anchor=west] at (9.42,1.92) {\(L_b\)};
  \node[anchor=west] at (9.42,1.39) {\(L_a\cap\partial D_k\)};
  \node[anchor=west] at (8.92,0.68) {State error on \(F_j\)};
  \node[anchor=west] at (8.92,0.16) {Jet error on \(P_0\)};
\end{tikzpicture}
 \caption{Schematic of \eqref{eq:edge}. The dashed box isolates a
 relatively open and closed piece of \(P_0\) at the limit point in
 \eqref{eq:edge-limit}.}\label{fig:levels}
\end{figure}

\Case{Step 2. Approximation on \(F_j\)}
Put \(H=G+h_{j-1}\). On \(K_*\), \(H=\pjet p_{j-1}\), and \(H\)
is a uniform limit of polynomial jets on \(P_0\). To prove the
latter assertion subtract \(\pjet p_{j-1}\). The compact part
where the norm of the difference is at least a given positive
tolerance lies in \(P_0\setminus K_*\). By Step~1 it is covered
by finitely many disjoint relatively open and closed pieces of
arbitrarily small diameter, taking successive differences of a
finite cover. On each, use the ordinary Taylor polynomial whose
jet is the prescribed difference at a chosen point of the piece.
The approximation is uniform by continuity and boundedness of
the coefficients. On the rest use zero. This piecewise polynomial
is holomorphic on a neighborhood of \(P_0\) with disjoint pieces.
Since \(\C\setminus P_0\) is connected, a sufficiently small filled
neighborhood as in \eqref{eq:fullneighborhoods} lies inside that
neighborhood. Runge approximation there and Cauchy estimates give
the desired jet approximation. Average by reflection when required.

Now \(F_j\setminus P_0\subset S\setminus F_0\), so \(d_2<m\)
there. Apply \Lem{lem:stableapprox} with the current columns
in place of \(B\), obtaining an arbitrarily small change to columns
\(C'\) and a polynomial \(p_j\) such that
\begin{equation}\label{eq:jnear}
 \norm{C'[\pjet p_j-H]|_{F_j}}
       \quad\text{and}\quad \norm{\pjet p_j-H}_{P_0}
                      \quad\text{are arbitrarily small}.
\end{equation}
The first error is a state norm in \(E|_{F_j}\). The second
controls every coefficient in \(C(P_0,\bR^m)\) and will be used
in Step~3. Since \(h_{j-1}\) is fixed before changing the columns,
we can also make \(\norm{(C'-C)[h_{j-1}]}\) arbitrarily small.
The triangle inequality gives
\[
       \norm{C'_z[\pjet p_j-G]}<(j+1)\eps/(m+2)
                                      \qquad(z\in F_j).
\]
Set \(C=C'\). Every change is by an invertible jet matrix equal to
the identity on \(F_0\), retaining the joint ranks. Their finite
product can be kept arbitrarily close to the identity.

\Case{Step 3. Estimating the cost outside \(F_j\)}
Consider a sequence \(z_i\in S\setminus F_j\) with \(r(z_i)\le j\)
and \(z_i\to z\in F_j\). We claim
\begin{equation}\label{eq:edge-limit}
            \inf_i s(z_i)>0\quad\Longrightarrow\quad z\in P_0.
\end{equation}
Indeed \(K_*\subset P_0\). If \(z\notin K_*\), then \(r(z)=j\)
by Step~1. A positive lower bound on \(s(z_i)\) gives a common
compact positive level containing the sequence and its limit.
By \Lem{lem:strata}, \(r(z_i)=j\) eventually and \(s(z_i)\to s(z)\).
Since \(s(z)w(z)>a\), eventually \(z_i\in L_a\). If \(z\) were
interior to any \(D_k\), the sequence would then enter \(F_j\).
Hence \(z\) lies on a side in \eqref{eq:edge}.

Every \(\zeta\in S\setminus F_j\) with \(r(\zeta)\le j\) satisfies
\(s(\zeta)w(\zeta)<b\) since \(L_b\subset F_j\). Choose the jet error in
\eqref{eq:jnear} below \((\delta_j-b)/(2(1+\sup s))\).
When \(\inf_i s(z_i)>0\), use \eqref{eq:edge-limit}, continuity of
\(\pjet p_j-H\) and \(H-G=h_{j-1}\) to obtain
\[
       \limsup_i s(z_i)\big(1+\norm{\pjet p_j(z_i)-G(z_i)}\big)
                \le b+(\delta_j-b)/2<\delta_j .
\]
The estimate holds for arbitrary such sequences by passing to a
subsequence realizing the upper limit and along which \(s(z_i)\)
converges. If \(s(z_i)\to0\), the product tends to zero because
\(p_j\) is now fixed.
By compactness there is a neighborhood of \(F_j\) where this
strict bound holds on \(\{z\in S\setminus F_j:r(z)\le j\}\).
By upper semicontinuity we may shrink the neighborhood so that
\(\norm{C_z[\pjet p_j-G]}<(j+1)\eps/(m+2)\) throughout its
intersection with \(Y\). Choose \(\theta_j\) supported there and
equal to one near \(F_j\).
Multiplication by \(\theta_j\) increases neither error. For
\(z\in S\setminus F_j\) with \(r(z)\le j\) outside this support,
\(h_j(z)=0\) and \(s(z)\le s(z)w(z)<b\). This proves
\eqref{eq:inductive} and the required state estimate.

After \(m\) steps every saturated point has \(r\le m\), and
\(s=0\) off \(S\). Taking \(K=F_m,\ p=p_m,\ \theta=\theta_m\)
therefore gives \eqref{eq:cost}.
\end{proof}

\subsection{Completion of the critical input criterion}

The second bound in \eqref{eq:cost} is designed for
\Prop{prop:perturb} with the weight \(1+\norm h\). This controls
the change of the state contributed by \(h\) even if the polynomial
derivatives in \(h\) are large.

\begin{proof}[Proof of \Thm{thm:criticalplus}]
\Case{Necessity}
\Prop{prop:necessary} gives \(\cP(K_\eta)=C(K_\eta)\) for every
\(\eta>0\). Restriction of generating real columns to the real
spectrum gives conditions (1) and (2) by \Prop{prop:realaxis}.

\Case{Sufficiency and relative density}
For both fields assume \(\cP(K_\eta)=C(K_\eta)\) for every
\(\eta>0\). In the real case assume also (1) and (2), and fix
any real \(B^0\) generating on \(\Sigma(F_0)\). Such restrictions
exist by \Prop{prop:realaxis}. In the complex case
\(F_0=\varnothing\) and the space of extensions is unrestricted.

By \Lem{lem:compacttests} and \eqref{eq:lavrentiev}, \(S\) is
the union of the compact sets \(K_{1/j}\) with empty interior.
Hence \(S\) has empty interior by Baire. Given a nonempty relatively
open set of extensions, \Prop{prop:genericrank} with \(F=F_0\)
gives \(B\) in it with all joint ranks. For a fixed target \(e\),
use \Lem{lem:module} to choose \(G\) with \(B[G]\) as close to
\(e\) as desired. The same positive-level approximation equalities
supply \eqref{eq:uniontest} for the use of \Lem{lem:cost}.

Choose a small budget \(\zeta>0\) and take \(0<\delta<\zeta/24\).
Apply \Lem{lem:cost} with these data and a small \(\eps>0\).
We can require the constant term \(R_0\) of its matrix \(R\)
to have norm at most two everywhere. For \(C=B[R]\),
\begin{equation}\label{eq:scompare}
                           \delta_C(z)\le 2s(z).
\end{equation}
Indeed, \(q_z C_z=q_z B_z R_0(z)\). For the least expansion of
this product use the normalized preimage under \(R_0(z)\) of a
minimizing unit vector for \(q_z B_z\).

Take \(N_1,N_2\) as in \eqref{eq:fullneighborhoods} about \(K\),
so that \(\theta=1\) on \(Y\cap N_2\), with the empty-set convention
as before. Set \(Z=Y\setminus\inter N_1\) and \(t=1+\norm h\).
On \(Z\), \(d_2<m\), and \eqref{eq:cost} and \eqref{eq:scompare}
give \(12t\delta_C<24\delta<\zeta\). In the real case \(Z\)
misses the real axis. Apply \Prop{prop:perturb} to \(C\), with
a cutoff supported on \(Z\) and equal to one off \(\inter N_2\).
Put \(B'=C+\Delta\), \(H=G+h\). On \(N_2\cap Y\) we have
\(H=\pjet p\). Thus \eqref{eq:relativejets} applies to
\(H-\pjet p\), and \eqref{eq:perturb} gives \(B'[vc]=0\)
for \(c\in I_{N_2}\). Consequently \(B'[H]\in\cM_\Sigma(B')\).

Finally, the target error is
\[
 B'[H]-e=(B[G]-e)+(C-B)[G]+C[h]+\Delta[G]+\Delta[h].
\]
We chose \(G\) to approximate \(e\) by \(B[G]\), then \(R\) close
enough to the identity to make \(\norm{(C-B)[G]}\) arbitrarily small.
By \eqref{eq:cost} and \eqref{eq:fibre-norm},
\(\norm{C[h]}\le nM\eps\). On \(Z\) we have
\((1+\norm{h(z)})\norm{\Delta_z}<\zeta\), and \(\Delta_z=0\)
elsewhere. Since \(N_z\) is uniformly bounded, \eqref{eq:fibre-norm}
gives
\[
 \norm{\Delta[G]}+\norm{\Delta[h]}
                 \le C_0\zeta(1+\norm G_\infty)
\]
with \(C_0\) depending only on the action and the dimensions.
Likewise \(B'\) is arbitrarily close to \(B\) and its prescribed
restriction is unchanged. For each target and
accuracy this gives a dense open approximation condition in the
chosen space of extensions. As in \Thm{thm:extension}, intersecting
over countably many dense targets and reciprocal integer errors gives
exactly the generating extensions. The intersection is dense by Baire.
\end{proof}
\section{The sharp column count on a planar spectral region}\label{sec:rows}

Continuous input columns can give density on a set with planar interior.
We now quantify the loss of this freedom as regularity increases.
In \Sec{sec:state} a local change of parameter will give the matrix
problem studied here. This part uses the polynomial reduction and
\eqref{eq:lavrentiev} but is independent of the constructions for
bounded and unbounded projections.

Let \(Q\subset\C\) be a closed rectangle with sides parallel to the
axes and nonempty interior. For a \(d\times m\) matrix \(F\) put
\[
             \cM_F=\{F(z)P(z):P\in\C[z]^m\}.
\]
We use area measure \(\dd A\) and write \(C^q(Q)\) for functions
with all real partial derivatives through order \(q\) continuous up
to the boundary, with their uniform norms. The Sobolev spaces
\(W^{q,p}(Q^\circ)\) use all weak derivatives through order \(q\)
in \(L^p\). The two spaces at \(q=0\) are \(C(Q)\) and
\(L^p(Q^\circ)\), respectively.

\begin{mainthm}\label{thm:rows}
Let \(d,m\ge1\), \(0\le q\le s\) be integers and \(0\le\alpha\le1\).
Set
\begin{equation}\label{eq:rowcount}
 t=\left\lfloor\frac{s+q+\ind_{\{\alpha=1\}}}{2}\right\rfloor,
 \qquad h=t+1,\qquad r=s-t+1 .
\end{equation}
For any one of the target spaces
\[
         C^q(Q,\C^d),\qquad
         W^{q,p}(Q^\circ,\C^d),\quad 1\le p<\infty ,
\]
there exists \(F\in C^{s,\alpha}(Q,\C^{d\times m})\) with \(\cM_F\)
dense if and only if
\begin{equation}\label{eq:rowthreshold}
                         m\ge dh+r .
\end{equation}
For fixed \(d,s,\alpha,q\) one real-valued \(F\) depending only on
\(y=\Im z\) attains the bound for all these target spaces at once.
\end{mainthm}

For one row the threshold is \(s+2\). For \(q=0\) and \(d>1\)
the Lipschitz endpoint matters already at \(s=1\), when the minimum
rises from \(d+2\) for \(\alpha<1\) to \(2d+1\) for \(\alpha=1\).

\subsection{Ranks of the antiholomorphic derivatives}

For the lower bound fix \(F\in C^{s,\alpha}(Q,\C^{d\times m})\).
Write \(\bpartial=(\partial_x+\ii\partial_y)/2\). For a holomorphic
column \(P\) with values in \(\C^m\) and \(0\le j\le s\) we use the stacks
\begin{equation}\label{eq:stack}
 W_j=\operatorname{col}(F,\bpartial F,\ldots,\bpartial^j F),
 \qquad W_j P=\operatorname{col}(FP,\bpartial(FP),\ldots,\bpartial^j(FP)).
\end{equation}
Here \(\operatorname{col}\) means vertical concatenation.
We need a bound on the holomorphic coefficients when the stack has
full column rank. This type of bound is related to bounded point
evaluations for polynomial modules. Yang
\cite[Theorem~2]{YangEvaluations} uses a nonvanishing determinant of
antiholomorphic derivatives for locally polyanalytic generators.
Here the stack can be rectangular. We use continuity of its entries
to compare the stack with a constant matrix on a small disk.

\begin{lemma}\label{lem:holbound}
Suppose \(F\in C^{s,\alpha}(Q,\C^{d\times m})\) and \(W_j\) in
\eqref{eq:stack} has full column rank at an interior point for some
\(0\le j\le s\). There are concentric disks \(U'\Subset U\Subset Q^\circ\)
about that point and a constant \(C\) such that
\begin{equation}\label{eq:holbound}
              \sup_{U'}|P|\le C\norm{FP}_{L^1(U)}
\end{equation}
for every column \(P\) holomorphic on a neighborhood of \(\cl U\).
Consequently such products cannot approximate every smooth compactly
supported target in \(L^1(U)\).
\end{lemma}

\begin{proof}
Choose \(U=B(a,R)\), \(R\le1\), with least singular value of \(W_j\)
at least \(c>0\) on \(\cl U\) and oscillation in operator norm less
than \(c\,2^{-j-3}\). Write \(H=FP\) and
\(\rho(z)=R-|z-a|\). If \(P\) is nonzero, let \(z_0\) maximize
\(\rho^{j+2}|P|\) on \(\cl U\) and put \(\rho_0=\rho(z_0)>0\).
A nonnegative smooth radial kernel of integral one, scaled to
\(B(z_0,\rho_0/2)\) and denoted by \(\psi\), gives by the mean
value property
\[
 W_j(z_0)P(z_0)=
   \int\psi W_jP\dd A+\int\psi\big(W_j(z_0)-W_j(z)\big)P(z)\dd A .
\]
In the first integral transfer the derivatives of \(H\) in
\eqref{eq:stack} to \(\psi\). Their contribution has norm at most
\(C_j\rho_0^{-j-2}\norm H_{L^1(U)}\). On the kernel support
\(|P(z)|\le 2^{j+2}|P(z_0)|\) by maximality. Thus the second
integral has norm at most \(c|P(z_0)|/2\). Absorbing this term gives
\eqref{eq:holbound} on the concentric disk of radius \(R/2\).

If \(FP_\nu\) converges in \(L^1(U)\), applying \eqref{eq:holbound}
to differences gives a holomorphic limit \(P_*\) on \(U'\) and the
target equals \(FP_*\) there almost everywhere. Choose a nonzero
smooth target supported in a strictly smaller concentric disk.
Equality holds throughout \(U'\) by continuity. On the intervening
annulus \(W_j P_*=0\) by \eqref{eq:stack}. Full column rank implies
\(P_*=0\) there and hence everywhere in \(U'\), a contradiction.
\end{proof}

Under the density assumption, integration by parts gives full row
rank at order \(t\) on a suitable disk. We then use \eqref{eq:holbound}
to exclude both a repeated rank above order \(t\) and full column rank.

\begin{proof}[Necessity in \Thm{thm:rows}]
Inside any given open subdisk choose a smaller disk where all
\(W_j\), \(0\le j\le s\), have constant ranks. This follows by
successively taking open sets where each rank attains its local
maximum. We can further restrict to disks where any required
nonzero minor stays nonzero.

\Case{Step 1. \(W_t\) has full row rank}
Otherwise a left null relation from such a minor gives rows \(a_j\)
in \(C^{s-t,\alpha}\), not all zero, satisfying
\begin{equation}\label{eq:rowrelation}
                     \sum_{j=0}^t a_j\bpartial^j(FP)=0 .
\end{equation}
For zero rank take a constant relation. For \(j>q\),
\[
 j-q\le t-q\le s-t+\ind_{\{\alpha=1\}} .
\]
Thus \(a_j\) has locally bounded weak derivatives through order
\(j-q\), including the last weak derivative of a Lipschitz function
when needed. Multiply \eqref{eq:rowrelation} by a smooth compactly
supported scalar \(\psi\) and integrate, moving \(j-q\) derivatives
to \(\psi a_j\) for \(j>q\). This yields a continuous functional
on every stated target space, including \(p=1\) in the Sobolev
exponent. These functionals cannot all vanish identically. If a
component \(a_{j_0,i}(z_0)\ne0\), take near \(z_0\) the target
\((\bar z-\bar z_0)^{j_0}\mathbf e_i/j_0!\), cut off within the disk.
Applying the differential expression at \(z_0\) gives
\(a_{j_0,i}(z_0)\), so some choice of \(\psi\) gives a nonzero
functional. This contradicts density.

\Case{Step 2. The rank increases at each order after \(t\)}
Suppose \(W_{j-1},W_j\) have equal rank \(l\) for some \(t<j\le s\).
Choose \(l\) independent rows of \(W_{j-1}\). After a column
permutation and multiplication on the left by an invertible minor's
inverse, their matrix is \((I_l,G)\). These rows are \(C^1\).
Their \(\bpartial\) derivatives belong pointwise to the same row
space, by the product rule and equality of the ranks. Since the
first \(l\) columns of \((0,\bpartial G)\) vanish, this gives
\(\bpartial G=0\). Consequently
\[
       F=(F_0,F_0G),\qquad FP=F_0(P_1+GP_2)
\]
with \(P_1+GP_2\) holomorphic. The stack of \(F_0\) through order
\(j-1\) has full column rank, since it consists of the chosen pivot
columns of \(W_{j-1}\). This contradicts \Lem{lem:holbound}.
The smooth target used there extends by zero to \(Q\), and all
the target norms control its local \(L^1\) error.

By \Lem{lem:holbound} also \(\rank W_s<m\). The two steps now give
\(m>\rank W_s\ge d(t+1)+s-t\), which is \eqref{eq:rowthreshold}.
The argument only uses approximation on the chosen open patch.
\end{proof}

\subsection{A measurable weight and its primitives}

The construction starts with a weight for ordinary polynomial
cyclicity in area norm. Zaigler and Castrigiano
\cite[Theorem~(3)]{Zaigler} prove existence of a positive measurable
cyclic weight for finite Borel measures in the plane. We need a
bounded weight depending on the vertical coordinate alone, so that
integration in this coordinate raises regularity.

\begin{lemma}\label{lem:weighty}
There exists a measurable \(0<w(y)\le1\) on the vertical interval of
\(Q\) such that \(w(y)\C[z]\) is dense in \(L^p(Q,\dd A)\)
simultaneously for \(1\le p<\infty\).
\end{lemma}

\begin{proof}
In the vertical interval \(J\) take increasing closed nowhere dense
sets \(E_j\) with \(|J\setminus E_j|\to0\). For instance, delete
open intervals about a countable dense set with radii decreasing in
\(j\) and total length tending to zero. Put \(E_0=\varnothing\).
Each
\(S_j=\{z\in Q:\Im z\in E_j\}\) has empty interior and connected
complement, since a missing horizontal line leads out of the rectangle.
By \eqref{eq:lavrentiev} polynomials are dense on \(S_j\) uniformly
for continuous data and hence also in every finite \(L^p\) norm.

Choose a sequence
\[
       (g_j,p_j)\in(\mathbb Q+\ii\mathbb Q)[x,y]\times\{1,2,\ldots\}
\]
in which every pair occurs infinitely often. We use \(p_j\) as the
integrability exponent. On \(E_j\setminus E_{j-1}\) set \(w=c_j>0\),
starting with \(c_1=1\).
At this stage \(w\) is bounded below on \(S_j\), so choose a
holomorphic polynomial \(P_j\) with
\[
 \norm{wP_j-g_j}_{L^{p_j}(S_j)}<2^{-j}.
\]
Then choose \(0<c_{j+1}\le c_j/2\) so small that
\(c_{j+1}\norm{P_j}_{L^{p_j}(Q)}\le2^{-j}\).
Assign \(w=1\) on the remaining null set. The final error on \(Q\)
is at most \(2^{1-j}+\norm{g_j}_{L^{p_j}(Q\setminus S_j)}\).
Along the subsequence for any fixed pair this tends to zero.
Density of the listed functions and the finite area of \(Q\) give
the assertion for every finite exponent.
\end{proof}

We use the fundamental solution
\begin{equation}\label{eq:El}
        E_l(z)=\frac{\bar z^{\,l-1}}{\pi(l-1)!\,z},\qquad
        \bpartial^l E_l=\delta_0,\qquad l\ge1 .
\end{equation}
The identity follows by the product rule from
\(\bpartial(1/(\pi z))=\delta_0\). We record how support and
integrability enter the argument, including for derivative norms.

\begin{lemma}\label{lem:transform}
Suppose \(\mu\) is a sum of real partial derivatives through order
\(q<l\) of finite complex measures supported on \(Q\). If
\(\mu(y^j P)=0\) for \(0\le j<l\) and all \(P\in\C[z]\), then
\(U=E_l*\mu\) is supported on \(Q\), belongs to \(L^{3/2}(\C)\)
and satisfies \(\bpartial^l U=\mu\).
If \(G\) is a function of \(y\) in \(W^{l,\infty}\) on an open
interval containing the vertical interval, use its \(C^{l-1,1}\)
representative. Then for \(P\in\C[z]\)
\begin{equation}\label{eq:ibp}
      \mu(GP)=(-\ii/2)^l\int_Q U(z)G^{(l)}(y)P(z)\dd A .
\end{equation}
\end{lemma}

\begin{proof}
Derivatives of \(E_l\) of order \(j\le q\) are locally integrable
kernels of size \(O(|z|^{l-2-j})\) near zero. Integration by parts
off a shrinking disk gives no boundary mass at these orders, since
the boundary error at order \(j\ge1\) is \(O(\eps^{l-j})\).
Each kernel is locally in \(L^{3/2}\), even at the worst power
\(-1\). Convolution with a compactly supported finite measure
preserves this local integrability. The derivative identity follows
from \eqref{eq:El}.

For \(z\notin Q\), expand \(E_l(z-\zeta)\) as a sum of powers
\(\bar\zeta^j\), \(j<l\), times functions holomorphic in \(\zeta\)
near \(Q\). Approximate the holomorphic factors by polynomials on
a slightly larger rectangle avoiding \(z\), and use Cauchy's
inequalities to approximate all required derivatives on \(Q\).
Since \(\bar\zeta=\zeta-2\ii\Im\zeta\), the assumed moments give
\(U(z)=0\). Finally use \(\bpartial^l U=\mu\) on \(GP\), with a
cutoff equal to one near \(Q\). This gives \eqref{eq:ibp} first
for smooth \(G\). Taking smooth convolutions of \(G\) locally gives
uniform convergence through order \(q\) and \(L^3\) convergence of
the derivative of order \(l\). The measure representation of \(\mu\)
and \(U\in L^{3/2}\) justify the limit.
\end{proof}

Extend \(w\) by zero to a bounded open interval containing the
vertical interval of \(Q\). For \(r\ge2\) let \(H_r\) be the
\((r-1)\)-fold integral of \(w\) in \(y\), with zero initial values
at the lower end of the vertical interval. Define the real rows
\begin{subequations}
\begin{equation}\label{eq:br}
        b_1=(w),\qquad b_r=(1,y,\ldots,y^{r-2},H_r)\quad(r\ge2).
\end{equation}
For \(r\ge2\) we have \(b_r\in C^{r-2,1}\). The two closures we need are
\begin{equation}\label{eq:brdensity}
  \cl{b_r\C[z]^r}^{\,\norm\cdot_\infty}=C(Q)\quad(r\ge2),
  \qquad
  \cl{b_r\C[z]^r}^{\,L^3}=L^3(Q)\quad(r\ge1).
\end{equation}
\end{subequations}
Indeed, for \(r\ge2\) let \(\mu\) be a finite measure annihilating
the products. Apply \Lem{lem:transform} with \(q=0,\ l=r-1\).
The last entry in \eqref{eq:br} gives \(\int_Q U w P\dd A=0\)
for all \(P\in\C[z]\). By \Lem{lem:weighty} with exponent three,
\(U=0\), and then \(\mu=0\). Hahn--Banach and Riesz representation
give uniform density, hence also density in \(L^3\). For \(r=1\)
the \(L^3\) assertion is \Lem{lem:weighty}.

\subsection{Separating several rows with the same columns}

The \(d\) rows will share the last \(r\) columns. A lacunary series
in each of \(d-1\) distinct sets of frequencies makes it possible
to recover the individual components of an annihilating functional.

\begin{proof}[Sufficiency in \Thm{thm:rows}]
It suffices to take \(m=dh+r\), since further columns can be zero.
Put \(e=h-q\ge1\) and choose \(0<\beta<1\), with \(\beta>\alpha\)
if \(\alpha<1\). Set \(a_1(y)=1\). For \(d>1\) take pairwise
disjoint infinite subsets \(N_2,\ldots,N_d\) of the positive integers
and let
\begin{equation}\label{eq:lacunary}
 a_j(y)=\sum_{n\in N_j}2^{-n(e-1+\beta)}\cos(2^n y),
                  \qquad 2\le j\le d .
\end{equation}
These functions are in \(C^{e-1,\beta}\). After \(e-1\)
differentiations, bound an increment with step \(u\) by a constant
times \(\sum_n2^{-n\beta}\min(2^n|u|,2)\). Splitting at
\(2^n|u|=1\) gives \(O(|u|^\beta)\). Write \(a\) for the resulting
column.

Use as the first \(dh\) columns of \(F\) the vectors
\(y^k\mathbf e_i\), \(0\le k<h,\ 1\le i\le d\). For the remaining
\(r\) columns we integrate the real matrix \(a b_r\) successively
\(h\) times on the larger interval used in \eqref{eq:br}, obtaining
\begin{equation}\label{eq:G}
                          G^{(h)}(y)=a(y)b_r(y).
\end{equation}
When \(r=1\), \(h=s+1\) and \(b_1=(w)\) is only bounded and
measurable. In \eqref{eq:G} the derivative is then weak and the
equality holds almost everywhere. We use the \(C^{s,1}\)
representative of \(G\in W^{h,\infty}\) on this interval, since
\(G^{(s)}\) is an integral of \(a w\).
When \(r\ge2\), \(b_r\) is continuous and \eqref{eq:G} holds
classically. By \eqref{eq:rowcount},
\(s-h=r-2\) and \(e-1+\beta\ge s-h+\alpha\).
Thus \(a b_r\in C^{s-h,\alpha}\) and \(G\in C^{s,\alpha}\).

Let an arbitrary continuous functional on the chosen target space
annihilate \(\cM_F\). Write it as a column \(\mu=(\mu_i)\) of
distributions paired bilinearly with the target. Each \(\mu_i\)
is a sum of derivatives through order \(q\) of finite measures on
\(Q\). Indeed, embed the target using its derivatives in a finite
product of continuous or \(L^p\) spaces and extend by Hahn--Banach.
In the Sobolev case the dual densities, including bounded densities
for \(p=1\), give finite measures on the rectangle. These distributions
determine the functional, since restrictions of smooth functions
are dense in each target space. For that density first compose with
a dilation towards the center of \(Q\) of factor increasing to one.
The functions are then defined on larger rectangles. Convergence
of each derivative follows by uniform continuity or by continuity
of dilation in finite \(L^p\), followed by mollification.

By \Lem{lem:transform} for \(l=h\), the column \(U=E_h*\mu\)
is supported on \(Q\), is in \(L^{3/2}\), and satisfies
\(\bpartial^h U=\mu\). Using \eqref{eq:ibp} for the last
\(r\) columns and \eqref{eq:G} gives
\[
           \int_Q (a^\trans U)b_r P\dd A=0
                    \qquad(P\in\C[z]^r).
\]
By \eqref{eq:brdensity} in \(L^3\), the function \(a^\trans U\in L^{3/2}\)
vanishes almost everywhere.

To separate the components, for each smooth compactly supported
\(\psi\) on the plane and every real \(\nu\) we have
\begin{equation}\label{eq:fourier}
   \left|\int U_i\psi e^{-\ii\nu y}\dd A\right|
                     \le C_\psi(1+|\nu|)^{-e}.
\end{equation}
In fact, apply \(\bpartial^h U_i=\mu_i\) to \(\psi e^{-\ii\nu y}\).
The right side is \(O_\psi((1+|\nu|)^q)\). On the left, the term
with no derivative on \(\psi\) is \((-\nu/2)^h\) times the integral
in \eqref{eq:fourier}. Each other term is a similar integral with
a derivative of \(\psi\), times a polynomial in \(\nu\) of degree
at most \(h-1\). Suppose that for every test the integral is
\(O_\psi(|\nu|^{-\sigma})\) for \(|\nu|\ge1\). This applies also
to each derivative of \(\psi\). Dividing by \((-\nu/2)^h\) gives
the new bound
\[
  O_\psi\big(|\nu|^{q-h}+|\nu|^{-\sigma-1}\big),
  \qquad \sigma\longmapsto\min\{h-q,\sigma+1\}.
\]
Starting at \(\sigma=0\) by integrability, we reach \(e=h-q\)
after \(e\) steps. The initial bound covers \(|\nu|\le1\).

For \(j\ge2\) test \(a^\trans U=0\) against
\(\psi e^{-\ii\nu y}\) with \(\nu=2^n,\ n\in N_j\).
All other signed frequencies in \eqref{eq:lacunary}, and zero,
are at distance at least \(\nu/2\) from \(\nu\). The coefficients
are absolutely summable. Hence \eqref{eq:fourier} gives
\[
     \tfrac12 \nu^{-(e-1+\beta)}\int U_j\psi\dd A
                           =O_\psi(\nu^{-e}).
\]
Since \(\beta<1\), it follows that \(U_j=0\) for \(j\ge2\).
Now \(a_1=1\) gives \(U_1=0\), also when \(d=1\).
Therefore \(\mu=\bpartial^h U=0\), proving density in all the
claimed spaces.
\end{proof}
\section{State dimension, regularity and the number of inputs}\label{sec:state}

We apply \Thm{thm:rows} to \eqref{eq:system} on a compact set
\(X\subset\R^k\) with nonempty interior, \(k\ge2\).
A local eigenvalue branch must be finite-to-one under uniform
controllability. This restricts the parameter dimension. When
\(A\) is continuously differentiable on an open patch, we also
obtain local spectral coordinates by the constant rank theorem.

\subsection{A local eigenvalue and a dimension bound}\label{sub:branch}

In any open patch of \(X^\circ\), take a point with the maximum
number of distinct eigenvalues in the patch. Use disjoint disks and
\eqref{eq:riesz} near this point. Each disk contains exactly one
distinct eigenvalue in a smaller open patch, since any splitting
would increase their total number. A branch and its cluster
projection satisfy
\begin{equation}\label{eq:trace}
                         \lambda=\frac{\tr(AP)}{\tr P}.
\end{equation}
Both have the local regularity of \(A\), by the resolvent formula.
On a still smaller patch the rank of \(A-\lambda I\) is constant,
by taking a maximum rank point. Solving by an invertible minor gives a frame of
left eigenrows with the same regularity, with a constant frame
when the rank is zero. For real matrices
with a real eigenvalue at every parameter one may choose a real
branch. Use a real-centered disk at the maximum point and uniqueness
of the distinct root in it under conjugation.

Here is the dimension fact needed when \(\lambda\) is only continuous.

\begin{lemma}\label{lem:dimension}
A continuous finite-to-one map from a nondegenerate closed \(k\)-cube
to the plane requires \(k\le2\). For \(k=2\) its image has nonempty
planar interior.
\end{lemma}

\begin{proof}
A compact subset of the plane admits finite relatively open covers
of arbitrarily small mesh and multiplicity at most three, by open
vertex stars of fine triangulations. For a compact set of empty
interior one can reduce the multiplicity to two. In each square
of a fine square grid choose a missing interior point and project
radially to the boundary of the square. The projections agree on
edges and move points by at most a square diameter. Pull back fine
open star covers of the resulting finite graph.

These multiplicity bounds transfer to the source of a continuous
finite-to-one map of compact spaces. Indeed, enclose the finite
preimage of each image point in disjoint open sets of small diameter.
The inverse image of a whole neighborhood lies in their union by
compactness. Refine the resulting cover of the image using a fine
cover of the indicated multiplicity. Split the preimage of each
member among the corresponding disjoint sets. The multiplicity has
not increased.

For completeness the unit \(k\)-cube cannot have arbitrarily fine
finite open covers of multiplicity at most \(k\). Choose one point
in each member and form their convex combination \(g(x)\) with a
subordinate partition of unity. Then \(g\) is uniformly close to
the identity and its image lies in a finite union of simplices of
dimension at most \(k-1\). If the distance to the identity is less
than \(1/4\), then for any \(y\in[1/4,3/4]^k\) the map
\(x\mapsto x+y-g(x)\) maps the cube into itself. Brouwer's fixed
point theorem gives \(g(x)=y\), a contradiction.
\end{proof}

Under uniform ensemble controllability every such branch on a small
closed cube is finite-to-one by \Prop{prop:rank}. Therefore \(k=2\)
and a real branch is impossible. This requires even \(n\) over
\(\R\). If \(m=1\), all of \(Y\) would be saturated,
contrary to \Prop{prop:necessary} and
\Lem{lem:dimension}.

Still assuming uniform controllability, suppose \(A\) is \(C^1\)
on a nonempty open subset of \(X^\circ\). Choose a branch there
as in \eqref{eq:trace} and take a point where the real derivative
of \(\lambda\) on its patch has maximal rank. The rank is constant
near that point. Rank less than two would give positive-dimensional
fibres by the constant rank theorem. Hence on a smaller patch
\(z=\lambda(x)\) is a \(C^1\) diffeomorphism
onto a planar open set. For \(A\) of class \(C^{s,\alpha}\) with
\(s\ge1\) the inverse is in that class locally, by the inverse
derivative formula and differentiation.

If \(V(x)\) is a full row rank frame of left eigenvectors, projected
polynomial profiles in this coordinate have the form
\begin{equation}\label{eq:effective}
        F(z)p(z),\qquad F(z)=V(\lambda^{-1}(z))B(\lambda^{-1}(z)).
\end{equation}
All continuous targets on a small closed spectral rectangle can
be prescribed after projection. Use \(V^*(VV^*)^{-1}\) to lift the
target, followed by continuous extension to \(X\). By
\Prop{prop:krylov} we may work over \(\C\) also for real data.
More generally, suppose finitely many disjoint compact parameter
patches map homeomorphically to the same rectangle \(Q\) by their
respective branches. With continuous full row rank frames on each
patch we can lift independent targets on all patches at once.
Stack the matrices in \eqref{eq:effective} into \(d\) rows. If this
matrix belongs to \(C^{s,\alpha}(Q,\C^{d\times m})\), uniform
controllability requires \eqref{eq:rowthreshold} with \(q=0\),
by \Thm{thm:rows}.

For the repeated complex drift \(zI_d\) on \(Q\) the bound is
attained by taking the matrix from \Thm{thm:rows} as input.
For its real form on a rectangle in the open upper half-plane,
identify the state with \(\C^d\) over \(\R\) and use the same
real-valued input. A complex polynomial column on \(Q\) can be
approximated by real polynomial columns. Indeed, prescribe its
reflection on \(\{\bar z:z\in Q\}\), apply Runge approximation
on the two disjoint rectangles and average with the reflection.
Thus this model also attains the bound. The lifting argument gives
only necessity for a prescribed arrangement of branches.

\subsection{Realizations with free and prescribed constant inputs}

We now prove the state threshold. The same polynomial column must
work on all the spectral rectangles. This is why the construction
separates their closures and also separates their reflections.

\begin{proof}[Proof of \Thm{thm:state}]
\Case{Necessity}
\Sec{sub:branch} gives \(k=2\), the parity condition and \(m\ge2\).
This proves necessity when \(s=0\).
For \(s\ge1\) use just one nonzero left row in
\eqref{eq:effective}. The case \(d=1,\ q=0\) of
\Thm{thm:rows} gives \(m\ge s+2\). This is local, so a pair with
\(m\ge2\) cannot be simultaneously \(C^{m-1}\) on any nonempty
open subset of \(X^\circ\). If \(B_0\) is constant, take a basis
of its column space. Constant linear combinations of the controls
give exactly the same endpoints, so the bound applies to its rank.
Rank zero is impossible.

\Case{Sufficiency with freely chosen columns}
Put \(l=s+2\) and use the row \(b_l\) of \eqref{eq:br}.
Translate a rectangle containing \(X\) into the open upper
half-plane, then take horizontal translates \(Q_j\) with pairwise
disjoint closures, all in the open left half-plane. Write \(z_j\)
for the translated coordinates and \(y\) for their common imaginary
part. Use \(n\) rectangles for a complex system and \(n/2\) for
a real one. In the complex case the drift is diagonal with entries
\(z_j\) and every row of the input matrix is \(b_l(y)\). In the
real case use the blocks
\begin{equation}\label{eq:realform}
 J(z)=\begin{pmatrix}\Re z&-\Im z\\ \Im z&\Re z\end{pmatrix},
 \qquad A_j=J(z_j),\qquad B_j^{\rm block}=\binom{b_l(y)}{0}.
\end{equation}
Identify each real block with one complex coordinate. A continuous
target extends to its rectangle. By \eqref{eq:brdensity} on each rectangle
separately, a complex polynomial column gives any prescribed
accuracy there. The same weight works on the translates since a
translation parallel to the real axis preserves the polynomial
class and \(y\).

Approximate these separate polynomial columns by one polynomial
column on the union of the rectangles. In the real case prescribe
also the reflected polynomials on the reflected rectangles. The
finite disjoint union has connected complement, so Runge approximation
applies to these functions holomorphic on disjoint neighborhoods.
In the real case replace the resulting polynomial \(p\) by
\((p+p^\#)/2\), which has real coefficients and retains the accuracy.
The same real polynomials now act in every block through
\eqref{eq:realform}. By \Prop{prop:krylov} the system is controllable.
The matrices have the stated spectral properties and the input has
rank one, since the first component of \(b_l\) is one. Append zero
columns if needed.

\Case{Sufficiency with prescribed constant input}
Select \(l\) independent columns of \(B_0\) and ignore all others.
By a constant state change they can be any prescribed full column
rank matrix \(V\in\F^{n\times l}\). Choose \(V\) with each complex
block row \(v_j\) nonzero, for example a real Vandermonde matrix
on \(n\) distinct nodes. In the real case pair adjacent rows as real
and imaginary parts. Choose invertible complex \(l\times l\)
matrices \(R_j\) with first row \(v_j\) and remaining rows arbitrarily
small. In the previous construction replace the complex input row
in each block by \(b_l R_j\), taking real and imaginary parts for
a real system. Call the resulting matrices \(A_*,B_*\).
Each block has the same polynomial span over \(\C\), and the
separated approximation and reflection argument remains valid.
Moreover \(B_*\) is arbitrarily close to \(V\).

Take a constant left inverse \(L_0 V=I_l\). Then
\[
    S=I_n+(B_*-V)L_0,\qquad SV=B_*,\qquad A'=S^{-1}A_* S .
\]
For a sufficiently close approximation \(S\) is invertible on a
neighborhood of \(X\) and \(A'\) is \(C^{s,\alpha}\).
Multiplication by \(S\) is a bounded isomorphism of continuous
state spaces intertwining \((A',V)\) and \((A_*,B_*)\) with the
same control. Undo the constant state change and restore all
unused columns of \(B_0\).
\end{proof}

\subsection{Where finite \texorpdfstring{\(L^p\)}{Lp} approximation differs}

For a real or complex pair on \(X\), take the closure of the endpoints
in \(L^p(X,\F^n)\) with restricted Lebesgue measure. The proof of
\Prop{prop:krylov} works in this norm since the measure is finite.
A uniform obstruction proved by evaluation at individual parameters
need not survive. The change occurs exactly at the Lipschitz
endpoint for the following existence question.

\begin{theorem}\label{thm:lp}
Let \(X\subset\R^k\) be compact with interior, \(k\ge2\), and
\(1\le p<\infty\). When both coefficients may be chosen, the conditions
for \(L^p\) density at every prescribed positive time are as follows.
\begin{enumerate}
 \item In \(C^{0,\alpha}\), \(0\le\alpha<1\), all \(n,m\ge1\)
 are possible in every such dimension. A single pair can work for
 every \(\alpha<1\).
 \item In \(C^{s,\alpha}\) with \(s\ge1\), or with \(s=0,\alpha=1\),
 the exact conditions are \eqref{eq:threshold}.
\end{enumerate}
In each case the pair can work for all finite \(p\) simultaneously.
\end{theorem}

In \Thm{thm:lp}\textup{(2)} we will obtain finite support of conditional
measures in place of finite fibres. To deduce the dimension restriction
we must allow a Lipschitz map to have variable rank on every open patch.
For a map \(f\) on an open box
\(U\) write \(\nu=f_*(\dd x|_U)\) for the image measure.
By conditional Lebesgue probabilities over \(f\) we mean a
measurable family \((\nu_z)\) of probabilities on the closed box,
supported on \(f^{-1}(z)\) for \(\nu\)-almost every \(z\), with
\(\dd x|_U=\int\nu_z\dd\nu(z)\).

\begin{lemma}\label{lem:lipschitzrank}
Let \(U\subset\R^k\) be an open box with compact closure, and let
\(f:\cl U\to\R^b\) be Lipschitz. Suppose that conditional Lebesgue
probabilities over \(f\) are supported on finitely many points for
almost every value with respect to the image measure. Then \(Df\)
has rank \(k\) on a set of positive measure in \(U\).
\end{lemma}

\begin{proof}
We use the almost everywhere derivative of a Lipschitz map, which
agrees with the weak derivative by Rademacher's theorem and
integration along lines. Assume the essential maximum rank is
\(r<k\). If \(r=0\), mollification on interior boxes shows that \(f\)
is constant. The conditional probability at its only value is then
normalized Lebesgue measure on \(U\), contradicting finite support.
For \(r>0\), select \(r\) components of \(f\) and \(k-1-r\) coordinate
functions such that the exterior product
\(\omega\) of their differentials is nonzero on a set of positive
measure. This is possible by taking a nonzero minor on such a set
and adjoining differentials of unused coordinates. Define the
bounded vector field \(V\) by
\(\iota_V(\dd x_1\wedge\cdots\wedge\dd x_k)=\omega\).
For each smooth scalar \(c\) on \(\R^b\) we have, in distributions,
\begin{equation}\label{eq:divfree}
                         \operatorname{div}(c(f)V)=0 .
\end{equation}
Indeed, for smooth maps the exterior derivative of \(c(f)\omega\)
is \(\dd(c(f))\wedge\omega\). Mollify \(f\) on compact subboxes
to pass the identity to Lipschitz \(f\). The gradients are uniformly
bounded and converge locally in every finite \(L^p\), so all products
converge in \(L^1\). The last wedge vanishes almost everywhere
by the rank bound.

To construct the conditional probabilities, let \(g\) range over
the countable unital algebra generated over \(\mathbb Q\) by the
coordinates and the components of \(f\) on \(\cl U\). Put
\[
           D_g=\frac{\dd f_*(g\dd x|_U)}{\dd\nu}.
\]
Off one \(\nu\)-null set, \(g\mapsto D_g(z)\) is positive and
\(\mathbb Q\)-linear, with \(D_1(z)=1\) and
\(|D_g(z)|\le\norm g_\infty\). The algebra is uniformly dense in
\(C(\cl U,\R)\). By continuous extension and Riesz representation
there is a probability \(\nu_z\) with \(D_g(z)=\int g\dd\nu_z\)
on the algebra. Testing the components of \(f\) and their squares
gives \(\int|f-z|^2\dd\nu_z=0\) almost everywhere.
For each Borel set \(L\subset\R^b\) the identity
\[
 \int_{U\cap f^{-1}(L)}g(x)\dd x
        =\int_L\left(\int_{\cl U}g(x)\dd\nu_z(x)\right)\dd\nu(z)
\]
and measurability of the inner integral extend first to continuous
\(g\) by uniform approximation, then to bounded Borel \(g\) by the
monotone class theorem. We use a bounded Borel representative of
\(V\), extended by zero on the boundary.

For \(\psi\in C^\infty_c(U)\), \eqref{eq:divfree} says that
\(f_*((V\cdot\nabla\psi)\dd x|_U)=0\), by testing with \(c\).
Consequently \(\int V\cdot\nabla\psi\dd\nu_z=0\) almost everywhere.
Use a countable \(C^1\)-dense family on a compact exhaustion to obtain
this for all such \(\psi\) on a common full measure set. The
conditional measures give zero mass to the boundary almost
everywhere. At finitely many interior atoms the gradients of
\(\psi\) can be prescribed independently by disjoint cutoffs of
affine functions. Thus \(V=0\) at the atoms almost everywhere
over \(z\). Integration gives \(V=0\) almost everywhere on \(U\),
contrary to the choice of \(\omega\).
\end{proof}

For \Thm{thm:lp}\textup{(1)} we construct a real function injective
on one set of full measure. Izzo \cite[Theorem~1.2]{Izzo} proved
existence of such a bounded continuous function
for a regular \(\sigma\)-finite Borel measure on a metric space.
In the present Euclidean setting we need simultaneous H\"older
estimates up to every exponent below one.

\begin{proof}[Proof of \Thm{thm:lp}]
\Case{(1)}
Place \(X\) in the interior of a closed cube \(Q_0\).
Let \(\beta_j\uparrow1\) with \(0<\beta_j<1\). In the topology
of the countably many \(C^{0,\beta_j}(Q_0)\) norms take the closure
of smooth real functions inside the intersection of these spaces.
This is a complete metrizable space, by completeness in each norm
and uniqueness of the uniform limit.

For \(\delta,\eta>0\), require finitely many closed boxes of diameter
less than \(\delta\) whose union misses less than \(\eta\) of the
volume of \(Q_0\), with pairwise disjoint images under a function
\(a\). This condition is open by compactness. To see density start
with a smooth function and partition the cube into equal small
cubes of side \(h_0\). Trim a relative width \(\tau\) at each face,
with \(\tau>0\) so small that the lost volume is less than \(\eta\).
On each retained box use a constant within \(h_0\) of the central
value, distinct for each box. Smoothly cut back to the original
function before the small cube boundary, with cutoff gradient
\(O(1/(\tau h_0))\). The change is \(O(h_0)\) uniformly and has
Lipschitz bound \(O(1/\tau)\). Its \(C^{0,\beta}\) norm for fixed
\(\beta<1\) is \(O_\tau(h_0^{1-\beta})\), by taking the smaller of
the uniform and Lipschitz increment bounds. This suffices for
every basic neighborhood.

By Baire impose these conditions for \(\delta=\eta=2^{-j}\).
Almost every point belongs to the selected union for all large
\(j\), since the lost volumes are summable. Any two distinct such
points eventually lie in different boxes, hence have different
images. This full measure set is a countable union of compact sets,
and the inverse is Borel there, by compactness on each piece.
Restriction to \(X\) preserves the assertion for restricted Lebesgue
measure. Thus arbitrary \(L^p\) functions on \(X\) can be approximated
by polynomials in \(a\), by passing to the image measure, approximating
by continuous functions and applying Weierstrass approximation on a
real interval. For \(n\) states use a diagonal drift with \(n\)
real translates of \(a\) on disjoint real intervals and one input
column of ones. The same polynomial approximates on all the intervals
by continuous extension to their convex hull. The construction works
over both fields.

\Case{(2)}
Uniform density implies finite \(L^p\) density on \(X\), so
\Thm{thm:state} gives sufficiency. For necessity take the branch
\(f=\lambda\) in \eqref{eq:trace} and one row \(V\) of the frame
of left eigenvectors constructed just after \eqref{eq:trace}.
On a smaller closed box, \(V\) has the bounded right inverse
\(V^*(VV^*)^{-1}\) used for \eqref{eq:effective}. With this inverse we lift scalar \(L^p\) targets
to state targets on the box and extend them by zero to \(X\).
Thus the profiles \(b(x)P(f(x))\), with \(b=VB\), must be dense
in scalar \(L^p\) on the box. We use complex targets, complexifying
the state space for real data.

Disintegrate Lebesgue measure on this box over \(f\) as in
\Lem{lem:lipschitzrank}. For a countable uniformly dense family
of continuous scalar targets, choose for each target approximations
with summable \(p\)-th powers of the errors. On almost every
conditional measure they converge in \(L^p\) for all the chosen
targets. On that fibre all the approximants belong to the span of
the \(m\) entries of \(b\). This finite-dimensional space is closed
and contains a dense family, so the conditional \(L^p\) space has
dimension at most \(m\). Its measure must be supported on at most
\(m\) points, since otherwise there are \(m+1\) disjoint sets of
positive measure. By \Lem{lem:lipschitzrank}, applied to a complex
branch as a map to \(\R^2\) or to a real branch as a map to
\(\R\), we must have \(k=2\) and no real branch on an open patch.
In particular \(n\) is even in the real case.

For \(s\ge1\) the derivative of \(f\) is invertible somewhere,
so \eqref{eq:effective} applies on a small rectangle with the
Jacobian and its inverse bounded. Necessity in \Thm{thm:rows} for
\(d=1,\ q=0\) gives \(m\ge s+2\).
For \(s=0,\alpha=1\) it remains to exclude \(m=1\).
By continuity and density we can restrict to a smaller box on
which \(|b|\) has a positive lower bound. The projected profiles
are dense on this box too, by extension of targets by zero. Thus
the conditional probabilities for the restricted map again have
finite support almost everywhere. By \Lem{lem:lipschitzrank} there
is an interior differentiability point with invertible derivative.
The image of a small neighborhood contains a disk \(D_0\).
Indeed, after translation and an invertible linear change, the map
differs from the identity by \(o(R)\) on a ball of radius \(R\)
about zero. The fixed point argument of \Lem{lem:dimension} applies
on that ball. A Lipschitz map in the plane satisfies
\[
 |E_0|\le C\,\Lip(f)^2 |f^{-1}(E_0)|
                   \qquad(E_0\subset D_0\ \text{Borel}),
\]
with preimages restricted to the box. Cover the preimage by squares
of total area arbitrarily close to its measure and use the image
diameter bound on each square. Approximation of \(b\bar f\) by
\(bP(f)\) would now imply \(P\to\bar z\) in \(L^p(D_0)\).
This is impossible because \(\bpartial\bar z=1\) while polynomial
limits in distributions have zero \(\bpartial\).
\end{proof}
\section{Fixed inputs at a family of eigenvalue collisions}\label{sec:interval}

So far we have been free to choose at least one coefficient. Even
when \Thm{thm:state} prescribes \(B_0\), we can choose the drift.
We now test a specified pair \((A,B)\). On \([0,1]\) we give
pointwise diagonalizable drifts with real spectrum for which every
finite sample is controllable. A local series decides uniform
ensemble controllability and shows how it can change on removing
an upper triangular coupling with \(B\) fixed.

Suppose \(Y\subset\R\), every root is semisimple and the
projections are bounded. Then the joint rank condition suffices
for a given \(B\). Indeed, \Lem{lem:module} uses only degree zero in this
case, and ordinary polynomials are dense on \(Y\). The example
below isolates the effect of losing the projection bound.

\subsection{An upper triangular family with real spectrum}

Let \(C\) be the middle-thirds Cantor set, and let \(K\subset[0,1]\)
be compact, perfect and nowhere dense, containing both endpoints.
Fix an increasing homeomorphism \(x\mapsto t(x)\) from \(C\) to \(K\).
One construction recursively removes a longest complementary gap
inside each remaining interval on the spectral side and matches
the two children with those in the ternary construction. Along
every nested branch the diameters tend to zero. Otherwise the limit
interval would contain a gap of positive length, and every removed
gap along that branch would have at least that length. This also
identifies the gaps on the two sides by their endpoints.

Write \(g=(l_g,r_g)\) for a gap of \(K\), \(\delta_g=r_g-l_g\),
and \(u\in(0,1)\) for the increasing affine coordinate on the
corresponding parameter gap. Choose numbers
\begin{equation}\label{eq:gapdata}
          k_g>0,\qquad \epsilon_g>0,\qquad \lambda_g\ge0
\end{equation}
all tending to zero as \(\delta_g\to0\).
We use the same smooth functions \(f,h\) on every gap.
Let \(w(u)=\exp(-1/u-1/(1-u))\) on \((0,1)\), extended by zero
at both endpoints, and let \(S(u)=\int_0^u w/\int_0^1 w\).
Prescribe the values
\begin{equation}\label{eq:folds}
\begin{array}{c|ccccccc}
 6u&0&1&2&3&4&5&6\\ \hline
 f&0&1/2&1&3/4&1&3/4&1\\
 h&0&1/4&0&1/4&0&1/2&1 .
\end{array}
\end{equation}
On \(j\le 6u\le j+1\) interpolate both rows using \(S(6u-j)\)
as the interpolation fraction. All derivatives of positive order
vanish at the nodes. On the open interval \(f>h\), and the only
interior points at which either \(f=1\) or \(h=0\) are
\(u_1=1/3,\ u_2=2/3\). At each, both equalities hold.
In the strictly increasing coordinate \(s=j+S(6u-j)\) the
interpolants are piecewise affine (Figure~\ref{fig:gaps}).

\begin{figure}[tbp]
 \centering
\begin{tikzpicture}[x=1.85cm,y=4.15cm,font=\small]
  \foreach \x in {1,2,3,4,5,6} {
    \draw[black!15] (\x,0) -- (\x,1);
  }
  \foreach \y in {0.25,0.5,0.75,1} {
    \draw[black!15] (0,\y) -- (6,\y);
  }
  \draw[->] (-0.08,0) -- (6.36,0) node[right] {\(s\)};
  \draw[->] (0,-0.03) -- (0,1.12);
  \foreach \x in {0,1,2,3,4,5,6} {
    \draw (\x,0) -- ++(0,-0.022) node[below] {\(\x\)};
  }
  \foreach \y/\txt in {0.25/{1/4},0.5/{1/2},0.75/{3/4},1/{1}} {
    \draw (0,\y) -- ++(-0.04,0) node[left] {\(\txt\)};
  }
  \draw[black!70,densely dotted,line width=0.75pt]
     (-0.04,0.875) node[left,black] {\(7/8\)} -- (6.15,0.875);
  \draw[curveblue,line width=1.05pt,line join=round]
     (0,0)--(1,0.5)--(2,1)--(3,0.75)--(4,1)--(5,0.75)--(6,1);
  \draw[curveorange,line width=1.10pt,dashed,line join=round]
     (0,0)--(1,0.25)--(2,0)--(3,0.25)--(4,0)--(5,0.5)--(6,1);
  \node[curveblue,anchor=east] at (1.18,0.65) {\(f\)};
  \node[curveorange,anchor=south] at (3,0.27) {\(h\)};
  \foreach \x in {1.75,2.5,3.5,4.5,5.5} {
    \fill[curveblue] (\x,0.875) circle[radius=2.35pt];
  }
  \fill[curveorange] (5.75,0.875) ++(-2.85pt,-2.85pt) rectangle ++(5.7pt,5.7pt);
\end{tikzpicture}
 \caption{In the coordinate \(s\) defined after \eqref{eq:folds}, level
 \(7/8\) has five preimages for \(f\) (dots) and one for \(h\)
 (square).}\label{fig:gaps}
\end{figure}

Let \(e_1,e_2\) be the first two standard rows of \(\R^6\) and put
\[
 v(u)=w(u)(1,u,u^2,u^3),\qquad V(u)=(0,0,v(u)).
\]
On \(C\) set \(A(x)=t(x)I_2\) and take the rows of \(B(x)\) to be
\(e_1,e_2\). On a parameter gap set
\begin{equation}\label{eq:triangular}
 \begin{aligned}
 a&=l_g+\delta_g f(u), & b&=l_g+\delta_g h(u),\\
 A&=\begin{pmatrix}a&k_g(f(u)-h(u))\\0&b\end{pmatrix},
 & B&=\begin{pmatrix} e_1+\lambda_g V(u)\\ e_2+\epsilon_g V(u)\end{pmatrix}.
 \end{aligned}
\end{equation}
The endpoint values agree and the coefficients are continuous by
\eqref{eq:gapdata} and continuity of \(t\) on \(C\).
We have \(BB^\trans\ge I_2\), and every matrix \(A(x)\) is
diagonalizable over \(\R\). The two projections in each gap have
norm \(\sqrt{1+(k_g/\delta_g)^2}\), by writing the upper right
entry as \((k_g/\delta_g)(a-b)\).

For this family the joint rank condition is independent of the relative
rates in \eqref{eq:gapdata}.

\begin{lemma}\label{lem:gaprank}
For \eqref{eq:triangular}, \(Y=[0,1]\), \(D=m=6\), and every
finite sample is controllable.
\end{lemma}

\begin{proof}
Any five distinct \(u\in(0,1)\) give linearly independent rows
\((1,v(u))\). Otherwise \(c+wP\), with \(P\) of degree at most
three, vanishes at those points for some nonzero pair \((c,P)\).
Then \(c\ne0\), so \(1/w\) agrees with a cubic at five points.
But
\[
              1/w(u)=\exp\big(4/(1-(2u-1)^2)\big)
\]
has strictly positive fourth derivative. Its series in \(2u-1\)
has only even powers, with nonnegative coefficients and a positive
fourth coefficient. Rolle's theorem gives a contradiction.
The same independence for fewer points follows by adding points.

At \(a\) and \(b\) respectively, left eigenrows
\((\delta_g/k_g,1)\) and \((0,1)\) give the input rows
\begin{equation}\label{eq:inputrows}
 e_2+\tfrac{\delta_g}{k_g}e_1+
    \big(\epsilon_g+\tfrac{\delta_g}{k_g}\lambda_g\big)V(u),
            \qquad e_2+\epsilon_g V(u).
\end{equation}
In normalized spectral coordinates inside a gap, a level in
\([3/4,1)\) has at most five preimages for \(f\) and exactly one
for \(h\). In \((0,1/4]\) the roles are reversed. Between these
ranges each has exactly one. The rows in the larger group are
independent by the preceding argument. The other row is independent
of the group by its first two entries. Levels in \((3/4,1)\)
attain six rows. For a point of \(K\) there are the two rows on
\(C\), and only at gap endpoints are there additional rows.
There one adds the two corresponding rows from \(u_1,u_2\).
The vectors \(v(u_1),v(u_2)\) are independent and their coefficients
in \eqref{eq:inputrows} are positive. Perfectness precludes a point
common to two different gap closures. The claim follows from
\Prop{prop:rank}.
\end{proof}

\subsection{A necessary and sufficient series condition}

The projection norms do not by themselves determine the answer.
The relevant series depends also on the amplitude of the last four
entries of the second input row. Define
\[
           c_g=\frac{\delta_g}{k_g\epsilon_g},\qquad
           \rho_g=\lambda_g c_g .
\]
We use \(|\cdot|\) for one-dimensional Lebesgue measure in the
following criterion.

\begin{theorem}\label{thm:gaps}
The pair \eqref{eq:triangular} fails to be uniformly ensemble
controllable if and only if there is an open interval \(I\subset\R\)
such that
\begin{equation}\label{eq:gapseries}
 I\cap K\ne\varnothing,\qquad |I\cap K|=0,\qquad
                       \sum_{\cl g\subset I}c_g<\infty .
\end{equation}
\end{theorem}

\begin{proof}
We localize any annihilating measure, derive a distributional identity
for the remaining atoms, and then construct such atoms from
\eqref{eq:gapseries}.

\Case{Step 1. Localization in a spectral gap}
If density fails, take a nonzero pair of finite real measures
\((\mu_1,\mu_2)\) on the parameter interval annihilating
\eqref{eq:krylov}. We can use arbitrary \(C^1([0,1])\) scalar
functions in place of polynomials. Indeed, on a gap
\[
 p(A)=
 \begin{pmatrix}
  p(a)&(k_g/\delta_g)(p(a)-p(b))\\0&p(b)
 \end{pmatrix},
\]
and the upper right entry has modulus at most
\(k_g\norm{p'}_\infty\). The \(k_g\) are bounded, and uniform
approximation of the derivative followed by integration gives
polynomial approximation in \(C^1\).

Fix one gap \(g\) and test with functions compactly supported in
\(g\) in the spectral variable. Only its corresponding parameter gap
contributes. On it, put \(\kappa=k_g/\delta_g\).
Decomposition of the row of measures in the left eigenrows gives
\[
 (\mu_1,\mu_2)=\mu_1(1,\kappa)+(\mu_2-\kappa\mu_1)(0,1).
\]
With the measures restricted to this parameter gap, the tests give
the row measure identity
\[
 a_*\big(((1,\kappa)B)\,\mu_1\big)
   + b_*\big(((0,1)B)\,(\mu_2-\kappa\mu_1)\big)=0
                         \quad\text{on } g .
\]
Split each map into finitely many injective monotone pieces, assigning
common endpoints to just one piece for each map. On \(g\) take the
scalar pushforwards of \(\mu_1\) by the pieces of \(a\) and of
\(\mu_2-\kappa\mu_1\) by the pieces of \(b\). Let \(\omega\) be
the sum of their total variations. At \(\omega\)-almost every level
the Radon--Nikodym derivatives of these scalar measures with respect
to \(\omega\) multiply the corresponding rows evaluated at the
inverse images. Their sum is zero. These rows agree with
\eqref{eq:inputrows} up to nonzero factors, so by \Lem{lem:gaprank}
each derivative vanishes. Inverting on each piece shows that
\(\mu_1\) vanishes where \(a\in g\) and
\(\mu_2-\kappa\mu_1\) where \(b\in g\). Thus both measures vanish
on the parameter gap with \(u_1,u_2\) removed. They are supported on
\(C\) and these two points in each gap, where both roots are
endpoints.

\Case{Step 2. The remaining atoms imply \eqref{eq:gapseries}}
Write \(\alpha_{gi},\beta_{gi}\) for the two coordinate masses
at \(u_i\) in gap \(g\), and \(v_i=v(u_i)\). The masses are absolutely
summable. For the polynomial column \((p,q,P^\trans)^\trans\), with
\(P\) a four-component column, the state values at these points are,
suppressing gap subscripts,
\begin{equation}\label{eq:gapvalues}
 \begin{aligned}
  T_i&=p(r)+\lambda v_iP(r)
     +\frac{k}{\delta}\{q(r)-q(l)+\epsilon v_i(P(r)-P(l))\},\\
  D_i&=q(l)+\epsilon v_iP(l).
 \end{aligned}
\end{equation}
Use the last four entries of the column as tests. Define the row
function \(H\) to be zero on \(K\) and off \([0,1]\), and to equal
\(H_g=c_g^{-1}\sum_i\alpha_{gi}v_i\) on \(g\).
Then \(H\in L^1(\R)\), since
\(\delta_g|H_g|\le k_g\epsilon_g\sum_i|\alpha_{gi}||v_i|\).
By Step~1, \eqref{eq:gapvalues} holds as a test identity for
\(C^1\) data. Taking \(p=q=0\) and \(P\in C_c^\infty(\R,\R^4)\)
gives the distributional identity on the whole line
\begin{equation}\label{eq:gapderivative}
  H'=\sum_g\left(\rho_g H_g\,\delta_{r_g}
       +\epsilon_g\sum_i\beta_{gi}v_i\,\delta_{l_g}\right).
\end{equation}
Here \(\delta_t\) denotes a point mass. Indeed the difference terms
are \(\int H P'\), and the remaining terms equal the right side
of \eqref{eq:gapderivative} applied to \(P\). The two sum to zero.
The series of measures converges absolutely because
\(\rho_g H_g=\lambda_g\sum_i\alpha_{gi}v_i\).

Thus \(H\) has a representative of bounded variation. If \(H=0\)
almost everywhere, independence of \(v_1,v_2\) first gives
\(\alpha_{gi}=0\) for all \(g,i\), then \eqref{eq:gapderivative}
gives \(\beta_{gi}=0\). The remaining measures on \(C\) vanish
by testing \(p,q\) independently, since \(t:C\to K\) is a
homeomorphism and polynomials are dense on \(K\). This contradicts
the choice of the measures.

Take a gap with \(H_g\ne0\). The left and right traces of \(H\)
at \(r_g\) are \(H_g\) and \((1+\rho_g)H_g\), respectively, by
\eqref{eq:gapderivative}. They are nonzero since \(\rho_g\ge0\).
Hence \(|H|\) is bounded below by a positive constant almost
everywhere on some open interval \(I\) containing \(r_g\). This
implies \(|I\cap K|=0\), and for \(\cl g\subset I\) we have
\(c_g\le C_0\sum_i|\alpha_{gi}|\) with a common constant. We obtain
\eqref{eq:gapseries}.

\Case{Step 3. Construction of a nonzero annihilator}
Assume \eqref{eq:gapseries}. Every open interval meeting \(K\)
contains infinitely many gaps with their closures. Indeed,
perfectness gives a strictly monotone sequence of points of \(K\)
in the interval. Between successive points, nowhere density gives
a gap whose closure lies in the corresponding closed segment.
Choose two such gaps with left endpoints \(L_0<R_0\) in \(I\), and put
\(\cJ=\{g:L_0\le l_g<R_0\}\).
For \(g\in\cJ\) we have \(r_g<R_0\). The gaps in \(\cJ\)
cover \([L_0,R_0]\) up to a null set, and
\(\sum_{g\in\cJ}\rho_g<\infty\).
Define
\[
 \Gamma(t)=\prod_{\substack{g\in\cJ\\ r_g\le t}}(1+\rho_g),\qquad
 H(t)=\ind_{[L_0,R_0)}(t)\Gamma(t)(v_1-v_2).
\]
Let \(\Gamma_g\) be the value of \(\Gamma(t)\) inside \(g\in\cJ\)
and put \(\Gamma_*=\prod_{g\in\cJ}(1+\rho_g)<\infty\).
The running product satisfies
\[
            \Gamma'=\sum_{g\in\cJ}\rho_g\Gamma_g\,\delta_{r_g}
            \quad\text{in distributions}.
\]
Indeed, finite subproducts converge uniformly to \(\Gamma(t)\)
as the finite sets exhaust \(\cJ\). Their jumps at \(r_g\) are
bounded by \(\Gamma_*\rho_g\) and tend to \(\Gamma_g\rho_g\).
Dominated convergence gives convergence of the derivative measures
in variation.

Write \(g_L,g_R\) for the gaps starting at \(L_0,R_0\), respectively.
Thus \(g_L\in\cJ\) and \(g_R\notin\cJ\). Choose the coordinate
masses from Step~2 by
\[
 \begin{aligned}
  (\alpha_{g1},\alpha_{g2})&=c_g\Gamma_g(1,-1) &&(g\in\cJ),\\
  (\beta_{g1},\beta_{g2})&=\epsilon_{g_L}^{-1}(1,-1) &&(g=g_L),\\
  (\beta_{g1},\beta_{g2})&=-\Gamma_*\epsilon_{g_R}^{-1}(1,-1) &&(g=g_R).
 \end{aligned}
\]
Set all remaining masses to zero. The masses are absolutely summable
and give the prescribed \(H\) almost everywhere. The jumps at
\(L_0,R_0\) give precisely the two terms involving the \(\beta_{gi}\)
in \eqref{eq:gapderivative}. The
\(p,q\) terms in \eqref{eq:gapvalues} cancel by subtraction of the
two point values in each gap. All \(P\) terms cancel by
\eqref{eq:gapderivative}. We have a nonzero continuous linear
functional annihilating all polynomial profiles, hence also the
reachable closure by \Prop{prop:krylov}.
\end{proof}

\subsection{Smooth coefficients and the effect of the coupling}

The rates in \eqref{eq:gapseries} can be varied while keeping
the drift fixed and both coefficients smooth. At stage \(j\ge1\)
in the construction of \(K\), retain the two end intervals of
length \(R_j=2^{-j^2-4j}\) in each parent of length \(R_{j-1}\),
with \(R_0=1\) in this construction. Match the ternary intervals
to these children. Each of the \(2^{j-1}\) new gaps has length
\(\delta_j=R_{j-1}-2R_j\), and \(|K|=0\). Use
\begin{equation}\label{eq:smoothchoice}
       k_g=\delta_g^\gamma,\qquad
       \epsilon_g=\delta_g^\beta,\qquad
       \lambda_g=\epsilon_g\ \text{or}\ \lambda_g=0,
                   \qquad \beta,\gamma>0 .
\end{equation}

\begin{corollary}\label{cor:smooth}
The coefficients \eqref{eq:triangular} with \eqref{eq:smoothchoice}
are \(C^\infty\) on a neighborhood of \([0,1]\) after constant
extension at the endpoints. Uniform ensemble controllability holds
exactly when \(\beta+\gamma\ge1\).
If the upper right entry of \(A\) is replaced by zero with \(B\)
unchanged, the resulting pair is controllable for
\(\lambda_g=\epsilon_g\) on all gaps and fails a finite rank test
for \(\lambda_g=0\) on all gaps.
\end{corollary}

\begin{proof}
At two points of \(C\) first separated at level \(j\), the parameter
distance is at least \(3^{-j}\) and the variation of \(t\) is at most
\(R_{j-1}\). Hence its increment is smaller than every fixed positive
power of the parameter distance as that distance tends to zero.
On each parameter gap at level \(j\), derivatives of positive order
\(a\) of the coefficients are bounded by
\[
        C_a\,3^{ja}(\delta_j+\delta_j^\gamma+\delta_j^\beta).
\]
These bounds tend to zero at every order. All positive derivatives
vanish at each gap endpoint from the gap side. For a difference
quotient based at a point of \(C\) and ending in a gap, split the
increment at the nearer intervening endpoint. The increment on \(C\)
has the preceding flatness estimate, and the gap part is bounded by
the gap derivative times its distance to the endpoint. At a fixed
gap endpoint use the one-sided flatness there. This proves that the
first derivatives extend by zero on \(C\). Repeating the argument,
the increments of the extended derivatives between points of \(C\)
are now zero. This proves smoothness at all orders.

In \eqref{eq:gapseries} we have \(c_g=\delta_g^{1-\gamma-\beta}\).
If \(\beta+\gamma<1\), take \(I=(-1,2)\). The series over all gaps
is bounded by \(\sum_{j\ge1}2^{j-1}R_{j-1}^{1-\gamma-\beta}<\infty\).
If \(\beta+\gamma\ge1\), each term is at least one. Every open
interval \(I\) meeting \(K\) contains infinitely many \(\cl g\),
as shown in Step~3 of the proof of \Thm{thm:gaps}. Thus the local
series diverges in every such \(I\), including when
\(\beta+\gamma=1\). \Thm{thm:gaps} gives the stated threshold.

For the diagonal drift the eigenrows in each gap just give the
two rows of \(B\). If \(\lambda_g=\epsilon_g>0\), the independence
argument in \Lem{lem:gaprank} still applies, including at gap
endpoints. The projections are orthogonal and the spectrum is real,
so the fixed pair is controllable by \Lem{lem:module} and scalar
polynomial density. If \(\lambda_g=0\), two distinct points with
the same value of \(a\) in a gap give identical first input rows.
\end{proof}

For \(0<\gamma<1\) the same drift thus admits smooth choices on
both sides of the threshold. Its individual spectral projections
are unbounded, so no continuous invertible diagonalizing matrix
exists on the whole interval. Such a matrix and its inverse would
be bounded there. Pointwise diagonalizability alone cannot justify
the continuous choice used in \cite[p.~11, Sect.~III.A]{LiZhangTie}.

Theorem~4(i)--(ii) of Li, Zhang and Tie
\cite[pp.~26--27]{LiZhangTie} concerns continuous real pairs on
compact subsets of the line with real spectrum. After triangularization
it asserts equivalence of controllability for the triangular drift
and its diagonal part, with the same transformed input. Their
Definition~1 (p.~4) uses piecewise constant controls and allows
arbitrary initial states and a choice of final time. At zero initial state all positive
times give the same closure by \Prop{prop:krylov}. Conversely, at any
fixed \(T>0\) one can subtract \(e^{TA}\xi_0\) from the target to
allow any continuous initial state \(\xi_0\).

In \eqref{eq:triangular} take the identity as triangularizing
transformation. Both rows of \(B\) are nonzero and independent
everywhere. For \(\lambda_g=\epsilon_g\) on all gaps and
\(\beta+\gamma<1\), only the diagonal pair is controllable,
contradicting (ii)\(\Rightarrow\)(i). For \(\lambda_g=0\) on all
gaps and \(\beta+\gamma\ge1\), only the triangular pair is
controllable, contradicting (i)\(\Rightarrow\)(ii). Both comparisons
concern arXiv v1. A continuous invertible similarity \(S\) preserves
controllability when applied to both coefficients, giving
\((S^{-1}AS,S^{-1}B)\) as in the proof of \Thm{thm:state}.
\section{Consequences and limits of the criteria}\label{sec:discussion}

The two existence problems separate the effect of fixing the drift
from that of prescribing regularity. For a given continuous drift,
\Thm{thm:finite} decides whether \emph{some} finite number of common
inputs suffices. Uniform boundedness of the fibre cardinalities is
enough even when collisions prevent a continuous decomposition into
individual spectral subspaces. The bound in \eqref{eq:inputbound}
counts separate groups of columns for successive quotients. Whether
one can always share columns so as to obtain \(m_*(A)\le D+1\)
without a projection bound remains open here.

With bounded projections, \Thm{thm:extension} reduces generation
at \(m=D\) to a closed spectral set with connected complement
containing the saturated values. \Thm{thm:criticalplus} treats
\(d_2<m\) throughout \(Y\) for complex systems and throughout
\(Y\setminus\R\) for real systems. The general endpoint remains open.
For real systems a single continuous real matrix \(B\) must give
an injection \(\ell\mapsto\ell B\) on \(\cL_z\) for every real
\(z\in Y\), as in \Def{def:rank}.
Example~\ref{ex:realrank} shows why the dimensions alone do not
settle its existence.

Even without a projection bound, \(\cP(K_\eta)=C(K_\eta)\) for all
\(\eta>0\) is necessary, and \Prop{prop:arc} excludes \(d_2=m\)
on a nondegenerate rectifiable arc. On the graph of
\Lem{lem:graph} take \(m\) copies of multiplication by \(z+u\) on
\(\bR\), \(L\ge2\), with \(z\) the graph coordinate. The unit in
each copy gives a constant column. They generate by independent jet
approximation although \(d_2=m\) throughout. In particular every
nondegenerate subarc has infinite length.

Dirr and Sch\"onlein \cite[v2, (29) and Proposition~6,
pp.~18--20]{DirrSchoenlein} consider a continuous complex upper
triangular drift with common diagonal entry \(\lambda\) and constant
\(B\), \(m\ge n\). On a compact contractible subset of \(\C\) with
more than one point, they assert that uniform ensemble reachability
requires both injectivity of \(\lambda\) and \(\rank B=n\).

Consider one copy of the preceding example with \(L=2\). On the
parameter set \([0,1]\subset\C\) let \(\lambda(x)=x+\ii\phi(x)\) be the
injective parametrization from \Lem{lem:graph}. In the basis \(u,1\),
with a second zero column, the complex system has \(m=n=2\) and
\[
 J(x)=\begin{pmatrix}\lambda(x)&1\\0&\lambda(x)\end{pmatrix},
 \qquad B=(\mathbf e_2,0),\qquad
 p(J(x))\mathbf e_2=
 \begin{pmatrix}p'(\lambda(x))\\p(\lambda(x))\end{pmatrix}.
\]
These profiles are dense in \(C([0,1],\C^2)\). By \Prop{prop:krylov}
this gives uniform reachability from zero even at each fixed positive
time with piecewise constant controls. It therefore gives the
reachability required in \cite[v2, (7)]{DirrSchoenlein}, although
\(\rank B=1\). Thus full row rank is not necessary under the
hypotheses of that preprint proposition. Replacing the zero column by
a second copy of \(\mathbf e_2\) preserves both the rank and the
polynomial span.

In the lower bound following (31) on p.~19, used again after (32)
on p.~20 of v2, the constant term \(c>0\) contributes
\[
 \left|\int_{\gamma_N}c\,\mathrm d z\right|=c|z_2-z_1|
 \le c\,\operatorname{length}(\gamma_N)
\]
for a polygonal path from \(z_1\) to \(z_2\). Using the larger
quantity as a lower bound for this term is invalid. With fixed
endpoints and diverging lengths the displacement stays fixed while
the estimate for the integral of \(p'-c\) involves the length.
The proof of \Prop{prop:arc} uses a single finite length for that
error estimate.

Regularity imposes a separate constraint even on simple spectra.
For the affine drift with disjoint rectangles in the proof of
\Thm{thm:state}, \(D=1\). With \(m\ge2\) the controllable continuous
input matrices form a dense \(G_\delta\) by \Thm{thm:finite}.
Their complement is also dense. Indeed, matrices with entries
polynomial in the real coordinates are dense by Stone--Weierstrass.
Such inputs and the affine drift are both \(C^{m-1}\), so the local
obstruction in the necessity proof of \Thm{thm:state} excludes
controllability. Thus no open neighborhood consists entirely of
controllable choices.

\paragraph{Use of artificial intelligence.}
OpenAI Codex (GPT-6.3 Astra) was used extensively to assist in developing and checking mathematical arguments, searching the literature, preparing and revising the manuscript, and preparing and running reproducible computational materials. The mathematical conclusions are based on the arguments presented in the paper. The author takes responsibility for the manuscript.

\end{document}